\documentclass[11pt,a4paper]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{hyperref}
\usepackage{tikz-cd}

\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\id}{id}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Psh}{\mathbf{Psh}}
\newcommand{\PSH}{\text{\usefont{T1}{cmr}{bx}{sc}Psh}}
\newcommand{\Spaces}{\mathcal{S}}
\newcommand{\Fin}{\mathcal{S}^{\mathrm{fin}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\title{Hypercoverages and one-step sheafification}
\subjclass[2020]{Primary 18F20; Secondary 18F10, 18N55, 18N60}
\date{}

\begin{document}

\begin{abstract}
A Grothendieck topology on an $(\infty, 1)$-category $\mathcal{C}$ describes a left exact localisation of the $(\infty, 1)$-category of presheaves on $\mathcal{C}$, but not every left exact localisation arises in this way.
We define a notion of hypercoverage on $\mathcal{C}$ that describes all of them.
Whereas a coverage specifies covers, from which hypercovers are built, a hypercoverage specifies the hypercovers directly.
Given a left exact localisation, the associated sheaf is obtained in one step, by a single filtered colimit over all the hypercovers that are inverted by the localisation, as in Verdier's hypercovering theorem.
We describe these hypercovers explicitly in terms of any small hypercoverage that gives rise to the localisation, and we deduce a simple estimate for the ones that are needed in the formula: if the given hypercovers are colimits of finite diagrams of representable presheaves, then the hypercovers that can be built from representable presheaves by finite colimits suffice, and similarly for countable diagrams and other cardinalities.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Let $\mathcal{C}$ be a small $(\infty, 1)$-category.
Grothendieck topologies on $\mathcal{C}$ correspond to those left exact localisations of $\Psh(\mathcal{C})$ that are generated by monomorphisms \cite[Proposition~6.2.2.17]{HTT}.
When $\mathcal{C}$ is an ordinary category and we are only interested in presheaves of sets, there are no others, but in general there are many more.
Sheafification followed by hypercompletion is the best known example, and Goodwillie calculus provides others.
It is natural to ask for a higher analogue of the notion of Grothendieck topology that accounts for all left exact localisations of $\Psh(\mathcal{C})$.

There is an answer in terms of $\Psh(\mathcal{C})$: the morphisms that are inverted by a left exact localisation form a \emph{congruence} in the sense of Anel, Biedermann, Finster and Joyal, and the accessible left exact localisations correspond to the congruences of small generation \cite[Theorem~4.2.11]{ABFJ}.
We are looking for an answer in terms of $\mathcal{C}$ itself.
A Grothendieck topology is a rule that says which sieves on each object $X$ in $\mathcal{C}$ are covering, where a sieve on $X$ is a subobject of the representable presheaf $h_X$.
Given a left exact localisation, the sieves that it inverts form a Grothendieck topology, and this determines which morphisms become $n$-connected after localisation, for every $n$.
However, it does not determine which morphisms become invertible, because in an $\infty$-topos, there can be non-invertible morphisms that are $n$-connected for every $n$.
So there can be several left exact localisations with the same covering sieves, and only one of them is generated by monomorphisms.
In particular, a Grothendieck topology determines a notion of hypercover, but there is a choice as to which hypercovers are to be effective, i.e.\ which hypercovers of an object are to become colimit cocones.
Lurie \cite[Remark~6.5.3.14]{HTT} observes that every left exact localisation can be described by specifying the effective hypercovers, regards this as a kind of `generalized topology', and suggests that there may be a more direct description in terms of $\mathcal{C}$.
In response to this remark, Pavlov \cite{nForum:hypertopologies} has sketched a notion of `Grothendieck hypertopology', consisting of hypercovers that are required to be closed under pullback and under a form of composition, together with a formula for the associated sheaf as a single colimit over hypercovers.
However, closure under pullback and composition is not enough to ensure that the localisation is left exact (Example~\ref{ex:inhabited}): as we will see, lifts to a hypercover have to be unique up to refinement.
The purpose of this note is to give a description of this kind that accounts for all left exact localisations, and to give an estimate for the hypercovers that are needed to compute the associated sheaf of a presheaf.

We may think of a hypercover of $X$ as an augmented simplicial object with a family of objects in $\mathcal{C}$ at every level, or more generally as a diagram in $\mathcal{C}_{/X}$, but all that matters is the colimit in $\Psh(\mathcal{C})$, which is a presheaf over $h_X$.
So a \emph{hypercoverage} is a rule that says which presheaves over each $h_X$ are hypercovers of $X$.
Traditionally, the notion of hypercover presupposes a coverage, but here we specify the hypercovers directly, and the chosen covering sieves are just the hypercovers that are sieves.
What remains is to find the axiom that corresponds to closure under pullback.

Given a presheaf $U$ over $h_X$ and a morphism $f\colon T\to X$ in $\mathcal{C}$, there is a space of lifts of $f$ to $U$.
If $U$ is a sieve, then this space has at most one element, and the axiom for coverages says that it becomes inhabited after passing to a cover of $T$.
In general, this would only ensure that lifts exist after refinement, and we have to ask for uniqueness as well.
Every hypercover of $T$ gives a space of lifts, and we require the colimit of these spaces over all hypercovers of $T$ to be \emph{contractible}.
In classical mathematics, this means that every sphere in any one of these spaces, including the empty sphere, can be filled after passing to a further hypercover of $T$, which may depend on the sphere (Remark~\ref{rem:spheres}).
The precise condition is that the hypercovers of $T$ equipped with a morphism to the pullback of $U$ constitute a cofiltered $(\infty, 1)$-category (Definition~\ref{def:higher-coverage}).
This is all that is needed: if there is only a small set of chosen hypercovers, up to equivalence, then the presheaves that satisfy the sheaf condition for them are a left exact localisation of $\Psh(\mathcal{C})$ (Theorem~\ref{thm:sheaves}), and every left exact localisation arises in this way, provided we allow a large collection of hypercovers (Theorem~\ref{thm:converse}).
For accessible left exact localisations, a small set of hypercovers suffices (Corollary~\ref{cor:accessible}).
Moreover, in classical mathematics, left exact localisations of $\Psh(\mathcal{C})$, accessible or not, correspond to hypercoverages that satisfy certain closure properties and a smallness condition (Theorem~\ref{thm:classification}).

\subsection*{One-step sheafification}

Let $\mathsf{E}$ be a hypercoverage on $\mathcal{C}$.
As usual, one can define a presheaf $A^+$ by the formula below,
\[
  A^+(X) = \varinjlim_{U : \mathsf{E}(X)^{\op}} \Map(U, A)
\]
where $U$ runs over the hypercovers of $X$ in $\mathsf{E}$.
In general it is necessary to iterate this construction, possibly transfinitely, to obtain a sheaf (Proposition~\ref{prop:convergence} and Example~\ref{ex:sharp}).
On the other hand, if we use \emph{all} hypercovers, i.e.\ all morphisms $U\to h_X$ that are inverted by the localisation, then one step is enough (Theorem~\ref{thm:one-step}).
This is well known.
The original version is Verdier's hypercovering theorem \cite[Exposé~V, Théorème~7.4.1(4)]{SGA4}, which expresses the cohomology of the sheaf associated to a presheaf of abelian groups as a filtered colimit over hypercovers.
There are generalisations to simplicial presheaves in \cite[Theorem~8.6]{DHI} and \cite[Section~6]{Low}.
The latter is an application of a formula for mapping spaces in simplicial categories of fibrant objects \cite[Theorem~5.7]{Low}.
Lurie discusses the formula in \cite[Section~6.5.3]{HTT}, and Anel and Leena Subramaniam have the same observation for a sufficiently large set of morphisms \cite[Section~3.4.8]{ALS}.

The proof is elementary.
It only uses the left exactness of the localisation and the fact that colimits are preserved by pullback, and in particular neither the axiom of choice nor any kind of transfinite iteration.
We also give a variant without colimits, in which a section of the associated sheaf over $X$ is a certain kind of span from $h_X$ to $A$ (Proposition~\ref{prop:closed-spans}).
Of course, the statement presupposes that the localisation exists.
However, if $A$ is $n$-truncated for some $n$, then the one-step construction yields the associated sheaf assuming only simple closure conditions on the class of hypercovers, provided that it takes small presheaves to small presheaves, by an induction on $n$ that is similarly elementary (Theorem~\ref{thm:truncated}).
The proviso can be omitted if we use the existence of associated sheaves for Grothendieck topologies (Proposition~\ref{prop:truncated-topology}).
The closure conditions are not enough for presheaves that are not truncated (Example~\ref{ex:untruncated}), but in classical mathematics it suffices to add closure under colimits, with the same proviso (Proposition~\ref{prop:saturated}).

\subsection*{How many hypercovers are needed?}

The one-step formula separates the construction of the associated sheaf from the question of size.
The class of all hypercovers of $X$ is large, and one would like to know which hypercovers suffice.
There is a simple answer if the localisation is given by a hypercoverage $\mathsf{E}$.
Let $\kappa$ be a regular cardinal, possibly $\aleph_0$, and suppose every member of $\mathsf{E}$ is the colimit of a $\kappa$-small diagram of representable presheaves.
Then the hypercovers that can be built from representable presheaves by $\kappa$-small colimits suffice (Theorem~\ref{thm:estimate}).
So if the given hypercovers are colimits of finite diagrams of representable presheaves, then it suffices to consider \emph{finite} hypercovers, i.e.\ those that can be built from representable presheaves by finite colimits, possibly in several steps.
Similarly, if the given hypercovers are colimits of countable diagrams, then countable hypercovers suffice, and so on.
It does not matter how large $\mathcal{C}$ is, or how many hypercovers there are in $\mathsf{E}$.
Under the same hypothesis, the localisation preserves $\kappa$-filtered colimits (Proposition~\ref{prop:convergence}).
For example, if $\mathcal{C}$ has pullbacks, then countable hypercovers are enough for any topology generated by finite covering families, and finite hypercovers are enough if the covering families also consist of monomorphisms (Corollary~\ref{cor:families}).

This follows from an explicit description of the class of all hypercovers.
It is well known that the Grothendieck topology generated by a coverage can be obtained in two steps: first we compose covers along trees in which every branch is finite, and then we add every sieve that contains one of those already obtained.
Similarly, the class of all hypercovers is obtained from $\mathsf{E}$ by iterating hypercovers along such trees, and then adding every presheaf over a representable presheaf for which the space of lifts becomes contractible in the colimit over refinements (Theorem~\ref{thm:saturation}).

If we are only given a class of hypercovers that generate the localisation, instead of a hypercoverage, then the same estimate holds for uncountable $\kappa$, provided that, over each representable presheaf, limits of finite diagrams of $\kappa$-small presheaves are $\kappa$-small, at least locally.
This is the subject of Section~\ref{sec:size}.
The proviso is a higher version of a condition introduced by Shulman \cite{Shulman} in the study of exact completions, and it is satisfied if $\mathcal{C}$ is itself $\kappa$-small, or if $\mathcal{C}$ has pullbacks.
There, we measure size by means of \emph{regular classes} of $\infty$-groupoids instead of regular cardinals; these are related to Shulman's arity classes (Proposition~\ref{prop:arity} and Remark~\ref{rem:arity}).

\subsection*{Relation to other work}

Stenzel \cite{Stenzel:geometric} considers classes of diagrams $I\to\mathcal{C}_{/X}$ that are closed under pullback and under a certain diagonal construction.
Such a class gives a left exact localisation, and every \emph{subcanonical} accessible left exact localisation arises in this way if $\mathcal{C}$ has pullbacks \cite[Theorem~3.22 and Proposition~3.38]{Stenzel:geometric}.
Our definition can be regarded as a variation on Stenzel's, related to it as coverages are to pretopologies: pullbacks and diagonals are only required up to refinement, we use presheaves instead of diagrams, and there are no hypotheses on $\mathcal{C}$ or on representable presheaves.
The example of Goodwillie calculus in Section~\ref{sec:goodwillie} is not subcanonical.
In \cite{Stenzel:sites}, Stenzel describes all accessible left exact localisations in terms of \emph{geometric kernels}, which are close to the saturated hypercoverages considered in Sections~\ref{sec:topologies} and~\ref{sec:one-step} here.

If one is allowed to change $\mathcal{C}$, then ordinary Grothendieck topologies are enough: according to a recent preprint of Dheer \cite{Dheer}, every $\infty$-topos is the $\infty$-topos of sheaves for a Grothendieck topology on some small $(\infty, 1)$-category.
In this note, $\mathcal{C}$ is fixed.

H\"ormann \cite{Hoermann} shows that a left Bousfield localisation of the projective model category of simplicial presheaves on a small category is exact if and only if its weak equivalences can be characterised by a local lifting property for spheres, with respect to a suitable class of coverings.
The criterion in Remark~\ref{rem:spheres} is similar, but there the coverings have to satisfy a closure condition that refers to the localisation itself, whereas here the condition is imposed on the given hypercovers.

The plus construction for a general class of morphisms, and its convergence, are studied by Anel and Leena Subramaniam \cite{ALS}.
A small hypercoverage is a pre-modulator in their sense, and their \emph{lex modulators} are the small hypercoverages $\mathsf{E}$ that are closed under pullback, i.e.\ such that $f^*U$ is equivalent to a member of $\mathsf{E}(T)$ for every member $U$ of $\mathsf{E}(X)$ and every morphism $f\colon T\to X$ in $\mathcal{C}$.

\subsection*{Constructive aspects}

We have tried to avoid the law of excluded middle and the axiom of choice where possible.
This is meant in the following limited sense.
We use the language of $(\infty, 1)$-categories informally, together with standard facts for which we refer to \cite{HTT}, where they are proved in classical mathematics.
When we say that a proof does not use choice, we mean that it does not use choice beyond what is needed for those facts.
Moreover, we state definitions and results in a way that does not presuppose choice; for instance, we use contractibility of a colimit instead of conditions on homotopy groups.
The first part of Section~\ref{sec:sheaves} and all of Section~\ref{sec:saturation} are classical, but the rest of Section~\ref{sec:sheaves} does not depend on them.
Section~\ref{sec:size} is mostly classical, and we state explicitly what is used.

There are constructions of associated sheaves in homotopy type theory that do not use transfinite iteration.
Localisations can be constructed using higher inductive types \cite{RSS}; see Remark~\ref{rem:existence}.
For truncated types, Quirin and Tabareau \cite{QT} construct the associated sheaf for a Lawvere--Tierney topology by induction on the truncation level, using universes instead of colimits over covers.
Coquand, Ruch and Sattler \cite{CRS} give a constructive account of sheaf models of univalent type theory.

\section{Conventions}
\label{sec:conventions}

We write $\Spaces$ for the $(\infty, 1)$-category of small $\infty$-groupoids, and $\Psh(\mathcal{C})$ for the $(\infty, 1)$-category of presheaves on $\mathcal{C}$ with values in $\Spaces$.
The presheaf represented by an object $X$ in $\mathcal{C}$ is denoted by $h_X$, and we do not distinguish between elements of $A(X)$ and morphisms $h_X\to A$.
A sieve on $X$ is a subobject of $h_X$ in $\Psh(\mathcal{C})$.

Let $B$ be a presheaf on $\mathcal{C}$.
An object in the slice $\Psh(\mathcal{C})_{/B}$ is a pair $(U,p)$ consisting of a presheaf $U$ and a morphism $p\colon U\to B$.
We refer to such a pair as a \textbf{presheaf over $B$}, and by the usual abuse of notation, we write $U$ instead of $(U,p)$ when $p$ is clear from the context.
In particular, when we regard $h_X$ as a presheaf over $h_X$, we mean the pair $(h_X,\id)$.

Let $f\colon T\to X$ be a morphism in $\mathcal{C}$.
For a presheaf $U$ over $h_X$, we write $f^*U$ for $h_T\times_{h_X}U$, regarded as a presheaf over $h_T$.
Given a presheaf $V$ over $h_T$, we write $\Map_f(V,U)$ for the $\infty$-groupoid of morphisms $V\to U$ over $h_f\colon h_T\to h_X$; thus $\Map_f(V,U)\simeq\Map_{/h_T}(V,f^*U)$.
We write $\Map_X(V,U)$ in the case where $f=\id_X$.

An $\infty$-groupoid is \textbf{contractible} if it is equivalent to $1$.
In particular, contractible $\infty$-groupoids are inhabited.
An $(\infty, 1)$-category is \textbf{weakly contractible} if its classifying space, i.e.\ the colimit of the constant diagram with value $1$, is contractible.

Let $n\ge-2$ be an integer.
An object in an $\infty$-topos is \textbf{$n$-connected} if its $n$-truncation is a terminal object, and a morphism $A\to B$ is \textbf{$n$-connected} if it is $n$-connected as an object over $B$.
A morphism is \textbf{$\infty$-connected} if it is $n$-connected for every $n$.
In \cite[Definition~6.5.1.10 and Proposition~6.5.1.12]{HTT}, the terms are \emph{$(n+1)$-connective} and \emph{$\infty$-connective}.

A diagram is \textbf{finite} if it is indexed by a simplicial set with only finitely many non-degenerate simplices.
An $(\infty, 1)$-category $\mathcal{J}$ is \textbf{cofiltered} if every finite diagram in $\mathcal{J}$ admits a cone.
We use the following facts.
\begin{itemize}
  \item Colimits in $\Spaces$ and in $\Psh(\mathcal{C})$ are preserved by pullback.
  \item If $\mathcal{J}$ is cofiltered, then $\mathcal{J}$ is weakly contractible, and colimits of diagrams $\mathcal{J}^{\op}\to\Spaces$ preserve finite limits.
  \item A functor $\mathcal{I}\to\mathcal{J}$ is \textbf{coinitial} if $\mathcal{I}\times_{\mathcal{J}}\mathcal{J}_{/j}$ is weakly contractible for every object $j$ in $\mathcal{J}$, and if so, then the colimit of a diagram $\mathcal{J}^{\op}\to\Spaces$ can be computed after restriction to $\mathcal{I}^{\op}$.
  \item Let $B_0\to B_1\to B_2\to\cdots$ be a sequence in an $(\infty, 1)$-category with a terminal object $1$.
  If every $B_n\to B_{n+1}$ factors through $1$, then $1$ is the colimit of the sequence, because the sequence is interleaved with the constant sequence $1$.
\end{itemize}

We will consider colimits over $(\infty, 1)$-categories that may be large.
These can be computed in a larger universe.
The result need not be equivalent to a small $\infty$-groupoid, and we say so explicitly when we need it to be.

A \textbf{left exact localisation} of $\Psh(\mathcal{C})$ is a reflective full subcategory such that the reflector preserves limits of finite diagrams.
We regard the reflector as an endofunctor $a\colon\Psh(\mathcal{C})\to\Psh(\mathcal{C})$, with unit $A\to a A$.
We say that $A$ is \textbf{$a$-local} if $A\to a A$ is an equivalence, and that a morphism in $\Psh(\mathcal{C})$ is \textbf{inverted} by $a$ if its image under $a$ is an equivalence.
Note that $a$ preserves colimits as a functor to the $(\infty, 1)$-category of $a$-local presheaves, but in general not as an endofunctor of $\Psh(\mathcal{C})$.
In particular, the morphisms that are inverted by $a$ are closed under colimits.

\section{Hypercoverages}
\label{sec:coverages}

Let $\mathcal{C}$ be a small $(\infty, 1)$-category.
For each object $X$ in $\mathcal{C}$, let $\mathsf{E}(X)$ be a full subcategory of $\Psh(\mathcal{C})_{/h_X}$.
We think of the members of $\mathsf{E}(X)$ as hypercovers of $X$.
We are looking for a condition that ensures that the presheaves that satisfy the sheaf condition for these hypercovers form a left exact localisation of $\Psh(\mathcal{C})$.

Suppose $a$ is a left exact localisation of $\Psh(\mathcal{C})$ that inverts $U\to h_X$ for every hypercover $U$ of $X$.
Let $f\colon T\to X$ be a morphism in $\mathcal{C}$, let $U$ be a hypercover of $X$, and consider a finite diagram of hypercovers $V_k$ of $T$ equipped with compatible morphisms $V_k\to f^*U$ over $h_T$.
Since $a$ is left exact, it also inverts $L\to h_T$, where $L$ is the limit of this diagram of presheaves over $f^*U$.
So $L$ ought to be a hypercover of $T$.
But as usual for coverages, we only impose such closure conditions up to refinement, so we merely ask for a morphism $V\to L$ over $h_T$ where $V$ is a hypercover of $T$.
This is the same as a cone over the given diagram with vertex $V$.

We write $\mathsf{E}(T)_{/f^*U}$ for the $(\infty, 1)$-category of members $V$ of $\mathsf{E}(T)$ equipped with a morphism $V\to f^*U$ over $h_T$, or equivalently, a morphism $V\to U$ over $h_f$.
Then the condition says that $\mathsf{E}(T)_{/f^*U}$ is cofiltered.

\begin{definition}
\label{def:higher-coverage}
Let $\mathsf{E}$ be as above.
\begin{itemize}
  \item An \textbf{$\mathsf{E}$-hypercover} of an object $X$ in $\mathcal{C}$ is a presheaf $U$ over $h_X$ such that $\mathsf{E}(T)_{/f^*U}$ is cofiltered for every morphism $f\colon T\to X$ in $\mathcal{C}$.

  \item $\mathsf{E}$ is a \textbf{hypercoverage} on $\mathcal{C}$ if it satisfies the following axioms for every object $X$ in $\mathcal{C}$.
  \begin{itemize}
    \item $(h_X,\id)$ is a member of $\mathsf{E}(X)$.

    \item Every member of $\mathsf{E}(X)$ is an $\mathsf{E}$-hypercover of $X$.
  \end{itemize}

  \item A hypercoverage $\mathsf{E}$ is \textbf{small} if $\mathsf{E}(X)$ is essentially small for every object $X$ in $\mathcal{C}$.
\end{itemize}
\end{definition}

We write $\mathsf{E}$ for a hypercoverage in general, including Grothendieck topologies, and reserve the letter $\mathsf{J}$ for hypercoverages that are \emph{saturated}, in a sense to be defined in Section~\ref{sec:topologies}, or saturated up to a bound on size, as in Sections~\ref{sec:saturation} and~\ref{sec:size}.

We do not require $\mathsf{E}(X)$ to be closed under equivalence.
For example, it may be given by a set of presheaves over $h_X$.
Of course, we may add every presheaf over $h_X$ that is equivalent to a member of $\mathsf{E}(X)$ without changing the $\mathsf{E}$-hypercovers.
We refer to the equivalences $U\to h_X$ as the \textbf{trivial hypercovers} of $X$.
If $\mathsf{E}$ is a hypercoverage, then they are $\mathsf{E}$-hypercovers of $X$, but the first axiom only says that $h_X$ itself, equipped with the identity, is a member of $\mathsf{E}(X)$.

Since $f^*h_X\simeq h_T$, the two axioms together imply that $\mathsf{E}(T)$ is cofiltered, so every finite diagram of hypercovers has a common refinement.
In general, the case of the empty diagram is the familiar condition that covers can be pulled back up to refinement, i.e.\ that $f$ lifts to $U$ after passing to a hypercover of $T$.
The case of a diagram consisting of two objects says that any two such lifts agree after passing to a further hypercover of $T$, and the other cases say the same for homotopies between lifts, homotopies between homotopies, and so on.

Let $\bar{\mathsf{E}}(X)$ be the full subcategory of $\Psh(\mathcal{C})_{/h_X}$ spanned by the $\mathsf{E}$-hypercovers of $X$.
The members of $\mathsf{E}(X)$ have to be distinguished from the members of $\bar{\mathsf{E}}(X)$: the former are part of the data, and the latter are determined by $\mathsf{E}$.
If $\mathsf{E}$ is a small hypercoverage, then there is a third class to consider, namely the full subcategory $\mathsf{J}(X)$ spanned by all $U\to h_X$ that are inverted by the associated localisation.
We have inclusions
\[
  \mathsf{E}(X) \subseteq \bar{\mathsf{E}}(X) \subseteq \mathsf{J}(X)
\]
where the first is the second axiom, and the second is Theorem~\ref{thm:sheaves}.
We will see that $\mathsf{E}$ and $\bar{\mathsf{E}}$ have the same plus construction (Proposition~\ref{prop:covering-local}), that all three have the same sheaves (Theorem~\ref{thm:converse}), and that the plus construction yields the associated sheaf in one step if and only if $\bar{\mathsf{E}}=\mathsf{J}$ (Theorem~\ref{thm:criterion}).

\begin{remark}
\label{rem:terminology}
Traditionally, the notion of hypercover presupposes a coverage: it is an augmented simplicial object $U_\bullet\to X$ such that $U_0$ covers $X$, $U_1$ covers $U_0\times_XU_0$, and so on.
Here, we do not start with a coverage, but specify directly what the hypercovers are, and we identify a hypercover with its colimit.
In classical mathematics, the hypercovers for a small hypercoverage are also hypercovers in the traditional sense, with respect to a topology determined by the hypercoverage.
This follows from Propositions~\ref{prop:convergence} and~\ref{prop:traditional} and Theorem~\ref{thm:sheaves}.
The converse is false in general, because a hypercoverage also says which of the latter count.
In particular, the sheaves for a hypercoverage need not be hypersheaves in the usual sense, i.e.\ they need not satisfy the sheaf condition for all hypercovers in the traditional sense.
\end{remark}

\begin{example}
\label{ex:sieves}
Suppose every member of every $\mathsf{E}(X)$ is a sieve.
Then $\mathsf{E}(T)_{/f^*U}$ is the partially ordered set of those members $V$ of $\mathsf{E}(T)$ such that $V\subseteq f^*U$.
Thus, $\mathsf{E}$ is a hypercoverage if and only if the following hold: the maximal sieve on $X$ is a member of $\mathsf{E}(X)$, any two members of $\mathsf{E}(X)$ have a common refinement in $\mathsf{E}(X)$, and for every member $U$ of $\mathsf{E}(X)$ and every morphism $f\colon T\to X$ in $\mathcal{C}$, there is a member $V$ of $\mathsf{E}(T)$ such that $V\subseteq f^*U$.
If we replace `cofiltered' with `inhabited' in the definition, then only the first and the last of these conditions remain.
This is the usual notion of coverage, except that not every author requires the maximal sieves.
Uniqueness of lifts is not an issue here, because sieves are subobjects.

In particular, every Grothendieck topology is a hypercoverage: the set of covering sieves on $X$ contains the maximal sieve and is closed under finite intersections, and covering sieves are closed under pullback.
\end{example}

\begin{example}
\label{ex:inhabited}
In general, it is not enough to replace `cofiltered' with `inhabited', or even with `weakly contractible'.
Let $\mathsf{E}(X)$ consist of $h_X$ and the codiagonal $h_X+h_X\to h_X$.
Then $f^*U$ is equivalent to a member of $\mathsf{E}(T)$ for every member $U$ of $\mathsf{E}(X)$ and every morphism $f\colon T\to X$ in $\mathcal{C}$, so $\mathsf{E}(T)_{/f^*U}$ has a terminal object.
However, the two coproduct injections $h_X\to h_X+h_X$ are lifts of $\id_X$ that do not agree on any member of $\mathsf{E}(X)$.
A presheaf $A$ satisfies the sheaf condition for these presheaves if and only if the diagonal $A(X)\to A(X)\times A(X)$ is an equivalence for every object $X$ in $\mathcal{C}$, i.e.\ if and only if $A$ is a subobject of $1$.
These presheaves form a localisation of $\Psh(\mathcal{C})$, but it is not left exact if $\mathcal{C}$ is inhabited.
Indeed, the pullback of the two morphisms $1\to1+1$ is $\varnothing$, and the reflections of $1$ and $1+1$ are both $1$, so a left exact reflector would send $\varnothing$ to $1$.
But $\varnothing$ is a subobject of $1$, so it is its own reflection.

It does not help to require closure under pullback and composition as well.
For example, we could let $\mathsf{E}(X)$ consist of all the effective epimorphisms $U\to h_X$ in $\Psh(\mathcal{C})$.
These are closed under pullback, composition and colimits.
By the Yoneda lemma, they are split, so if $A$ is a subobject of $1$ and there is a morphism $U\to A$, then $A(X)$ is inhabited.
Hence the presheaves that satisfy the sheaf condition are the same as before.
\end{example}

\begin{remark}
\label{rem:diagrams}
Since $\Psh(\mathcal{C})_{/h_X}\simeq\Psh(\mathcal{C}_{/X})$, every presheaf over $h_X$ is the colimit of a small diagram of representable presheaves over $h_X$, and we may assume that the diagram is indexed by an ordinary category \cite[Proposition~4.2.3.14]{HTT}.
So we may think of a hypercover of $X$ as a diagram in $\mathcal{C}_{/X}$, or by the bar construction, as an augmented simplicial object $U_\bullet\to X$ with a family of objects in $\mathcal{C}$ at every level.
It would not be enough to allow only one object at every level; for instance, if $\mathcal{C}$ is a partially ordered set, then every simplicial object in $\mathcal{C}$ is constant.
On the other hand, different diagrams can have the same colimit, and the definition only depends on the colimit.
We will only use diagrams to iterate hypercovers and to measure their size, in Sections~\ref{sec:saturation} and~\ref{sec:size}.
Given a Grothendieck topology, Macpherson \cite{Macpherson} also uses diagrams in $\mathcal{C}_{/X}$ that satisfy a local lifting condition as an alternative to hypercovers in the traditional sense.
\end{remark}

\begin{remark}
\label{rem:groupoids}
A presheaf $U$ over $h_X$ can also be regarded as the quotient of a groupoid.
Let $G_0\to U$ be an effective epimorphism where $G_0$ is a coproduct of representable presheaves.
The Čech nerve of $G_0\to U$ is a groupoid object $G_\bullet$ over $h_X$ with colimit $U$.
If $U$ is a sieve, then $G_\bullet$ is an equivalence relation on $G_0$, namely the kernel pair of $G_0\to h_X$.
In general, $G_1\to G_0\times_{h_X}G_0$ can have non-trivial fibres.
For example, if $\mathcal{C}$ is the terminal category, $U$ is the classifying space of a group $\Gamma$, and $G_0=1$, then $G_1=\Gamma$.
So hypercoverages are to ordinary coverages roughly as groupoids are to equivalence relations.
\end{remark}

The $\infty$-groupoid $\Map_f(h_T,U)$, i.e.\ the fibre of $U(T)\to h_X(T)$ over $f$, can be regarded as the \textbf{space of lifts} of $f$ to $U$.
Similarly, an element of $\Map_f(V,U)$ is a compatible family of lifts of the restrictions of $f$ along the elements of $V$.
The next result says that $U$ is an $\mathsf{E}$-hypercover of $X$ if and only if the space of lifts becomes contractible in the colimit over all refinements.

\begin{lemma}
\label{lem:contractible}
Suppose $\mathsf{E}(T)$ is cofiltered for every object $T$ in $\mathcal{C}$.
Then a presheaf $U$ over $h_X$ is an $\mathsf{E}$-hypercover of $X$ if and only if the colimit
\[
  \varinjlim_{V : \mathsf{E}(T)^{\op}} \Map_f(V, U)
\]
is contractible for every morphism $f\colon T\to X$ in $\mathcal{C}$.
\end{lemma}

\begin{proof}
The colimit is the classifying space of $\mathsf{E}(T)_{/f^*U}$.
So if $\mathsf{E}(T)_{/f^*U}$ is cofiltered, then the colimit is contractible.

Conversely, suppose the colimit is contractible, and let $K\to\mathsf{E}(T)_{/f^*U}$ be a finite diagram.
Since $\mathsf{E}(T)$ is cofiltered, the underlying diagram in $\mathsf{E}(T)$ has a cone, say with vertex $V$.
By composition, we get a map $u\colon\lvert K\rvert\to\Map_f(V,U)$, where $\lvert K\rvert$ is the classifying space of $K$.
Since $\mathsf{E}(T)$ is cofiltered, the projection $\mathsf{E}(T)_{/V}\to\mathsf{E}(T)$ is coinitial, so the colimit in question can be computed over $\mathsf{E}(T)_{/V}$.
For each object $V'$ in $\mathsf{E}(T)_{/V}$, consider the $\infty$-groupoid of extensions of the composite $\lvert K\rvert\to\Map_f(V,U)\to\Map_f(V',U)$ along $\lvert K\rvert\to1$.
This is a fibre of the map from $\Map_f(V',U)$ to $\Map(\lvert K\rvert,\Map_f(V',U))$.
Since $K$ is finite, $\Map(\lvert K\rvert,-)$ commutes with the colimit, and so does the formation of fibres.
Hence the colimit of these $\infty$-groupoids over all $V'$ is contractible, and in particular there is some $V'$ for which an extension exists.
This amounts to a cone over the given diagram in $\mathsf{E}(T)_{/f^*U}$ with vertex $V'$.
\end{proof}

\begin{remark}
\label{rem:spheres}
In classical mathematics, there is also a criterion in terms of spheres.
Suppose $(h_X,\id)$ is a member of $\mathsf{E}(X)$ for every object $X$ in $\mathcal{C}$.
Then $\mathsf{E}$ is a hypercoverage if and only if the following holds: given a morphism $f\colon T\to X$ in $\mathcal{C}$, members $U$ of $\mathsf{E}(X)$ and $V$ of $\mathsf{E}(T)$, an integer $n\ge-1$ and a map $S^n\to\Map_f(V,U)$, there are a member $V'$ of $\mathsf{E}(T)$ and a morphism $V'\to V$ over $h_T$ such that the composite $S^n\to\Map_f(V,U)\to\Map_f(V',U)$ is null-homotopic.

Indeed, if $\mathsf{E}$ is a hypercoverage, then this follows from Lemma~\ref{lem:contractible}.
Conversely, suppose the condition holds.
First, we show that $\mathsf{E}(T)$ is cofiltered, using the case where $f=\id$.
Given a finite diagram in $\mathsf{E}(T)$, we construct a cone over it by adding the non-degenerate simplices of the indexing simplicial set one at a time, in order of dimension, starting with the cone over the empty diagram that has vertex $h_T$.
When we add a $d$-simplex, the cone over its boundary and the simplex itself amount to a map $S^{d-1}\to\Map_{\id}(V,U)$, where $V$ is the vertex of the cone that has been constructed so far and $U$ is the last object in the simplex, and the cone can be extended to the simplex after passing to a member $V'$ of $\mathsf{E}(T)$ for which the composite $S^{d-1}\to\Map_{\id}(V',U)$ is null-homotopic.
Now the condition says that the colimits in Lemma~\ref{lem:contractible} are contractible for every member $U$ of every $\mathsf{E}(X)$, so $\mathsf{E}$ is a hypercoverage.
\end{remark}

\begin{lemma}
\label{lem:covering-closure}
Let $\mathsf{E}$ be a hypercoverage on $\mathcal{C}$.
\begin{enumerate}[label=(\roman*)]
  \item If $U$ is an $\mathsf{E}$-hypercover of $X$ and $f\colon T\to X$ is a morphism in $\mathcal{C}$, then $f^*U$ is an $\mathsf{E}$-hypercover of $T$.
  \item The $\mathsf{E}$-hypercovers of $X$ are closed under limits of finite diagrams in $\Psh(\mathcal{C})_{/h_X}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is immediate.
For (ii), use Lemma~\ref{lem:contractible}, the fact that $\Map_f(V,-)$ preserves limits, and the fact that colimits over $\mathsf{E}(T)^{\op}$ preserve limits of finite diagrams.
\end{proof}

\begin{lemma}
\label{lem:closed}
Let $\mathsf{E}$ be an assignment as at the beginning of this section.
Suppose, for every object $X$ in $\mathcal{C}$, $\mathsf{E}(X)$ is closed under equivalence and under limits of finite diagrams in $\Psh(\mathcal{C})_{/h_X}$, and $f^*U$ is a member of $\mathsf{E}(T)$ for every member $U$ of $\mathsf{E}(X)$ and every morphism $f\colon T\to X$ in $\mathcal{C}$.
Then $\mathsf{E}$ is a hypercoverage on $\mathcal{C}$.
\end{lemma}

\begin{proof}
The first axiom holds because $(h_X,\id)$ is the terminal object of $\Psh(\mathcal{C})_{/h_X}$.
Let $U$ be a member of $\mathsf{E}(X)$.
Since $f^*U$ is a member of $\mathsf{E}(T)$, limits of finite diagrams exist in $\mathsf{E}(T)_{/f^*U}$, so it is cofiltered.
Thus $U$ is an $\mathsf{E}$-hypercover of $X$.
\end{proof}

\section{The plus construction}
\label{sec:plus}

Let $\mathsf{E}$ be a hypercoverage on $\mathcal{C}$.
Given a presheaf $A$ on $\mathcal{C}$, we would like to define a presheaf $A^+$ by the familiar formula
\[
  A^+(X) = \varinjlim_{U : \mathsf{E}(X)^{\op}} \Map(U, A)
\]
but we have to explain how the right-hand side depends on $X$, because $f^*U$ need not be a member of $\mathsf{E}(T)$ when $U$ is a member of $\mathsf{E}(X)$ and $f\colon T\to X$ is a morphism in $\mathcal{C}$.
For this purpose, it is convenient to consider the hypercovers of all the objects in $\mathcal{C}$ at the same time.

Let $\mathcal{E}$ be the $(\infty, 1)$-category of triples $(X,U,p)$ where $X$ is an object in $\mathcal{C}$ and $(U,p)$ is a member of $\mathsf{E}(X)$.
A morphism $(T,V,q)\to(X,U,p)$ consists of a morphism $f\colon T\to X$ in $\mathcal{C}$ and a morphism $V\to U$ over $h_f$.
Since the Yoneda embedding is fully faithful, the functor sending $(X,U,p)$ to the morphism $p\colon U\to h_X$ identifies $\mathcal{E}$ with a full subcategory of the arrow category of $\Psh(\mathcal{C})$.
By abuse of notation, we write $(X,U)$ instead of $(X,U,p)$.
Let $r\colon\mathcal{E}\to\mathcal{C}$ be the projection, and let $i\colon\mathcal{C}\to\mathcal{E}$ be the functor sending $X$ to $(X,h_X)$, where $h_X$ is equipped with the identity, so that $r\circ i=\id$.
Given $f\colon T\to X$ and a member $V$ of $\mathsf{E}(T)$, there is an essentially unique morphism $V\to h_X$ over $h_f$.
Hence $i$ is right adjoint to $r$, and the unit at $(X,U)$ is the morphism $(X,U)\to(X,h_X)$ given by $U\to h_X$.

We do not assume that $\mathsf{E}$ is small, so the colimits below may have to be computed in a larger universe, and we do not know that the results are equivalent to small $\infty$-groupoids in general.
Therefore, in this section, we allow presheaves with values in the $\infty$-groupoids in a larger universe in which $\Psh(\mathcal{C})$ is small.
We write $\PSH(\mathcal{C})$ and $\PSH(\mathcal{E})$ for the $(\infty, 1)$-categories of these presheaves.
The members of $\mathsf{E}(X)$, and $\mathsf{E}$-hypercovers in general, are still objects in $\Psh(\mathcal{C})_{/h_X}$.

Restriction along $r$ and $i$ gives functors $r^*\colon\PSH(\mathcal{C})\to\PSH(\mathcal{E})$ and $i^*\colon\PSH(\mathcal{E})\to\PSH(\mathcal{C})$.
Let $r_!$ be the left adjoint of $r^*$, and let $i_*$ be the right adjoint of $i^*$, i.e.\ left Kan extension along $r^{\op}$ and right Kan extension along $i^{\op}$ respectively.
Since $i$ is right adjoint to $r$, $i^*$ is right adjoint to $r^*$.
So we have a chain of adjunctions:
\[
  r_! \dashv r^* \dashv i^* \dashv i_*
\]
Moreover, the unit of the adjunction in the middle is the equivalence $\id\simeq i^*r^*$, so $r^*$ is fully faithful, and hence so is $i_*$.

Let $A$ be an object in $\PSH(\mathcal{C})$.
For every object $(X,U)$ in $\mathcal{E}$, we have
\[
  (i_* A)(X, U) \simeq \Map(U, A)
\]
because the restriction along $i$ of the presheaf represented by $(X,U)$ is $U$: a morphism $(T,h_T)\to(X,U)$ in $\mathcal{E}$ amounts to an element of $U(T)$.
We define $A^+=r_!i_*A$, and we refer to the functor $(-)^+\colon\PSH(\mathcal{C})\to\PSH(\mathcal{C})$ as the \textbf{plus construction} for $\mathsf{E}$.
In the case of a Grothendieck topology, this is essentially how Lurie defines it \cite[Construction~6.2.2.9]{HTT}, except that the functor $i_*$ is expressed there as restriction to the category of elements of the covering sieves followed by right Kan extension.

Let $u_A\colon i_*A\to r^*A^+$ be given by the unit of the adjunction $r_!\dashv r^*$.
Its component at $(X,U)$ is a map $\Map(U,A)\to A^+(X)$, and we write $[U,s]$ for the image of a morphism $s\colon U\to A$.
Restricting along $i$, we obtain a natural transformation $\eta_A=i^*u_A\colon A\to A^+$.
In other words, $\eta_A$ sends an element $x$ of $A(X)$ to $[h_X,x]$.

\begin{proposition}
\label{prop:plus}
The plus construction is a left exact functor, and for every object $A$ in $\PSH(\mathcal{C})$ and every object $X$ in $\mathcal{C}$, the maps $s\mapsto[U,s]$ induce an equivalence:
\[
  \varinjlim_{U : \mathsf{E}(X)^{\op}} \Map(U, A) \simeq A^+(X)
\]
\end{proposition}

\begin{proof}
Let $M$ be a presheaf on $\mathcal{E}$, and let $T$ be an object in $\mathcal{C}$.
By the formula for left Kan extensions, $(r_!M)(T)$ is the colimit of a diagram on the opposite of $\mathcal{E}\times_{\mathcal{C}}\mathcal{C}_{T/}$, whose objects are pairs consisting of an object $(X,U)$ in $\mathcal{E}$ and a morphism $f\colon T\to X$ in $\mathcal{C}$, and the value of the diagram at such a pair is $M(X,U)$.
The functor $\mathsf{E}(T)\to\mathcal{E}\times_{\mathcal{C}}\mathcal{C}_{T/}$ sending $V$ to $(T,V)$ and $\id_T$ is coinitial.
Indeed, for the object given by $(X,U)$ and $f$, we have to consider $\mathsf{E}(T)_{/f^*U}$, which is cofiltered because $U$ is an $\mathsf{E}$-hypercover of $X$, and therefore weakly contractible.
Hence $(r_!M)(T)$ is the colimit of $M(T,V)$ over $\mathsf{E}(T)^{\op}$.
In the case where $M=i_*A$, this is the claimed formula.
Since $\mathsf{E}(T)$ is cofiltered, $r_!$ is left exact, and $i_*$ is a right adjoint, so the plus construction is left exact.
\end{proof}

If $\mathsf{E}$ is small, or more generally, if $A^+(X)$ is equivalent to a small $\infty$-groupoid for every object $A$ in $\Psh(\mathcal{C})$ and every object $X$ in $\mathcal{C}$, then the plus construction restricts to a left exact functor $\Psh(\mathcal{C})\to\Psh(\mathcal{C})$, and we can ignore the larger universe.

We can recognise $\mathsf{E}$-hypercovers by means of the plus construction.

\begin{proposition}
\label{prop:theta}
A presheaf $U$ over $h_X$ is an $\mathsf{E}$-hypercover of $X$ if and only if the projection $h_X\times_{(h_X)^+}U^+\to h_X$ is an equivalence.
\end{proposition}

\begin{proof}
Let $f\colon T\to X$ be a morphism in $\mathcal{C}$.
Since colimits over $\mathsf{E}(T)^{\op}$ preserve pullbacks, the fibre of $U^+(T)\to(h_X)^+(T)$ over $\eta_{h_X}(f)$ is the colimit over $\mathsf{E}(T)^{\op}$ of the fibres of $\Map(V,U)\to\Map(V,h_X)$ over the composites $V\to h_T\to h_X$, i.e.\ of $\Map_f(V,U)$.
The claim follows by Lemma~\ref{lem:contractible}.
\end{proof}

Let $\sigma_A\colon r^*A\to i_*A$ be the morphism given by the unit of the adjunction $i^*\dashv i_*$ and the equivalence $i^*r^*A\simeq A$.
Its component at $(X,U)$ is the map $A(X)\to\Map(U,A)$ induced by $U\to h_X$.

\begin{lemma}
\label{lem:well-pointed}
Let $A$ be an object in $\PSH(\mathcal{C})$.
\begin{enumerate}[label=(\roman*)]
  \item The two triangles in the diagram below commute,
  \[
    \begin{tikzcd}
      r^* A \rar{r^* \eta_A} \dar[swap]{\sigma_A} &
      r^* A^+ \dar{\sigma_{A^+}} \\
      i_* A \rar[swap]{i_* \eta_A} \urar{u_A} &
      i_* A^+
    \end{tikzcd}
  \]
  by homotopies that are natural in $A$ and compatible with the homotopy that makes the outer square commute by the naturality of $\sigma$.

  \item The morphisms $\eta_{A^+}$ and $(\eta_A)^+$ from $A^+$ to $A^{++}$ are homotopic.
\end{enumerate}
\end{lemma}

\begin{proof}
(i).
Let $M$ and $N$ be presheaves on $\mathcal{E}$.
If $M$ is in the image of $r^*$ or $N$ is in the image of $i_*$, then the map $\Map(M,N)\to\Map(i^*M,i^*N)$ induced by $i^*$ is an equivalence, by the adjunctions $r^*\dashv i^*$ and $i^*\dashv i_*$ respectively.
This applies to both triangles and to the square, so it suffices to construct the homotopies after applying $i^*$.
We have $i^*r^*A\simeq A\simeq i^*i_*A$, and similarly for $A^+$.
Under these identifications, $i^*\sigma_A$ and $i^*\sigma_{A^+}$ are identities, and each of $i^*r^*\eta_A$, $i^*i_*\eta_A$ and $i^*u_A$ is $\eta_A$, so there is nothing left to do.
The adjunctions induce adjunctions between $(\infty, 1)$-categories of functors with values in $\PSH(\mathcal{C})$ and $\PSH(\mathcal{E})$, so the same argument applies to natural transformations between functors of $A$, and the homotopies are natural.

(ii).
By the adjunction $r_!\dashv r^*$, the morphisms $\eta_{A^+}$ and $(\eta_A)^+=r_!i_*\eta_A$ correspond to the composites $r^*\eta_{A^+}\circ u_A$ and $u_{A^+}\circ i_*\eta_A$ respectively.
By (i), applied to $A^+$ and to $A$ respectively, both are homotopic to $u_{A^+}\circ\sigma_{A^+}\circ u_A$.
\end{proof}

Let $U$ be a member of $\mathsf{E}(X)$ with $p\colon U\to h_X$.
At $(X,U)$, the upper triangle says that $[U,x\circ p]\simeq\eta_A(x)$ for every element $x$ of $A(X)$, and the lower triangle says that
\[
  [U,s] \circ p \simeq \eta_A \circ s
\]
for every morphism $s\colon U\to A$.
So every morphism $U\to A$ can be extended along $p$ after passing to $A^+$.

\begin{definition}
An \textbf{$\mathsf{E}$-sheaf} is an object $A$ in $\PSH(\mathcal{C})$ such that the map
\[
  A(X) \to \Map(U, A)
\]
induced by $U\to h_X$ is an equivalence for every object $X$ in $\mathcal{C}$ and every member $U$ of $\mathsf{E}(X)$, i.e.\ such that $\sigma_A\colon r^*A\to i_*A$ is an equivalence.
\end{definition}

If $U$ is the colimit of a diagram of representable presheaves $h_{X_i}$, then the condition says that $A(X)$ is the limit of the $A(X_i)$.
Outside this section, we only consider $\mathsf{E}$-sheaves that are objects in $\Psh(\mathcal{C})$, unless we say otherwise.

\begin{proposition}
\label{prop:unit}
Let $Z$ be an object in $\PSH(\mathcal{C})$.
\begin{enumerate}[label=(\roman*)]
  \item $Z$ is an $\mathsf{E}$-sheaf if and only if $\eta_Z\colon Z\to Z^+$ is an equivalence.
  \item If $Z$ is an $\mathsf{E}$-sheaf, then the map $\Map(A^+,Z)\to\Map(A,Z)$ induced by $\eta_A$ is an equivalence for every object $A$ in $\PSH(\mathcal{C})$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i).
By Lemma~\ref{lem:well-pointed}, $u_Z\circ\sigma_Z\simeq r^*\eta_Z$.
By the adjunction $r_!\dashv r^*$, this says that the composite $r_!r^*Z\to Z\to Z^+$ of the counit and $\eta_Z$ is homotopic to $r_!\sigma_Z$.
The counit is an equivalence, because $r^*$ is fully faithful.
So if $\sigma_Z$ is an equivalence, then $\eta_Z$ is an equivalence.

Conversely, suppose $\eta_Z$ is an equivalence.
Then $u_Z\circ\sigma_Z\simeq r^*\eta_Z$ and $\sigma_{Z^+}\circ u_Z\simeq i_*\eta_Z$ are equivalences.
So $u_Z$ has a right inverse and a left inverse.
Hence $u_Z$ is an equivalence, and therefore so is $\sigma_Z$.

(ii).
We have equivalences
\[
  \Map(A^+, Z) \simeq \Map(i_* A, r^* Z) \simeq \Map(i_* A, i_* Z) \simeq \Map(A, Z)
\]
given by the adjunction $r_!\dashv r^*$, by composition with $\sigma_Z$, and by $i^*$ respectively.
The composite sends $g\colon A^+\to Z$ to $i^*(\sigma_Z\circ r^*g\circ u_A)\simeq g\circ\eta_A$.
\end{proof}

We now show that an $\mathsf{E}$-sheaf satisfies the sheaf condition for all $\mathsf{E}$-hypercovers, and not only for the members of $\mathsf{E}$.
Recall that $\bar{\mathsf{E}}(X)$ is the full subcategory of $\Psh(\mathcal{C})_{/h_X}$ spanned by the $\mathsf{E}$-hypercovers of $X$.

\begin{proposition}
\label{prop:covering-local}
The assignment $\bar{\mathsf{E}}$ is a hypercoverage on $\mathcal{C}$, with the same plus construction and the same sheaves as $\mathsf{E}$.
In particular, if $p\colon U\to h_X$ is an $\mathsf{E}$-hypercover of $X$ and $Z$ is an $\mathsf{E}$-sheaf, then the map $Z(X)\to\Map(U,Z)$ induced by $p$ is an equivalence.
\end{proposition}

\begin{proof}
By Lemmas~\ref{lem:covering-closure} and~\ref{lem:closed}, $\bar{\mathsf{E}}$ is a hypercoverage.
The $(\infty, 1)$-category $\mathcal{E}$ is a full subcategory of its counterpart for $\bar{\mathsf{E}}$.
Restricting $u_A$ for $\bar{\mathsf{E}}$ to $\mathcal{E}$ and using the adjunction $r_!\dashv r^*$, we get a natural morphism from the plus construction for $\mathsf{E}$ to the one for $\bar{\mathsf{E}}$, and restricting further along $i$, we see that it is compatible with $\eta$.
If $U$ is an $\mathsf{E}$-hypercover of $X$, then $\mathsf{E}(X)_{/U}$ is cofiltered, and therefore weakly contractible, so the inclusion $\mathsf{E}(X)\to\bar{\mathsf{E}}(X)$ is coinitial.
Thus the plus constructions agree, by Proposition~\ref{prop:plus}, and the sheaves agree, by Proposition~\ref{prop:unit}.
\end{proof}

The plus construction depends on $\mathsf{E}$, and not only on the $\mathsf{E}$-sheaves.
The next result says precisely how.

\begin{proposition}
\label{prop:dependence}
Let $\mathsf{E}$ and $\mathsf{E}'$ be hypercoverages on $\mathcal{C}$.
Then $\mathsf{E}$ and $\mathsf{E}'$ have the same plus construction, as a functor equipped with a natural transformation from the identity, if and only if $\bar{\mathsf{E}}=\bar{\mathsf{E}'}$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:covering-local}, the plus construction for $\mathsf{E}$ is determined by $\bar{\mathsf{E}}$.
Conversely, by Proposition~\ref{prop:theta}, $\bar{\mathsf{E}}$ is determined by the plus construction for $\mathsf{E}$.
\end{proof}

\section{Sheaves}
\label{sec:sheaves}

In this section, we show that small hypercoverages give left exact localisations, and that every left exact localisation is given by a hypercoverage, which may be large.
In classical mathematics, the associated sheaf can be obtained by iterating the plus construction.
We begin with this, because it also shows how the localisation depends on the size of the hypercovers.
Then we give another proof that does not refer to cardinals or ordinals.

\subsection{Convergence of the plus construction}

We use classical mathematics in this subsection.
Let $\kappa$ be a regular cardinal; we allow $\kappa=\aleph_0$.
We say that a diagram is \textbf{$\kappa$-small} if it is indexed by a $\kappa$-small simplicial set; for $\kappa=\aleph_0$, these are the finite diagrams.

\begin{definition}
\label{def:ary}
A hypercoverage $\mathsf{E}$ on $\mathcal{C}$ is \textbf{$\kappa$-ary} if, for every object $X$ in $\mathcal{C}$, every member of $\mathsf{E}(X)$ is the colimit of a $\kappa$-small diagram of representable presheaves.
\end{definition}

A $\kappa$-ary hypercoverage is automatically small, and every small hypercoverage is $\kappa$-ary for all sufficiently large regular cardinals $\kappa$.

Let $\mathsf{E}$ be a small hypercoverage on $\mathcal{C}$.
For each ordinal $\beta$, let $A^{(\beta)}$ be the result of iterating the plus construction for $\mathsf{E}$ $\beta$ times, starting with $A^{(0)}=A$, where we take colimits at limit ordinals.
Since the plus construction is left exact and colimits over limit ordinals preserve limits of finite diagrams, this is a left exact functor of $A$, equipped with a natural transformation $A\to A^{(\beta)}$.
If $A$ is an object in $\Psh(\mathcal{C})$, then so is $A^{(\beta)}$, because $\mathsf{E}$ is small.
For an infinite cardinal $\kappa$, we write $A^{(\kappa)}$ for $A^{(\beta)}$ where $\beta$ is the least ordinal of cardinality $\kappa$, and we write $\beta<\kappa$ to mean that an ordinal $\beta$ has cardinality less than $\kappa$.
For example, $A^{(\aleph_0)}$ is the result of iterating the plus construction $\omega$ times.

\begin{proposition}
\label{prop:convergence}
Suppose $\mathsf{E}$ is $\kappa$-ary.
\begin{enumerate}[label=(\roman*)]
  \item For every presheaf $A$ on $\mathcal{C}$, $A^{(\kappa)}$ is an $\mathsf{E}$-sheaf, and every morphism from $A$ to an $\mathsf{E}$-sheaf has an essentially unique extension along $A\to A^{(\kappa)}$.
  \item The functor $A\mapsto A^{(\kappa)}$ is left exact and preserves $\kappa$-filtered colimits.
\end{enumerate}
Thus the $\mathsf{E}$-sheaves form a left exact localisation of $\Psh(\mathcal{C})$, with $A^{(\kappa)}$ as the associated sheaf of $A$.
\end{proposition}

\begin{proof}
(i).
By Proposition~\ref{prop:unit} and induction on $\beta$, every morphism from $A$ to an $\mathsf{E}$-sheaf has an essentially unique extension along $A\to A^{(\beta)}$.
It remains to show that $A^{(\kappa)}$ is an $\mathsf{E}$-sheaf.

Let $U$ be a member of $\mathsf{E}(X)$ with $p\colon U\to h_X$, and let $\varphi_\beta\colon A^{(\beta)}(X)\to\Map(U,A^{(\beta)})$ be the map induced by $p$.
Since $U$ is the colimit of a $\kappa$-small diagram of representable presheaves and $\kappa$-filtered colimits in $\Spaces$ preserve limits of $\kappa$-small diagrams \cite[Proposition~5.3.3.3]{HTT}, $\Map(U,-)$ preserves $\kappa$-filtered colimits.
In particular, $\varphi_\kappa$ is the colimit of the maps $\varphi_\beta$ for $\beta<\kappa$.
Consider the diagram below,
\[
  \begin{tikzcd}
    A^{(\beta)}(X) \rar \dar[swap]{\varphi_\beta} &
    A^{(\beta + 1)}(X) \dar{\varphi_{\beta + 1}} \\
    \Map(U, A^{(\beta)}) \rar \urar[dashed] &
    \Map(U, A^{(\beta + 1)})
  \end{tikzcd}
\]
where the horizontal arrows are induced by the unit $A^{(\beta)}\to A^{(\beta+1)}$ and the diagonal arrow sends $s$ to $[U,s]$.
This is the diagram in Lemma~\ref{lem:well-pointed} for $A^{(\beta)}$, evaluated at $(X,U)$.
So the two triangles commute, and the resulting homotopy for the square is the evident one.
Thus, given a commutative square consisting of maps $\partial\Delta^n\to A^{(\beta)}(X)$ and $\Delta^n\to\Map(U,A^{(\beta)})$, there is a lift $\Delta^n\to A^{(\beta+1)}(X)$ after passing to the next stage.
The $\infty$-groupoid of such squares for a given map $\varphi$ is the limit of a finite diagram of mapping spaces out of finite simplicial sets, so it preserves filtered colimits in $\varphi$.
Hence every such square for $\varphi_\kappa$, including the homotopy that makes it commute, comes from $\varphi_\beta$ for some $\beta<\kappa$, and therefore has a lift.
It follows that $\varphi_\kappa$ is an equivalence.

(ii).
We have already seen that the functor is left exact, and that $\Map(U,-)$ preserves $\kappa$-filtered colimits for every member $U$ of every $\mathsf{E}(X)$.
Since colimits commute with colimits, it follows that the plus construction preserves $\kappa$-filtered colimits, and hence so does the functor $A\mapsto A^{(\beta)}$ for every ordinal $\beta$.
\end{proof}

The argument is the same as for Grothendieck topologies; compare the proof of \cite[Proposition~6.2.2.7]{HTT}, and see \cite[Theorem~2.4.8]{ALS} for a more general convergence theorem.
If $\kappa=\aleph_0$, then the associated sheaf of $A$ is simply the colimit of the sequence $A\to A^+\to A^{++}\to\cdots$, and there is no iteration beyond $\omega$.
In general, neither the number of steps nor the bound in (ii) can be improved; see Example~\ref{ex:sharp}.
That a countable number of steps is not always enough is stated on the nLab \cite{nLab:plus}.

\subsection{Small hypercoverages}

Since every small hypercoverage is $\kappa$-ary for some $\kappa$, the following is a consequence of Propositions~\ref{prop:convergence} and~\ref{prop:covering-local} in classical mathematics.
The proof that we give is independent of the previous subsection.

\begin{theorem}
\label{thm:sheaves}
Let $\mathsf{E}$ be a small hypercoverage on $\mathcal{C}$.
Then the $\mathsf{E}$-sheaves form a left exact localisation of $\Psh(\mathcal{C})$, and $U\to h_X$ is inverted by it for every $\mathsf{E}$-hypercover $U$ of $X$.
\end{theorem}

\begin{proof}
Let $\Sigma$ be a family of morphisms, indexed by a small set, in which every $U\to h_X$ where $U$ is a member of $\mathsf{E}(X)$ occurs up to equivalence.
By \cite[Theorem~3.2.20]{ABFJ}, there is a factorisation system $(\mathcal{L},\mathcal{R})$ on $\Psh(\mathcal{C})$, where $\mathcal{R}$ is the class of the morphisms that are right orthogonal to every pullback of every member of $\Sigma$, such that $\mathcal{L}$ is closed under pullback, i.e.\ a modality.
We claim that a morphism $G\to h_X$ is a member of $\mathcal{R}$ if and only if $\Map_f(h_T,G)\to\Map_f(V,G)$ is an equivalence for every $f\colon T\to X$ in $\mathcal{C}$ and every member $V$ of $\mathsf{E}(T)$.
In other words, regarding $G$ as a presheaf on $\mathcal{C}_{/X}$, the condition is that $G$ is a sheaf for the hypercoverage on $\mathcal{C}_{/X}$ induced by $\mathsf{E}$.
Here we use the equivalence $(\mathcal{C}_{/X})_{/f}\simeq\mathcal{C}_{/T}$ for a morphism $f\colon T\to X$ in $\mathcal{C}$, so that the hypercovers of $f$ in $\mathcal{C}_{/X}$ are the $\mathsf{E}$-hypercovers of $T$ in $\mathcal{C}$.
The condition is clearly necessary.
For sufficiency, note that the morphisms that are left orthogonal to a given morphism are closed under colimits, and that colimits are preserved by pullback, so it is enough to consider pullbacks of members of $\Sigma$ along morphisms $h_{T'}\to h_T$.
These are $\mathsf{E}$-hypercovers by Lemma~\ref{lem:covering-closure}, so we may apply Proposition~\ref{prop:covering-local} to $\mathcal{C}_{/X}$.
By the same argument, $G\to1$ is a member of $\mathcal{R}$ if and only if $G$ is an $\mathsf{E}$-sheaf.
Thus the $\mathsf{E}$-sheaves form a reflective subcategory, where the reflection of $A$ is obtained by factorising $A\to1$.

Next, we show that $U\to h_X$ is a member of $\mathcal{L}$ for every $\mathsf{E}$-hypercover $U$ of $X$.
Let $U\to G\to h_X$ be its factorisation.
Then $U\to G$ is the reflection of $U$ in the sheaves on $\mathcal{C}_{/X}$.
But $h_X$ is the terminal presheaf on $\mathcal{C}_{/X}$, so it is a sheaf, and $U\to h_X$ is the reflection of $U$ by Proposition~\ref{prop:covering-local} applied to $\mathcal{C}_{/X}$.
Thus $G\to h_X$ is an equivalence.

It remains to be shown that the reflector is left exact.
By \cite[Theorem~4.1.9]{ABFJ}, it suffices to verify that the diagonal $U\to U\times_{h_X}U$ is a member of $\mathcal{L}$ for every member $U$ of $\mathsf{E}(X)$.
Since $\mathcal{L}$ is closed under colimits, we may check this after pulling back along a morphism $\langle x_0,x_1\rangle\colon h_T\to U\times_{h_X}U$, say over $f\colon T\to X$.
The pullback is the equaliser of two morphisms $h_T\to f^*U$ over $h_T$.
This is a limit of a finite diagram of $\mathsf{E}$-hypercovers of $T$, hence an $\mathsf{E}$-hypercover of $T$, and its projection to $h_T$ is therefore a member of $\mathcal{L}$.
\end{proof}

\begin{remark}
\label{rem:existence}
The proof uses the existence of the modality generated by a set of morphisms.
Classically, this is an application of the small object argument.
In homotopy type theory, localisation at a family of morphisms is constructed using higher inductive types, without choice and without ordinals \cite[Theorem~2.18]{RSS}.
In general, this only yields a reflective subuniverse, but localisation at a family of morphisms to $1$, which is called nullification, yields a modality \cite[Theorem~2.19]{RSS}.
The modality generated by $\Sigma$ is the nullification at the family of all the fibres of the members of $\Sigma$, in the internal sense.
\end{remark}

\subsection{Left exact localisations}

We now consider the converse.
Let $a$ be a left exact localisation of $\Psh(\mathcal{C})$.
For each object $X$ in $\mathcal{C}$, let $\mathsf{J}(X)$ be the full subcategory of $\Psh(\mathcal{C})_{/h_X}$ spanned by those $U\to h_X$ that are inverted by $a$.
We refer to the members of $\mathsf{J}(X)$ as the \textbf{$a$-hypercovers} of $X$.
We will see in Proposition~\ref{prop:congruence} that they form a saturated hypercoverage.

\begin{theorem}
\label{thm:converse}
The assignment $X\mapsto\mathsf{J}(X)$ is a hypercoverage on $\mathcal{C}$.
The $\mathsf{J}$-hypercovers are precisely the $a$-hypercovers, and the $\mathsf{J}$-sheaves are precisely the $a$-local presheaves.
\end{theorem}

\begin{proof}
Since $a$ is left exact, $\mathsf{J}(X)$ is closed under limits of finite diagrams in $\Psh(\mathcal{C})_{/h_X}$, and $f^*U$ is a member of $\mathsf{J}(T)$ for every member $U$ of $\mathsf{J}(X)$ and every $f\colon T\to X$.
Thus $\mathsf{J}$ is a hypercoverage, by Lemma~\ref{lem:closed}.

It is clear that every $a$-local presheaf is a $\mathsf{J}$-sheaf.
Conversely, every morphism $A\to B$ that is inverted by $a$ is the colimit of its pullbacks along the morphisms $h_X\to B$, and these are $a$-hypercovers.
So every $\mathsf{J}$-sheaf is right orthogonal to $A\to a A$, and is therefore $a$-local.

Finally, if $U$ is a $\mathsf{J}$-hypercover of $X$, then $\Map(h_X,Z)\to\Map(U,Z)$ is an equivalence for every $a$-local presheaf $Z$ by Proposition~\ref{prop:covering-local}, so $U\to h_X$ is inverted by $a$.
\end{proof}

By Proposition~\ref{prop:convergence}, the localisation given by a small hypercoverage is accessible.
The converse is Corollary~\ref{cor:accessible} below.

Usually, we do not need all $a$-hypercovers.
It is enough to have a refinement of each.

\begin{lemma}
\label{lem:refinement}
For each object $X$ in $\mathcal{C}$, let $\mathsf{E}(X)$ be a full subcategory of $\mathsf{J}(X)$ that contains $(h_X,\id)$.
Suppose, for every object $X$ in $\mathcal{C}$ and every $a$-hypercover $U$ of $X$, there are a member $V$ of $\mathsf{E}(X)$ and a morphism $V\to U$ over $h_X$.
\begin{enumerate}[label=(\roman*)]
  \item $\mathsf{E}$ is a hypercoverage on $\mathcal{C}$, and the inclusion $\mathsf{E}(X)\to\mathsf{J}(X)$ is coinitial for every object $X$ in $\mathcal{C}$.
  \item The $\mathsf{E}$-hypercovers are precisely the $a$-hypercovers, and the $\mathsf{E}$-sheaves are precisely the $a$-local presheaves.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $U$ be an $a$-hypercover of $X$ and let $f\colon T\to X$ be a morphism in $\mathcal{C}$.
Then $f^*U$ is a member of $\mathsf{J}(T)$.
Given a finite diagram in $\mathsf{E}(T)_{/f^*U}$, its limit in $\mathsf{J}(T)_{/f^*U}$ exists, because $\mathsf{J}(T)$ is closed under limits of finite diagrams in $\Psh(\mathcal{C})_{/h_T}$, and by hypothesis, the limit receives a morphism over $h_T$ from a member of $\mathsf{E}(T)$.
Hence $\mathsf{E}(T)_{/f^*U}$ is cofiltered.
Thus every $a$-hypercover is an $\mathsf{E}$-hypercover, and in particular, $\mathsf{E}$ is a hypercoverage.
Taking $f=\id_X$, we see that $\mathsf{E}(X)\to\mathsf{J}(X)$ is coinitial.

It is clear that every $a$-local presheaf is an $\mathsf{E}$-sheaf.
Conversely, every $\mathsf{E}$-sheaf is a $\mathsf{J}$-sheaf by Proposition~\ref{prop:covering-local}, and hence $a$-local by Theorem~\ref{thm:converse}.
Finally, if $U$ is an $\mathsf{E}$-hypercover of $X$, then $Z(X)\to\Map(U,Z)$ is an equivalence for every $a$-local presheaf $Z$ by Proposition~\ref{prop:covering-local}, so $U$ is an $a$-hypercover of $X$.
\end{proof}

\section{Saturated hypercoverages}
\label{sec:topologies}

Different hypercoverages can have the same sheaves.
Just as a Grothendieck topology is a coverage that is as large as possible, we now consider hypercoverages that are as large as possible.
One of the closure properties of Grothendieck topologies is that every sieve that contains a covering sieve is covering.
This is false for presheaves over $h_X$ in general, and has to be modified.

Let $\mathsf{J}$ be an assignment to each object $X$ in $\mathcal{C}$ of a (possibly large) full subcategory $\mathsf{J}(X)$ of $\Psh(\mathcal{C})_{/h_X}$.
In this section, we require $\mathsf{J}(X)$ to be closed under equivalence.
We say that a morphism $A\to B$ in $\Psh(\mathcal{C})$ is \textbf{locally in $\mathsf{J}$} if $h_X\times_BA\to h_X$ is a member of $\mathsf{J}(X)$ for every object $X$ in $\mathcal{C}$ and every morphism $h_X\to B$.

\begin{definition}
\label{def:topology}
A \textbf{saturated hypercoverage} on $\mathcal{C}$ is an assignment $\mathsf{J}$ as above that satisfies the following axioms.
\begin{enumerate}[label=(T\arabic*)]
  \item\label{T1} $(h_X,\id)$ is a member of $\mathsf{J}(X)$.
  \item\label{T2} If $U$ is a member of $\mathsf{J}(X)$, then $f^*U$ is a member of $\mathsf{J}(T)$ for every $f\colon T\to X$ in $\mathcal{C}$.
  \item\label{T3} Given a morphism $U\to V$ of presheaves over $h_X$ that is locally in $\mathsf{J}$, $U$ is a member of $\mathsf{J}(X)$ if and only if $V$ is a member of $\mathsf{J}(X)$.
  \item\label{T4} If $U$ is a member of $\mathsf{J}(X)$, then the diagonal $U\to U\times_{h_X}U$ is locally in $\mathsf{J}$.
  \item\label{T5} The morphisms that are locally in $\mathsf{J}$ are closed under colimits in the $(\infty, 1)$-category of morphisms in $\Psh(\mathcal{C})$.
\end{enumerate}
\end{definition}

By \ref{T2}, a presheaf $U$ over $h_X$ is a member of $\mathsf{J}(X)$ if and only if $U\to h_X$ is locally in $\mathsf{J}$.
By Lemma~\ref{lem:T-limits} below, a saturated hypercoverage is indeed a hypercoverage.
We do not claim that the axioms are independent.

\begin{proposition}
\label{prop:congruence}
The assignment sending $\mathsf{J}$ to the class of morphisms that are locally in $\mathsf{J}$ is a bijection from the saturated hypercoverages on $\mathcal{C}$ to the congruences on $\Psh(\mathcal{C})$ in the sense of \cite[Definition~4.2.1]{ABFJ}.
In particular, for every left exact localisation $a$ of $\Psh(\mathcal{C})$, the $a$-hypercovers form a saturated hypercoverage on $\mathcal{C}$, and $a$ is determined by it.
\end{proposition}

\begin{proof}
By \cite[Definition~3.2.8 and Proposition~4.2.3]{ABFJ}, a class of morphisms in $\Psh(\mathcal{C})$ is a congruence if and only if it contains the equivalences and is closed under composition, pullback, diagonals and colimits.
If $\mathsf{J}$ is a saturated hypercoverage, then the morphisms locally in $\mathsf{J}$ have these properties: closure under pullback holds by definition, and the others follow from \ref{T1}, \ref{T3}, \ref{T4} and \ref{T5} respectively, after pulling back to representable presheaves.
In the case of the diagonal of a morphism $A\to B$ that is locally in $\mathsf{J}$, we first pull back along the composite $h_X\to A\times_BA\to B$, so that we may apply \ref{T4} to the member $h_X\times_BA$ of $\mathsf{J}(X)$.
Conversely, given a congruence, let $\mathsf{J}(X)$ consist of its members with codomain $h_X$.
Since every morphism of presheaves is a colimit of its pullbacks to representable presheaves, the given congruence consists of the morphisms that are locally in $\mathsf{J}$, so \ref{T1}, \ref{T2}, \ref{T4} and \ref{T5} are clear, and \ref{T3} holds because congruences have the two-out-of-three property.
The last part is a special case.
\end{proof}

The saturated hypercoverages that arise from left exact localisations are characterised in Theorem~\ref{thm:classification}, and we describe the smallest saturated hypercoverage that contains a given small hypercoverage in Section~\ref{sec:saturation}.

\begin{example}
\label{ex:grothendieck}
Let $\mathsf{E}$ be an assignment to each object $X$ in $\mathcal{C}$ of a set $\mathsf{E}(X)$ of sieves on $X$, and suppose $\mathsf{E}$ satisfies \ref{T1} and \ref{T2}.
Then \ref{T4} holds trivially.
Consider \ref{T3} for sieves $U\subseteq V$ on $X$.
The hypothesis says that $f^*U$ is a member of $\mathsf{E}(T)$ for every member $f\colon T\to X$ of $V$.
So one half of \ref{T3} is transitivity.
The other half implies that every sieve $V$ that contains a member $U$ of $\mathsf{E}(X)$ is itself a member of $\mathsf{E}(X)$, because $U\to V$ is locally in $\mathsf{E}$ by \ref{T2}.
Therefore \ref{T1}, \ref{T2} and the restriction of \ref{T3} to sieves amount to the usual axioms for a Grothendieck topology.

However, although every Grothendieck topology is a hypercoverage by Example~\ref{ex:sieves}, it is not saturated in the sense of Definition~\ref{def:topology} unless only the maximal sieves are covering, because \ref{T3} also applies to presheaves that are not sieves.
Indeed, let $S$ be a covering sieve on $X$, and let $V$ be the presheaf over $h_X$ obtained by glueing two copies of $h_X$ along $S$.
Every morphism $h_T\to V$ factors through one of the two copies, and the pullback of $S\to V$ along either of them is $S\to h_X$, so $S\to V$ is locally in $\mathsf{E}$ by \ref{T2}.
Thus \ref{T3} would require $V$ to be a member of $\mathsf{E}(X)$, but $V$ is not a sieve unless $S=h_X$.
What is true is that the sieves that are members of a saturated hypercoverage form a Grothendieck topology.
We return to the relationship between the two notions in Proposition~\ref{prop:traditional}.
\end{example}

\begin{lemma}
\label{lem:T-limits}
Let $\mathsf{E}$ be an assignment as above that satisfies \ref{T1} to \ref{T4}.
\begin{enumerate}[label=(\roman*)]
  \item Every morphism between members of $\mathsf{E}(X)$ over $h_X$ is locally in $\mathsf{E}$.
  \item $\mathsf{E}(X)$ is closed under limits of finite diagrams in $\Psh(\mathcal{C})_{/h_X}$.
  \item $\mathsf{E}$ is a hypercoverage on $\mathcal{C}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i).
A morphism $U\to V$ over $h_X$ is the composite of $U\to U\times_{h_X}V$ and $U\times_{h_X}V\to V$.
These are pullbacks of $V\to V\times_{h_X}V$ and $U\to h_X$ respectively, so they are locally in $\mathsf{E}$ by \ref{T4} and \ref{T2}.
The claim follows, because by \ref{T3} the morphisms that are locally in $\mathsf{E}$ are closed under composition.

(ii).
Given morphisms $U\to V$ and $U'\to V$ in $\mathsf{E}(X)$, the projection $U\times_VU'\to U'$ is locally in $\mathsf{E}$ by (i), so $U\times_VU'$ is a member of $\mathsf{E}(X)$ by \ref{T3}.
By \ref{T1}, $\mathsf{E}(X)$ also contains the terminal object of $\Psh(\mathcal{C})_{/h_X}$.

(iii).
In view of (ii) and \ref{T2}, this is a special case of Lemma~\ref{lem:closed}.
\end{proof}

Unlike the other axioms, \ref{T5} has no counterpart in the definition of Grothendieck topology.
It does not follow from the other axioms.

\begin{example}
\label{ex:finite-spectra}
Let $\mathcal{X}$ be the $(\infty, 1)$-category of parametrised spectra, i.e.\ pairs $(K,M)$ where $K$ is an $\infty$-groupoid and $M$ is a functor from $K$ to the $(\infty, 1)$-category of spectra.
This can be identified with the $(\infty, 1)$-category of $1$-excisive functors from finite pointed $\infty$-groupoids to $\Spaces$, so it is an $\infty$-topos \cite[Remark~6.1.1.11]{HA}.
Let $\mathbb{S}$ be the sphere spectrum, let $M_k$ be the direct sum of $k$ copies of $\mathbb{S}$ for each natural number $k$, and let $M$ be the direct sum of countably many copies of $\mathbb{S}$.
Let $\mathcal{C}$ be a small full subcategory of $\mathcal{X}$ that is closed under limits of finite diagrams and contains $(1,\mathbb{S})$ and $(1,M)$, such that the functor $a\colon\Psh(\mathcal{C})\to\mathcal{X}$ that preserves colimits and extends the inclusion is a left exact localisation.
By the proof of \cite[Proposition~6.1.5.3]{HTT}, we may take the $\tau$-compact objects in $\mathcal{X}$ for a suitable regular cardinal $\tau$.
Note that the representable presheaves on $\mathcal{C}$ are $a$-local.

Let $\mathsf{E}(X)$ consist of those $U\to h_X$ for which $a U\to a h_X$ is an equivalence on underlying $\infty$-groupoids and the fibre of the morphism of spectra over each point is a finite spectrum.
Limits of finite diagrams in $\mathcal{X}$ are computed on underlying $\infty$-groupoids first and then fibrewise, so \ref{T1}, \ref{T2} and \ref{T4} hold.
For \ref{T3}, note that the functor sending $(K,M)$ to $K$ preserves colimits, because it is left adjoint to the functor sending $K$ to $(K,0)$.
Since $V$ is the colimit of the $h_T$ over all morphisms $h_T\to V$, it follows that every connected component of the $\infty$-groupoid underlying $a V$ meets the image of the one underlying $a h_T$ for some $h_T\to V$.
So if $U\to V$ is locally in $\mathsf{E}$, then $a U\to a V$ is an equivalence on underlying $\infty$-groupoids, and the fibre of the morphism of spectra over each point is finite.
Finite spectra have the two-out-of-three property in fibre sequences, so \ref{T3} holds as well.

But \ref{T5} fails.
Indeed, $\mathcal{C}$ contains the terminal object $(1,0)$ and the finite products $(1,M_k)$, and the morphisms $h_{(1,M_k)}\to h_{(1,0)}$ are locally in $\mathsf{E}$.
Let $D$ be the colimit of the $h_{(1,M_k)}$ with respect to the inclusions $M_k\to M_{k+1}$.
Then $a D\simeq(1,M)$, and $M$ is not a finite spectrum, so $D\to h_{(1,0)}$ is not locally in $\mathsf{E}$.
\end{example}

To conclude this section, we compare our notion of hypercover with the traditional one.
Let $\mathsf{E}$ be a Grothendieck topology on $\mathcal{C}$, and let $\mathbf{Sh}(\mathcal{C},\mathsf{E})$ be the $\infty$-topos of sheaves.
We say that a morphism in $\Psh(\mathcal{C})$ is \textbf{$\mathsf{E}$-locally surjective} if it becomes an effective epimorphism in $\mathbf{Sh}(\mathcal{C},\mathsf{E})$.
A \textbf{traditional $\mathsf{E}$-hypercover} of an object $X$ in $\mathcal{C}$ is a simplicial object $U_\bullet$ in $\Psh(\mathcal{C})_{/h_X}$ such that every $U_n$ is a coproduct of representable presheaves and the morphism $U_n\to(\mathrm{cosk}_{n-1}U_\bullet)_n$ is $\mathsf{E}$-locally surjective for every $n\ge0$, where the coskeleton is formed in $\Psh(\mathcal{C})_{/h_X}$.

\begin{proposition}
\label{prop:traditional}
Assume classical mathematics.
Let $a$ be an accessible left exact localisation of $\Psh(\mathcal{C})$, and let $\mathsf{E}(X)$ be the set of sieves on $X$ that are $a$-hypercovers of $X$.
\begin{enumerate}[label=(\roman*)]
  \item $\mathsf{E}$ is a Grothendieck topology on $\mathcal{C}$, and every $a$-hypercover of $X$ is the colimit of a traditional $\mathsf{E}$-hypercover of $X$.
  \item The colimit of every traditional $\mathsf{E}$-hypercover of every object in $\mathcal{C}$ is an $a$-hypercover if and only if every $a$-local presheaf is hypercomplete as an object in $\mathbf{Sh}(\mathcal{C},\mathsf{E})$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i).
By \cite[Propositions~6.2.2.17 and~6.5.2.19]{HTT}, $\mathsf{E}$ is a Grothendieck topology, and the $a$-local presheaves form a cotopological localisation of $\mathbf{Sh}(\mathcal{C},\mathsf{E})$.
Hence every morphism that is inverted by $a$ becomes $\infty$-connected in $\mathbf{Sh}(\mathcal{C},\mathsf{E})$ \cite[Proposition~6.5.2.16]{HTT}.

Let $U$ be a presheaf over $h_X$ such that $U\to h_X$ becomes $\infty$-connected in $\mathbf{Sh}(\mathcal{C},\mathsf{E})$.
There is a simplicial object $U_\bullet$ in $\Psh(\mathcal{C})_{/U}$ with colimit $U$ such that every $U_n$ is a coproduct of representable presheaves and $U_n\to(\mathrm{cosk}_{n-1}U_\bullet)_n$ is an effective epimorphism for every $n\ge0$, where the coskeleton is formed in $\Psh(\mathcal{C})_{/U}$.
Indeed, we may construct $U_\bullet$ by induction.
Given $U_\bullet$ in degrees less than $n$, let $M_n$ be $(\mathrm{cosk}_{n-1}U_\bullet)_n$, formed in $\Psh(\mathcal{C})_{/U}$, and let $U_n$ be the coproduct of the degenerate summands, i.e.\ one copy of each non-degenerate summand in degree $m$ for each $m<n$ and each surjection from $\{0,\ldots,n\}$ to $\{0,\ldots,m\}$ that preserves order, and a coproduct of representable presheaves equipped with an effective epimorphism to $M_n$.
The colimit is $U$ because $\Psh(\mathcal{C})$ is hypercomplete.

Let $M'_n$ be $(\mathrm{cosk}_{n-1}U_\bullet)_n$, formed in $\Psh(\mathcal{C})_{/h_X}$ instead.
If $n=0$, then $M_n\to M'_n$ is $U\to h_X$.
If $n\ge1$, then
\[
  M_n \simeq M'_n \times_{U^{S^{n-1}}} U
\]
where the power is formed in $\Psh(\mathcal{C})_{/h_X}$ and $U\to U^{S^{n-1}}$ is the diagonal, so $M_n\to M'_n$ is a pullback of the diagonal.
Since $U\to h_X$ becomes $\infty$-connected, so does the diagonal, and hence so does $M_n\to M'_n$.
Thus $U_\bullet$ is a traditional $\mathsf{E}$-hypercover of $X$.

(ii).
If $U_\bullet$ is a traditional $\mathsf{E}$-hypercover of $X$ with colimit $U$, then $U\to h_X$ becomes $\infty$-connected in $\mathbf{Sh}(\mathcal{C},\mathsf{E})$ \cite[Lemma~6.5.3.11]{HTT}.
So if every $a$-local presheaf is hypercomplete, then $U$ is an $a$-hypercover of $X$.
Conversely, suppose the colimits of traditional $\mathsf{E}$-hypercovers are $a$-hypercovers, and let $A\to B$ be an $\infty$-connected morphism in $\mathbf{Sh}(\mathcal{C},\mathsf{E})$.
For every morphism $h_X\to B$, the projection $h_X\times_BA\to h_X$ becomes $\infty$-connected in $\mathbf{Sh}(\mathcal{C},\mathsf{E})$, so $h_X\times_BA$ is the colimit of a traditional $\mathsf{E}$-hypercover of $X$ by the argument for (i), and is therefore an $a$-hypercover of $X$.
Hence $A\to B$ is inverted by $a$, and it follows that every $a$-local presheaf is hypercomplete.
\end{proof}

Thus, a Grothendieck topology does not determine what the hypercovers are, but only what they can be.
Among the saturated hypercoverages given by accessible left exact localisations with a given underlying topology, the smallest one is generated by the covering sieves, and its sheaves are the sheaves in the usual sense, whereas the largest one consists of the colimits of all traditional hypercovers, and its sheaves are the hypersheaves in the usual sense.
We will see an infinite family of examples in between in Section~\ref{sec:goodwillie}.

\section{One-step sheafification}
\label{sec:one-step}

\subsection{The formula}

Let $a$ be a left exact localisation of $\Psh(\mathcal{C})$, and let $\mathsf{J}(X)$ be the $(\infty, 1)$-category of $a$-hypercovers of $X$, as in Section~\ref{sec:sheaves}.

\begin{theorem}
\label{thm:one-step}
Let $A$ be a presheaf on $\mathcal{C}$, and let $X$ be an object in $\mathcal{C}$.
The canonical map
\[
  \varinjlim_{U : \mathsf{J}(X)^{\op}} \Map(U, A) \to (a A)(X)
\]
is an equivalence.
More generally, if $\mathcal{U}\to\mathsf{J}(X)$ is a coinitial functor, then $(a A)(X)$ is the colimit of $\Map(U,A)$ over $\mathcal{U}^{\op}$.
\end{theorem}

\begin{proof}
The map is induced by $\Map(U,A)\to\Map(U,a A)\simeq(a A)(X)$.
It suffices to show that the fibre over each $x\colon h_X\to a A$ is contractible.
Since colimits in $\Spaces$ are preserved by pullback, this fibre is the colimit of the fibres of the maps $\Map(U,A)\to(a A)(X)$.
Let $U_x=h_X\times_{a A}A$.
The projection $U_x\to h_X$ is a pullback of $A\to a A$, so $U_x$ is a member of $\mathsf{J}(X)$.
The fibre of $\Map(U,A)\to(a A)(X)$ over $x$ is the space of morphisms $U\to A$ equipped with a homotopy between $U\to A\to a A$ and $U\to h_X\to a A$, i.e.\ $\Map_X(U,U_x)$.
Therefore the fibre of the colimit is the colimit of a representable functor on $\mathsf{J}(X)^{\op}$, which is contractible.
The second part follows by the definition of coinitial functors.
\end{proof}

In particular, the colimit is small even if $\mathsf{J}(X)$ is not.

The first result of this kind is Verdier's hypercovering theorem \cite[Exposé~V, Théorème~7.4.1(4)]{SGA4}.
To see the connection, let $\mathsf{E}$ be a Grothendieck topology on an ordinary category $\mathcal{C}$, let $a$ be the reflector for hypersheaves, let $M$ be a presheaf of abelian groups on $\mathcal{C}$ with associated sheaf $\widetilde{M}$, and take $A$ to be the presheaf of Eilenberg--Mac~Lane spaces $K(M,n)$.
Then $\pi_0((a A)(X))$ is the sheaf cohomology group $H^n(X,\widetilde{M})$, i.e.\ the cohomology of $\widetilde{M}$ on the site $\mathcal{C}_{/X}$.
On the other hand, if $U$ is the colimit of a traditional $\mathsf{E}$-hypercover $U_\bullet$ of $X$, then $\pi_0(\Map(U,A))$ is the $n$th cohomology group of the cochain complex obtained by evaluating $M$ on $U_\bullet$, where the value of $M$ at a coproduct of representable presheaves is the product of its values at the summands.
By Proposition~\ref{prop:traditional}, these $U$ are precisely the $a$-hypercovers of $X$, so the theorem says that $H^n(X,\widetilde{M})$ is the filtered colimit of these groups.
Verdier's theorem for the site $\mathcal{C}_{/X}$ expresses $H^n(X,\widetilde{M})$ as the filtered colimit of the same groups over the homotopy category of simplicial hypercovers, assuming that the site has pullbacks and binary products.
We do not compare the two ways of indexing the colimit here.
Note that the coefficients $M$ do not have to form a sheaf, so already in its original form, the theorem is about computing the associated sheaf in one step.
Verdier also shows that the hypercovers that are $r$-coskeletal suffice in degree $n$ if $r>n$ \cite[Exposé~V, Théorème~7.4.1(3)]{SGA4}.
This is not a bound on size in the sense of Section~\ref{sec:saturation}, because there is no restriction on the number of representable summands in each simplicial degree.

The proof of Theorem~\ref{thm:one-step} shows more.
Every pair $(U,s)$ consisting of an $a$-hypercover $U$ of $X$ and a morphism $s\colon U\to A$ has a canonical morphism to the pair $(U_x,s_x)$, where $x$ is the section of $a A$ represented by $(U,s)$ and $s_x\colon U_x\to A$ is the projection.
So there is a canonical representative for each section of $a A$, and no colimit is needed.
We say that a morphism $U\to B$ is \textbf{relatively $a$-local} if the evident morphism $U\to B\times_{a B}a U$ is an equivalence.

\begin{proposition}
\label{prop:closed-spans}
For every presheaf $A$ on $\mathcal{C}$ and every object $X$ in $\mathcal{C}$, $(a A)(X)$ is equivalent to the $\infty$-groupoid of presheaves $U$ equipped with a relatively $a$-local morphism $\langle p,s\rangle\colon U\to h_X\times A$ such that $p\colon U\to h_X$ is an $a$-hypercover of $X$.
\end{proposition}

\begin{proof}
Given $x\colon h_X\to a A$, let $U_x=h_X\times_{a A}A$ as before.
The morphism $U_x\to h_X\times A$ is a pullback of the diagonal $a A\to a A\times a A$.
Morphisms between $a$-local presheaves are relatively $a$-local, and relatively $a$-local morphisms are closed under pullback because $a$ is left exact.
Hence $U_x\to h_X\times A$ is relatively $a$-local.

Conversely, given $\langle p,s\rangle\colon U\to h_X\times A$ as in the statement, we get a morphism $x\colon h_X\to a h_X\simeq a U\to a A$.
Since $a U\simeq a h_X$, the hypothesis that $\langle p,s\rangle$ is relatively $a$-local says that
\[
  U \simeq (h_X \times A) \times_{a h_X \times a A} a h_X \simeq h_X \times_{a A} A
\]
i.e.\ $U\simeq U_x$ over $h_X\times A$.
If $U=U_{x'}$ to begin with, then the restrictions of $x$ and $x'$ along $p$ are both identified with the composite $U\to A\to a A$, so $x\simeq x'$, because the map $\Map(h_X,a A)\to\Map(U,a A)$ induced by $p$ is an equivalence.
These constructions are natural in $x$ and in $U$ respectively, so they are mutually inverse.
\end{proof}

\begin{remark}
Theorem~\ref{thm:one-step} and Proposition~\ref{prop:closed-spans} give two ways to think about a section of $a A$ over $X$.
In the first, it is a span from $h_X$ to $A$ whose left leg is an $a$-hypercover, up to refinement, which one could call an anafunctor.
In the second, it is a span with a closure property, which one could call a functional relation.
Shulman uses the same two descriptions, for ordinary categories, to construct exact completions \cite[Sections~7 and~8]{Shulman}.
\end{remark}

\subsection{When one step is enough}

Let $\mathsf{E}$ be a small hypercoverage on $\mathcal{C}$, let $a$ be the associated left exact localisation, and let $\mathsf{J}(X)$ be the $(\infty, 1)$-category of $a$-hypercovers of $X$.
By Theorem~\ref{thm:sheaves}, every $\mathsf{E}$-hypercover of $X$ is an $a$-hypercover of $X$.

\begin{theorem}
\label{thm:criterion}
The following are equivalent.
\begin{enumerate}[label=(\roman*)]
  \item For every presheaf $A$ on $\mathcal{C}$, $A^+$ is an $\mathsf{E}$-sheaf.
  \item For every object $X$ in $\mathcal{C}$, every $a$-hypercover of $X$ is an $\mathsf{E}$-hypercover of $X$.
  \item For every object $X$ in $\mathcal{C}$, the inclusion $\mathsf{E}(X)\to\mathsf{J}(X)$ is coinitial.
  \item For every object $X$ in $\mathcal{C}$ and every $a$-hypercover $U$ of $X$, there are a member $V$ of $\mathsf{E}(X)$ and a morphism $V\to U$ over $h_X$.
\end{enumerate}
If these conditions hold, then $\eta_A\colon A\to A^+$ exhibits $A^+$ as the associated sheaf of $A$.
\end{theorem}

\begin{proof}
(i) $\Rightarrow$ (ii).
By Proposition~\ref{prop:unit}, $\eta_A$ exhibits $A^+$ as the reflection of $A$ in the $\mathsf{E}$-sheaves.
So if $U$ is an $a$-hypercover of $X$, then $U^+\to(h_X)^+$ is an equivalence, and $U$ is an $\mathsf{E}$-hypercover of $X$ by Proposition~\ref{prop:theta}.

(ii) $\Rightarrow$ (iii).
Let $U$ be an $a$-hypercover of $X$.
Then $U$ is an $\mathsf{E}$-hypercover of $X$, so $\mathsf{E}(X)_{/U}$ is cofiltered, and therefore weakly contractible.

(iii) $\Rightarrow$ (iv).
Weakly contractible $(\infty, 1)$-categories are inhabited.

(iv) $\Rightarrow$ (i).
By Lemma~\ref{lem:refinement}, the inclusion $\mathsf{E}(X)\to\mathsf{J}(X)$ is coinitial for every object $X$ in $\mathcal{C}$, so $A^+\simeq a A$ by Theorem~\ref{thm:one-step}.
\end{proof}

Condition (iv) appears to be much weaker than the others, and it is the easiest to verify in practice.
Anel and Leena Subramaniam give a sufficient condition of a different kind: the plus construction for a class of morphisms is idempotent if the class consists of $\kappa$-small objects in the arrow category for some regular cardinal $\kappa$, is closed under $\kappa$-small colimits, and satisfies a weak form of closure under composition \cite[Proposition~2.4.17]{ALS}.

On the other hand, (ii) says that $\bar{\mathsf{E}}=\mathsf{J}$.
Here, $\bar{\mathsf{E}}$ is the largest hypercoverage with the same plus construction as $\mathsf{E}$, and $\mathsf{J}$ is the largest hypercoverage with the same sheaves as $\mathsf{E}$, so one step is enough if and only if they agree.

\begin{example}
\label{ex:classical}
Suppose every member of every $\mathsf{E}(X)$ is a sieve, and let $\mathsf{E}'(X)$ be the set of covering sieves on $X$ for the Grothendieck topology generated by $\mathsf{E}$.
A sieve on $X$ is an $\mathsf{E}$-hypercover of $X$ if and only if it contains a member of $\mathsf{E}(X)$.
So if every member of $\mathsf{E}'(X)$ contains a member of $\mathsf{E}(X)$, then $\mathsf{E}$ and $\mathsf{E}'$ have the same plus construction.
This is the case if $\mathsf{E}$ consists of the sieves generated by the covering families in a pretopology, so the classical plus construction depends only on the topology.
There are two different reasons why one step may not be enough.
\begin{enumerate}[label=(\alph*)]
  \item There may be too few sieves in $\mathsf{E}$.
  For example, let $\mathcal{C}$ be the partially ordered set $\{V<U<X\}$, let $\mathsf{E}(X)=\{h_U,h_X\}$, let $\mathsf{E}(U)=\{h_V,h_U\}$, and let $\mathsf{E}(V)=\{h_V\}$.
  This is a hypercoverage, and the sheaves are the constant presheaves.
  We have $A^+(X)\simeq A(U)$ and $A^+(U)\simeq A(V)$, so we have to apply the plus construction twice.
  On the other hand, $h_V$ is a member of $\mathsf{E}'(X)$, and the plus construction for $\mathsf{E}'$ yields the constant presheaf with value $A(V)$ in one step.

  \item Even if $\mathsf{E}=\mathsf{E}'$, there can be $a$-hypercovers that are not $\mathsf{E}'$-hypercovers.
  Suppose $\mathcal{C}$ is an ordinary category with pullbacks, let $(X_i\to X\mid i\in I)$ be a covering family, and let $R_{i,j}$ be a covering sieve on $X_i\times_XX_j$ for each pair $(i,j)$.
  Let $U$ be the presheaf of sets obtained from $\sum_{i\in I}h_{X_i}$ by identifying the two projections on each $R_{i,j}$.
  Then $U\to h_X$ is locally bijective, so $U$ is an $a$-hypercover of $X$, but in general it is not an $\mathsf{E}'$-hypercover.
  For example, let $\mathcal{C}$ be the partially ordered set $\{0<D<Y,Z<X\}$, where $X$ is covered by $Y$ and $Z$ and $D$ is covered by $0$.
  If we take the sieve generated by $0$ on $Y\times_XZ=D$ and the maximal sieves on $Y$ and $Z$, then $U$ is the pushout of $h_Y$ and $h_Z$ over $h_0$.
  Every covering sieve on $X$ contains $Y$ and $Z$, but the restrictions to $D$ of the unique elements of $U(Y)$ and $U(Z)$ are different, so there is no morphism from a covering sieve to $U$ over $h_X$.

  For a presheaf of sets $A$, a morphism $U\to A$ is a family of elements of the $A(X_i)$ that is only \emph{locally} compatible, namely on the given sieves $R_{i,j}$, whereas the members of $\mathsf{E}'(X)$ only account for families that are compatible.
  This is why the classical plus construction has to be applied twice for presheaves of sets: the first step makes locally compatible families compatible, and the second step glues them.
  This explanation is given by Lurie \cite[Section~6.5.3]{HTT}, who also states, without proof, that for presheaves on a topological space, the analogous colimit over all hypercovers in the traditional sense is the hypercompletion of the associated sheaf.
\end{enumerate}
\end{example}

\subsection{Constructing the localisation}

In the results above, the existence of the localisation $a$ is either assumed or taken from Theorem~\ref{thm:sheaves}.
For truncated presheaves, the one-step construction gives a direct proof; in general, it does so under an additional hypothesis.

\begin{theorem}
\label{thm:truncated}
Let $\mathsf{E}$ be an assignment as in Section~\ref{sec:topologies} that satisfies \ref{T1} to \ref{T4}, and let
\[
  A^+(X) = \varinjlim_{U : \mathsf{E}(X)^{\op}} \Map(U, A)
\]
be the corresponding plus construction.
Suppose that $A^+(X)$ is equivalent to a small $\infty$-groupoid for every presheaf $A$ on $\mathcal{C}$ and every object $X$ in $\mathcal{C}$.
If $A$ is $n$-truncated for some $n\ge-2$, then:
\begin{enumerate}[label=(\roman*)]
  \item The morphism $\eta_A\colon A\to A^+$ is locally in $\mathsf{E}$.
  \item The presheaf $A^+$ is an $\mathsf{E}$-sheaf, and $\eta_A$ exhibits it as the reflection of $A$ in the $\mathsf{E}$-sheaves.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:T-limits}, we may use the results of Section~\ref{sec:plus}.
For a presheaf $G$ over $h_X$, let $G^\sharp=h_X\times_{(h_X)^+}G^+$, again a presheaf over $h_X$.
As in the proof of Proposition~\ref{prop:theta}, for $f\colon T\to X$, the fibre of $G^\sharp(T)\to h_X(T)$ over $f$ is the colimit of $\Map_f(V,G)$ over $\mathsf{E}(T)^{\op}$.
The functor $G\mapsto G^\sharp$ preserves limits of finite diagrams of presheaves over $h_X$, and $f^*(G^\sharp)\simeq(f^*G)^\sharp$ for every morphism $f\colon T\to X$ in $\mathcal{C}$.

(i).
We prove the following claim by induction on $n\ge-2$: for every object $X$ in $\mathcal{C}$, every $n$-truncated morphism $G\to h_X$ and every section $\alpha$ of $G^\sharp\to h_X$, the presheaf $Q=h_X\times_{G^\sharp}G$ is a member of $\mathsf{E}(X)$.
Given this, let $x\colon h_X\to A^+$ be a morphism and apply the claim to $G=h_X\times A$ and $\alpha=\langle\id,x\rangle$, noting that $G^\sharp\simeq h_X\times A^+$.
Then $Q\simeq h_X\times_{A^+}A$, as required.

If $n=-2$, then $Q\simeq h_X$ and there is nothing to prove.
Suppose $n\ge-1$.
The value of $\alpha$ at $\id_X$ is represented by some morphism $s\colon V\to G$ over $h_X$, where $V$ is a member of $\mathsf{E}(X)$.
By Lemma~\ref{lem:well-pointed}, applied naturally to $G\to h_X$, the restriction of $\alpha$ to $V$ is the composite of $s$ with the unit $G\to G^\sharp$, as morphisms over $h_X$, so $s$ induces a morphism $V\to Q$ over $h_X$.
We will show that $V\to Q$ is locally in $\mathsf{E}$.
By \ref{T3}, this implies that $Q$ is a member of $\mathsf{E}(X)$.

Let $q\colon h_T\to Q$ be a morphism, lying over $f\colon T\to X$, and let $g\colon h_T\to G$ be its image.
We must show that $h_T\times_QV$ is a member of $\mathsf{E}(T)$.
Since $f^*V$ is a member of $\mathsf{E}(T)$, by \ref{T3} it suffices to show that $h_T\times_QV\to f^*V$ is locally in $\mathsf{E}$.
Let $v\colon h_{T'}\to f^*V$ be a morphism, and let $G'$ be the presheaf over $h_{T'}$ of homotopies between the two elements of $G$ over $T'$ given by $s\circ v$ and $g$, i.e.\ the equaliser of two sections of the pullback of $G$ to $h_{T'}$.
Then $G'\to h_{T'}$ is $(n-1)$-truncated.
By left exactness, $(G')^\sharp$ is the presheaf of homotopies between the images of $s\circ v$ and $g$ in $G^\sharp$.
Both elements lift to $Q$, so we are given such a homotopy, i.e.\ a section $\alpha'$ of $(G')^\sharp\to h_{T'}$.
Now, the pullback of $h_T\times_QV\to f^*V$ along $v$ is the presheaf of homotopies between the two elements of $Q$, which is $h_{T'}\times_{(G')^\sharp}G'$.
This is a member of $\mathsf{E}(T')$ by the induction hypothesis.

(ii).
First, we show that $B^+\to C^+$ is an equivalence for every morphism $B\to C$ that is locally in $\mathsf{E}$.
Let $c$ be an element of $C^+(X)$, represented by a morphism $V\to C$ where $V$ is a member of $\mathsf{E}(X)$.
By Lemma~\ref{lem:T-limits}, $\mathsf{E}(X)$ has finite products, so the projection $\mathsf{E}(X)_{/V}\to\mathsf{E}(X)$ has a right adjoint and is therefore coinitial.
Hence the fibre of $B^+(X)\to C^+(X)$ over $c$ is the colimit of $\Map_{/V}(V',V\times_CB)$ over all $V'$ in $(\mathsf{E}(X)_{/V})^{\op}$.
But $V\times_CB\to V$ is locally in $\mathsf{E}$, so $V\times_CB$ is a member of $\mathsf{E}(X)$ by \ref{T3}, and the colimit is contractible.

Thus $(\eta_A)^+\colon A^+\to A^{++}$ is an equivalence by (i), and $\eta_{A^+}$ is an equivalence by Lemma~\ref{lem:well-pointed}.
Hence $A^+$ is an $\mathsf{E}$-sheaf, and it has the required universal property, by Proposition~\ref{prop:unit}.
\end{proof}

The proof does not use choice: the member $V$ of $\mathsf{E}(X)$ is only used to verify that $Q$ is a member of $\mathsf{E}(X)$, which is a property of $Q$, and \ref{T3} replaces the usual argument in which one has to choose a cover for each member of a cover.
The hypothesis that the plus construction yields small presheaves is needed because the members of $\mathsf{E}(X)$ are small presheaves: we have to know that $Q$ is small before we can apply \ref{T3}, and $Q$ is defined in terms of $G^+$.
If we are willing to use the existence of associated sheaves for Grothendieck topologies, then we can do without it, and we see that only the sieves in $\mathsf{E}$ matter for truncated presheaves.

\begin{proposition}
\label{prop:truncated-topology}
Let $\mathsf{E}$ be an assignment as in Section~\ref{sec:topologies} that satisfies \ref{T1} to \ref{T4}, and let $b$ be the left exact localisation given by the Grothendieck topology that consists of the sieves in $\mathsf{E}$.
If $A$ is an $n$-truncated presheaf on $\mathcal{C}$ for some $n\ge-2$, then $A\to A^+$ exhibits $A^+$ as $b A$.
In particular, $A^+$ is small, and (i) and (ii) in Theorem~\ref{thm:truncated} hold for $A$.
\end{proposition}

\begin{proof}
First, note that the sieves in $\mathsf{E}$ do form a Grothendieck topology.
In view of \ref{T1} and \ref{T2}, it suffices to verify that a sieve $R$ on $X$ is a member of $\mathsf{E}(X)$ if there is a sieve $S$ in $\mathsf{E}(X)$ such that $f^*R$ is a member of $\mathsf{E}(T)$ for every $f\colon T\to X$ in $S$.
The hypothesis says that $R\cap S\to S$ is locally in $\mathsf{E}$, so $R\cap S$ is a member of $\mathsf{E}(X)$ by \ref{T3}.
But $R\cap S\to R$ is also locally in $\mathsf{E}$, by \ref{T2}, so $R$ is a member of $\mathsf{E}(X)$ by \ref{T3} again.

Next, we show that every morphism that is locally in $\mathsf{E}$ becomes $\infty$-connected in the $\infty$-topos of $b$-local presheaves.
Let $V$ be a member of $\mathsf{E}(X)$, and let $S$ be the image of $V\to h_X$.
For every morphism $f\colon h_T\to S$, we have $h_T\times_SV\simeq f^*V$, so $V\to S$ is locally in $\mathsf{E}$ by \ref{T2}, and hence $S$ is a member of $\mathsf{E}(X)$ by \ref{T3}.
So $S\to h_X$ is inverted by $b$, and $b V\to b h_X$ is an effective epimorphism.
If $A\to B$ is locally in $\mathsf{E}$, then it follows that its pullback along every morphism $h_X\to B$ becomes an effective epimorphism, and since $B$ receives an effective epimorphism from the coproduct of all these $h_X$, we see that $A\to B$ itself becomes an effective epimorphism.
By \ref{T4}, the morphisms that are locally in $\mathsf{E}$ are closed under diagonals, so the claim follows by \cite[Proposition~6.5.1.18]{HTT}.

We now show by induction on $n\ge-2$ that every presheaf $U$ over $h_X$ such that $U\to h_X$ is $n$-truncated and inverted by $b$ is a member of $\mathsf{E}(X)$.
If $n=-2$, this is \ref{T1}.
Suppose $n\ge-1$, and let $S$ be the image of $U\to h_X$.
As a functor to the $\infty$-topos of $b$-local presheaves, $b$ is left exact and preserves colimits, so it preserves images, and hence $S\to h_X$ is inverted by $b$, i.e.\ $S$ is a member of $\mathsf{E}(X)$.
By \ref{T3}, it suffices to show that $U\to S$ is locally in $\mathsf{E}$.
Let $h_T\to S$ be a morphism, and let $D=h_T\times_SU$.
Then $D\to h_T$ is $n$-truncated and inverted by $b$, and it has a section $s\colon h_T\to D$, because $U\to S$ is an effective epimorphism in $\Psh(\mathcal{C})$, i.e.\ objectwise surjective on connected components.
The morphism $s$ is a pullback of the diagonal $D\to D\times_{h_T}D$, so it is $(n-1)$-truncated, and it is also inverted by $b$.
So its pullbacks to representable presheaves are members of $\mathsf{E}$ by the induction hypothesis, i.e.\ $s$ is locally in $\mathsf{E}$.
Hence $D$ is a member of $\mathsf{E}(T)$ by \ref{T1} and \ref{T3}, as required.

Finally, let $A$ be $n$-truncated.
Then $b A$ is $n$-truncated as well \cite[Proposition~5.5.6.16]{HTT}, so $(b A)(X)\to\Map(V,b A)$ is an equivalence for every member $V$ of $\mathsf{E}(X)$, because $b V\to b h_X$ is $\infty$-connected; see \cite[Corollary~6.5.1.14]{HTT}.
In other words, $b A$ is an $\mathsf{E}$-sheaf.
Moreover, for every morphism $x\colon h_X\to b A$, the projection $h_X\times_{b A}A\to h_X$ is $n$-truncated and inverted by $b$, so $h_X\times_{b A}A$ is a member of $\mathsf{E}(X)$ by the previous paragraph.
In particular, $A\to b A$ is locally in $\mathsf{E}$.
As in the proof of Theorem~\ref{thm:one-step}, the fibre of $A^+(X)\to(b A)(X)$ over $x$ is the colimit of $\Map_X(V,h_X\times_{b A}A)$ over all $V$ in $\mathsf{E}(X)^{\op}$, which is contractible.
So $A^+\simeq b A$, and the universal property with respect to all $\mathsf{E}$-sheaves is Proposition~\ref{prop:unit}.
\end{proof}

On the other hand, the hypothesis that $A$ is truncated cannot be omitted.

\begin{example}
\label{ex:untruncated}
Let $\mathcal{C}$, $a$, $\mathsf{E}$, $M$, $M_k$ and $D$ be as in Example~\ref{ex:finite-spectra}, so that $\mathsf{E}$ satisfies \ref{T1} to \ref{T4}.
The plus construction yields small presheaves, because there is a regular cardinal $\kappa$ such that the $\kappa$-compact members of $\mathsf{E}(X)$ are coinitial in $\mathsf{E}(X)$ for every object $X$ in $\mathcal{C}$.
To see this, first note that there is only a small set of morphisms $a V\to X$, up to equivalence, where $X$ is an object in $\mathcal{C}$ and $V$ is a member of $\mathsf{E}(X)$.
Indeed, if $X=(K,N)$, then such a morphism is given by a morphism of functors from $K$ to spectra with codomain $N$ and fibre $F$, where $F$ takes values in finite spectra; there is only a small set of such $F$, and for each $F$ the morphism is the fibre of some morphism $N\to\Sigma F$.
So we may choose an uncountable regular cardinal $\kappa$ such that all the $a V$ are $\kappa$-compact objects in $\mathcal{X}$ and the inclusion of $\mathcal{X}$ in $\Psh(\mathcal{C})$ preserves $\kappa$-filtered colimits.
Then $a$ preserves $\kappa$-compact objects.

Let $V$ be a member of $\mathsf{E}(X)$, and write $V$ as the colimit of a $\kappa$-filtered diagram of $\kappa$-compact presheaves $V_i$.
We work in $\mathcal{X}_{/a V}$, where $a V$ is the terminal object and the colimit of the $a V_i$, and where $a V$ and the $a V_i$ are still $\kappa$-compact, because filtered colimits preserve pullbacks.
Since $a V$ is $\kappa$-compact, there is a morphism $a V\to a V_{i_0}$ for some $i_0$, and since the $a V_i$ are $\kappa$-compact, we can continue as in the proof of Theorem~\ref{thm:size} to get a sequence $i_0\to i_1\to\cdots$ such that every $a V_{i_n}\to a V_{i_{n+1}}$ factors through $a V$.
Let $V'$ be the colimit of the sequence $(V_{i_n})$.
Then $V'$ is $\kappa$-compact and $V'\to V$ is inverted by $a$, so $V'$ is a member of $\mathsf{E}(X)$.
Applying this to the limits of finite diagrams in $\mathsf{E}(X)_{/V}$, which exist by Lemma~\ref{lem:T-limits}, we see that the $\kappa$-compact members of $\mathsf{E}(X)$ equipped with a morphism to $V$ constitute a cofiltered $(\infty, 1)$-category, as required.

Let $X=(1,M)$ and $Y=(1,0)$, let $r\colon X\to Y$ and $s\colon Y\to X$ be the unique morphisms, and let $A=h_X$.
We claim that $A^+$ is not an $\mathsf{E}$-sheaf.

First, if $Z$ is an $\mathsf{E}$-sheaf, then $Z(Y)\to Z(X)$ is an equivalence.
Indeed, the $h_{(1,M_k)}$ are members of $\mathsf{E}(Y)$, so $Z(Y)\to\Map(D,Z)$ is an equivalence, and the evident morphism $D\to h_X$ is inverted by $a$, so it exhibits $D$ as a member of $\mathsf{E}(X)$ and $Z(X)\to\Map(D,Z)$ is also an equivalence.
Since $r\circ s=\id_Y$, it follows that every element of $Z(X)$ is invariant under $s\circ r\colon X\to X$.

Now suppose $A^+$ is an $\mathsf{E}$-sheaf.
Then the elements $\id_X$ and $s\circ r$ of $A(X)$ have the same image in $A^+(X)$.
Since $\mathsf{E}(X)$ is cofiltered, there is a member $p\colon V\to h_X$ of $\mathsf{E}(X)$ such that $p$ and $h_{s\circ r}\circ p$ are homotopic.
Let $F$ be the spectrum such that $a V\simeq(1,F)$.
Since $h_X$ is $a$-local, the morphism $F\to M$ induced by $p$ is null-homotopic, so its fibre is equivalent to $F\oplus\Sigma^{-1}M$.
But the fibre is a finite spectrum, by the definition of $\mathsf{E}(X)$, so $\Sigma^{-1}M$ is a retract of a finite spectrum.
Hence $M$ is a compact object in the $(\infty, 1)$-category of spectra, and its identity factors through some $M_k$.
This is a contradiction, because $\pi_0(M)$ is not finitely generated.
\end{example}

What is missing in this example is \ref{T5}, i.e.\ closure under colimits.

\begin{proposition}
\label{prop:saturated}
Assume classical mathematics.
Let $\mathsf{J}$ be a saturated hypercoverage on $\mathcal{C}$ such that $A^+(X)$ is equivalent to a small $\infty$-groupoid for every presheaf $A$ on $\mathcal{C}$ and every object $X$ in $\mathcal{C}$.
Then the $\mathsf{J}$-sheaves form a left exact localisation of $\Psh(\mathcal{C})$, and $\eta_A\colon A\to A^+$ exhibits $A^+$ as the associated sheaf of $A$ for every presheaf $A$ on $\mathcal{C}$.
\end{proposition}

\begin{proof}
By Propositions~\ref{prop:plus} and~\ref{prop:unit}, it suffices to show that $A^+$ is a $\mathsf{J}$-sheaf.
Let $\mathcal{L}$ be the class of morphisms that are locally in $\mathsf{J}$.
By Proposition~\ref{prop:congruence}, $\mathcal{L}$ is a congruence, so it is closed under pullback, colimits and pushout, and it has the two-out-of-three property.
For each presheaf $A$, let $\mathcal{L}_A$ be the full subcategory of $\Psh(\mathcal{C})_{A/}$ spanned by the members $A\to A'$ of $\mathcal{L}$.
It has colimits of all small diagrams.
Indeed, given a small diagram of members $A\to A_i$ of $\mathcal{L}$ indexed by $\mathcal{I}$, the morphism $\varinjlim_{\mathcal{I}}A\to\varinjlim_{i:\mathcal{I}}A_i$ is a member of $\mathcal{L}$, and so is its pushout along $\varinjlim_{\mathcal{I}}A\to A$, which is the required colimit.

Let $B$ be the colimit of the $A'$ over $\mathcal{L}_A$, computed in a larger universe.
As usual, we assume that the original universe is a Grothendieck universe that is a member of the larger one, so that its cardinality is a regular cardinal $\kappa$ in the larger universe, and `small' means `$\kappa$-small'.
Since $\mathcal{L}_A$ has colimits of small diagrams, it is $\kappa$-filtered, and $\kappa$-filtered colimits preserve $\kappa$-small limits \cite[Proposition~5.3.3.3]{HTT}.
Every small presheaf $U$ on $\mathcal{C}$ is the colimit of a $\kappa$-small diagram of representable presheaves, so $\Map(U,B)$ is the colimit of $\Map(U,A')$ over $\mathcal{L}_A$.
Moreover, given a member $A\to A_0$ of $\mathcal{L}$, we may compute these colimits over $\mathcal{L}_{A_0}$ instead, because the two-out-of-three property implies that $\mathcal{L}_{A_0}$ is the $(\infty, 1)$-category of objects in $\mathcal{L}_A$ under $A_0$.

First, we show that $\Map(V,B)\to\Map(U,B)$ is an equivalence for every member $U\to V$ of $\mathcal{L}$.
Every morphism $U\to B$ is represented by a morphism $U\to A_0$ for some member $A\to A_0$ of $\mathcal{L}$.
The fibre over it is the colimit over $\mathcal{L}_{A_0}$ of the $\infty$-groupoids of extensions of $U\to A_0\to A'$ along $U\to V$, or equivalently, of morphisms $A_0+_UV\to A'$ under $A_0$.
But $A_0\to A_0+_UV$ is a pushout of $U\to V$, so it is a member of $\mathcal{L}$.
Thus the fibre is the colimit of a corepresentable functor on $\mathcal{L}_{A_0}$, which is contractible.

In particular, $B$ is a $\mathsf{J}$-sheaf in the larger universe.
We now show that the induced morphism $A^+\to B$ is an equivalence.
As in the proof of Theorem~\ref{thm:one-step}, the fibre of $A^+(X)\to B(X)$ over $x\colon h_X\to B$ is the colimit of $\Map_X(U,h_X\times_BA)$ over all $U$ in $\mathsf{J}(X)^{\op}$.
Suppose $x$ is represented by a morphism $h_X\to A_0$ where $A\to A_0$ is a member of $\mathcal{L}$.
Then $h_X\times_BA$ is the colimit of $h_X\times_{A'}A$ over $\mathcal{L}_{A_0}$, and each of these is a member of $\mathsf{J}(X)$, because $A\to A'$ is a member of $\mathcal{L}$.
So the colimit of $\Map_X(U,h_X\times_{A'}A)$ over $\mathsf{J}(X)^{\op}$ is contractible for each $A'$.
Since the members $U$ of $\mathsf{J}(X)$ are small, $\Map_X(U,h_X\times_BA)$ is the colimit of $\Map_X(U,h_X\times_{A'}A)$ over $\mathcal{L}_{A_0}$.
Interchanging the two colimits, we see that the fibre in question is the classifying space of $\mathcal{L}_{A_0}$, which is contractible because $\mathcal{L}_{A_0}$ has an initial object.
\end{proof}

It follows that left exact localisations of $\Psh(\mathcal{C})$ can be described entirely in terms of hypercoverages.

\begin{theorem}
\label{thm:classification}
Assume classical mathematics.
The assignment sending a left exact localisation $a$ of $\Psh(\mathcal{C})$ to the saturated hypercoverage given by the $a$-hypercovers is a bijection from the left exact localisations of $\Psh(\mathcal{C})$ to the saturated hypercoverages $\mathsf{J}$ on $\mathcal{C}$ such that $A^+(X)$ is equivalent to a small $\infty$-groupoid for every presheaf $A$ on $\mathcal{C}$ and every object $X$ in $\mathcal{C}$.
\end{theorem}

\begin{proof}
Let $a$ be a left exact localisation of $\Psh(\mathcal{C})$.
By Proposition~\ref{prop:congruence}, the $a$-hypercovers form a saturated hypercoverage, and $a$ is determined by it.
The corresponding $A^+(X)$ is equivalent to $(a A)(X)$, by Theorem~\ref{thm:one-step}, so it is small.

Now let $\mathsf{J}$ be a saturated hypercoverage with the stated property, and let $a$ be the left exact localisation given by Proposition~\ref{prop:saturated}, so that the $a$-local presheaves are the $\mathsf{J}$-sheaves and $a A\simeq A^+$.
We have to show that the members of $\mathsf{J}(X)$ are precisely the $a$-hypercovers of $X$.
By the definition of $\mathsf{J}$-sheaves, every member of $\mathsf{J}(X)$ is an $a$-hypercover of $X$.
For the converse, let $\mathcal{L}$, $\mathcal{L}_A$ and $\kappa$ be as in the proof of Proposition~\ref{prop:saturated}.
We claim that $\eta_A\colon A\to A^+$ is a member of $\mathcal{L}$ for every presheaf $A$ on $\mathcal{C}$.
Given this, let $U$ be an $a$-hypercover of $X$.
Then $U^+\to(h_X)^+$ is an equivalence, and $\eta_U$ and $\eta_{h_X}$ are members of $\mathcal{L}$, so $U\to h_X$ is a member of $\mathcal{L}$ by the two-out-of-three property, i.e.\ $U$ is a member of $\mathsf{J}(X)$.

To prove the claim, recall that $A^+$ is the colimit of the $A'$ over $\mathcal{L}_A$.
Since $\mathcal{L}_A$ is weakly contractible, it is also the colimit in the $(\infty, 1)$-category of presheaves under $A$.
Since $A$ and $A^+$ are small and $\mathcal{L}_A$ is $\kappa$-filtered, the $\infty$-groupoid of morphisms $A^+\to A^+$ under $A$ is the colimit of the $\infty$-groupoids of morphisms $A^+\to A'$ under $A$.
In particular, the identity on $A^+$ factors, as a morphism under $A$, through $A'$ for some member $A\to A'$ of $\mathcal{L}$.
Thus $\eta_A$ is a retract of a member of $\mathcal{L}$.
But $\mathcal{L}$ is closed under retracts, because it is closed under colimits, and a retract is the colimit of the sequence obtained by iterating the corresponding idempotent.
\end{proof}

Anel, Biedermann, Finster and Joyal \cite[Section~4.2]{ABFJ} remark that it is not known whether every left exact localisation of an $\infty$-topos is accessible.
Theorem~\ref{thm:classification} does not depend on the answer.

\begin{question}
\label{q:untruncated}
Is there a proof of Proposition~\ref{prop:saturated} that does not use choice?
\end{question}

\section{The saturation of a hypercoverage}
\label{sec:saturation}

Let $\mathsf{E}$ be a small hypercoverage on $\mathcal{C}$, let $a$ be the associated left exact localisation, and let $\mathsf{J}(X)$ be the $(\infty, 1)$-category of $a$-hypercovers of $X$.
In this section, we give an explicit description of $\mathsf{J}$ in terms of $\mathsf{E}$, and we use it to estimate the size of the hypercovers that are needed for one-step sheafification.
We use classical mathematics throughout this section.
Let $\kappa$ be a regular cardinal; as in Section~\ref{sec:sheaves}, we allow $\kappa=\aleph_0$.

\subsection{Iterated hypercovers}

First, note that $\mathsf{J}$ is the smallest saturated hypercoverage that contains $\mathsf{E}$.
Indeed, by \cite[Theorem~4.2.11]{ABFJ}, the smallest congruence that contains $U\to h_X$ for every member $U$ of every $\mathsf{E}(X)$ consists of the morphisms that are inverted by some left exact localisation $a'$.
Every $a'$-local presheaf is an $\mathsf{E}$-sheaf, hence $a$-local, and conversely every $a$-local presheaf is $a'$-local because $a$ inverts the members of that congruence.
So $a'=a$, and the claim follows by Proposition~\ref{prop:congruence}.
We refer to $\mathsf{J}$ as the \textbf{saturation} of $\mathsf{E}$.

This does not tell us what the members of $\mathsf{J}(X)$ look like.
There is a description of the congruence generated by an arbitrary class of morphisms: one adds all the iterated diagonals and their pullbacks, and then closes under composition and under colimits in the arrow category \cite[Corollary~4.2.13]{ABFJ}.
We are looking for a description that takes advantage of the fact that $\mathsf{E}$ is a hypercoverage.
In the case of ordinary coverages, there is a familiar explicit description of the saturation: a sieve is covering for the Grothendieck topology generated by a coverage if and only if it contains the sieve generated by the leaves of a tree in which every branch is finite and the children of each node that is not a leaf are given by a cover.
Here, the leaves have to be marked, because a node that is covered by the empty family has no children, but it is not a leaf.
Compare \cite[Section~A.2]{Low:thesis}, where the condition that every branch is finite is missing from the definition of tree.
In other words, we first close under composition, and then we add every sieve that contains one of those already obtained.
We will see that there is a similar description in general.

To compose hypercovers, we start with a member $U$ of $\mathsf{E}(X)$, choose a diagram of representable presheaves $h_{X_p}$ with colimit $U$, and choose a hypercover $V_p$ of each $X_p$.
The new feature is that the diagram also contains the objects by which the members of a covering family overlap, and these have to be covered as well, in a compatible way.

\begin{definition}
\label{def:iterated}
The \textbf{iterated $\mathsf{E}$-hypercovers} of \textbf{size $\kappa$} are defined inductively by the following rules.
\begin{itemize}
  \item Every trivial hypercover of $X$ is an iterated $\mathsf{E}$-hypercover of $X$ of size $\kappa$.

  \item Let $U$ be a member of $\mathsf{E}(X)$, and suppose $U$ is the colimit of a $\kappa$-small diagram of representable presheaves $h_{X_p}$ over $h_X$.
  Let $(V_p)$ be a diagram of presheaves of the same shape equipped with a natural transformation $V_p\to h_{X_p}$, such that $V_p$ is an iterated $\mathsf{E}$-hypercover of $X_p$ of size $\kappa$ for every $p$.
  Then the colimit of the $V_p$, equipped with the composite $\varinjlim_pV_p\to U\to h_X$, is an iterated $\mathsf{E}$-hypercover of $X$ of size $\kappa$.
\end{itemize}
We write $\mathsf{E}^\ast_\kappa(X)$ for the full subcategory of $\Psh(\mathcal{C})_{/h_X}$ spanned by the iterated $\mathsf{E}$-hypercovers of $X$ of size $\kappa$.
\end{definition}

Thus, iterated $\mathsf{E}$-hypercovers are built according to trees in which every branch is finite.
If $\kappa=\aleph_0$, then the trees themselves are finite, but in general there need not be a bound on the lengths of the branches.

Recall that $A^{(\beta)}$ is the result of iterating the plus construction for $\mathsf{E}$ $\beta$ times, and that $A^{(\kappa)}$ is the associated sheaf of $A$ if $\mathsf{E}$ is $\kappa$-ary (Proposition~\ref{prop:convergence}).

\begin{lemma}
\label{lem:trees}
Suppose $\mathsf{E}$ is $\kappa$-ary.
For each presheaf $G$ over $h_X$ and each ordinal $\beta$, let $G^{\langle\beta\rangle}=h_X\times_{(h_X)^{(\beta)}}G^{(\beta)}$.
Given a section $g$ of $G^{\langle\beta\rangle}\to h_X$, there are a member $V$ of $\mathsf{E}^\ast_\kappa(X)$, a section $v$ of $V^{\langle\beta\rangle}\to h_X$, and a morphism $V\to G$ over $h_X$ such that the induced morphism $V^{\langle\beta\rangle}\to G^{\langle\beta\rangle}$ sends $v$ to $g$.
\end{lemma}

\begin{proof}
Since the functor $A\mapsto A^{(\beta)}$ is left exact, the functor $G\mapsto G^{\langle\beta\rangle}$ preserves limits of finite diagrams of presheaves over $h_X$, and $(f^*G)^{\langle\beta\rangle}\simeq f^*(G^{\langle\beta\rangle})$ for every morphism $f\colon T\to X$ in $\mathcal{C}$.
Let $\mathcal{G}_\beta$ be the $(\infty, 1)$-category of triples $(X,G,g)$ as in the statement, where a morphism $(T,H,h)\to(X,G,g)$ consists of a morphism $f\colon T\to X$ in $\mathcal{C}$, a morphism $H\to f^*G$ over $h_T$, and a homotopy between the image of $h$ and the restriction of $g$.
It follows that the triples with a fixed $X$ have limits of finite diagrams, and that these are preserved by pullback along morphisms in $\mathcal{C}$.
We have to show that every object $(X,G,g)$ in $\mathcal{G}_\beta$ receives a morphism over $\id_X$ from an object $(X,V,v)$ where $V$ is a member of $\mathsf{E}^\ast_\kappa(X)$.
We proceed by induction on $\beta$.

If $\beta=0$, then $G^{\langle0\rangle}=G$ and we may take $(X,V,v)=(X,h_X,\id)$.
If $\beta$ is a limit ordinal, then the $\infty$-groupoid of sections of $G^{\langle\beta\rangle}\to h_X$ is the colimit of the $\infty$-groupoids of sections of $G^{\langle\gamma\rangle}\to h_X$ for $\gamma<\beta$, because filtered colimits preserve fibres, so $g$ comes from a section of $G^{\langle\gamma\rangle}\to h_X$ for some $\gamma<\beta$, and the claim follows by the induction hypothesis.

Now suppose the claim holds for $\beta$, and let $(X,G,g)$ be an object in $\mathcal{G}_{\beta+1}$.
Since colimits over $\mathsf{E}(X)^{\op}$ preserve pullbacks, the $\infty$-groupoid of sections of $G^{\langle\beta+1\rangle}\to h_X$, i.e.\ the fibre of $G^{\langle\beta+1\rangle}(X)\to h_X(X)$ over $\id_X$, is the colimit of $\Map_X(U,G^{\langle\beta\rangle})$ over $\mathsf{E}(X)^{\op}$.
So $g$ is represented by a morphism $s\colon U\to G^{\langle\beta\rangle}$ over $h_X$ where $U$ is a member of $\mathsf{E}(X)$.
Choose a $\kappa$-small diagram of representable presheaves $h_{X_p}$ over $h_X$ with colimit $U$, indexed by $\mathcal{P}$.
We may assume that $\mathcal{P}$ is an ordinary category and that $\mathcal{P}_{p/}$ is a finite partially ordered set for every object $p$ in $\mathcal{P}$.
Indeed, if $\kappa=\aleph_0$, then we may assume that $\mathcal{P}$ is itself a finite partially ordered set \cite[Variant~4.2.3.16]{HTT}.
Otherwise, we may replace $\mathcal{P}$ first with its category of simplices, and then with the opposite of the category whose objects are the simplices of the nerve of the latter and whose morphisms are the injective face maps; see the proof of \cite[Variant~4.2.3.15]{HTT}.

For each object $p$ in $\mathcal{P}$, let $G_p$ be the pullback of $G$ to $h_{X_p}$, and let $g_p$ be the section of $(G_p)^{\langle\beta\rangle}\to h_{X_p}$ given by the restriction of $s$.
This defines a functor $\mathcal{P}\to\mathcal{G}_\beta$.
We construct another functor $\mathcal{P}\to\mathcal{G}_\beta$, sending $p$ to $(X_p,V_p,v_p)$ where $V_p$ is a member of $\mathsf{E}^\ast_\kappa(X_p)$, together with a natural transformation $(X_p,V_p,v_p)\to(X_p,G_p,g_p)$ over the identity of $p\mapsto X_p$.
We proceed by induction on the maximal length of a chain in $\mathcal{P}_{p/}$; note that this decreases along every non-identity morphism in $\mathcal{P}$.
Suppose the construction is complete for all objects for which this length is less than $n$, and let $p$ be an object for which it is $n$.
For every non-identity morphism $p\to q$ in $\mathcal{P}$, we have the pullback of $(X_q,V_q,v_q)$ to $X_p$, which is an object over $(X_p,G_p,g_p)$.
These form a finite diagram, because $\mathcal{P}_{p/}$ is finite.
Let $(X_p,L_p,l_p)$ be its limit in the $(\infty, 1)$-category of objects over $(X_p,G_p,g_p)$ with the same $X_p$; if the diagram is empty, this is $(X_p,G_p,g_p)$ itself.
By the hypothesis on $\beta$, there are a member $V_p$ of $\mathsf{E}^\ast_\kappa(X_p)$ and a morphism $(X_p,V_p,v_p)\to(X_p,L_p,l_p)$ over the identity.
This is what is needed to extend the construction to $p$, because a non-empty chain of non-identity morphisms in $\mathcal{P}$ that starts at $p$ is the same thing as a chain in the partially ordered set of non-identity morphisms $p\to q$, and since there are no non-identity morphisms between objects for which the length is $n$, we can extend it to all of them.

Let $V$ be the colimit of the $V_p$.
By definition, it is a member of $\mathsf{E}^\ast_\kappa(X)$.
The morphisms $V_p\to G_p\to G$ induce a morphism $V\to G$ over $h_X$, and the morphisms $h_{X_p}\to(V_p)^{\langle\beta\rangle}\to V^{\langle\beta\rangle}$ induce a morphism $U\to V^{\langle\beta\rangle}$ over $h_X$.
The composite of $U\to V^{\langle\beta\rangle}$ and $V^{\langle\beta\rangle}\to G^{\langle\beta\rangle}$ is $s$.
Therefore the section $v$ of $V^{\langle\beta+1\rangle}\to h_X$ represented by $U\to V^{\langle\beta\rangle}$ is sent to $g$.
So we have a morphism $(X,V,v)\to(X,G,g)$ in $\mathcal{G}_{\beta+1}$ over $\id_X$, as required.
\end{proof}

\begin{theorem}
\label{thm:saturation}
Let $\mathsf{E}$ be a $\kappa$-ary hypercoverage on $\mathcal{C}$, and let $\mathsf{J}$ be its saturation.
\begin{enumerate}[label=(\roman*)]
  \item For every object $X$ in $\mathcal{C}$, every iterated $\mathsf{E}$-hypercover of $X$ of size $\kappa$ is a member of $\mathsf{J}(X)$, and the inclusion $\mathsf{E}^\ast_\kappa(X)\to\mathsf{J}(X)$ is coinitial.
  \item $\mathsf{E}^\ast_\kappa$ is a hypercoverage on $\mathcal{C}$, and a presheaf $U$ over $h_X$ is a member of $\mathsf{J}(X)$ if and only if it is an $\mathsf{E}^\ast_\kappa$-hypercover of $X$, i.e.\ if and only if the colimit
  \[
    \varinjlim_{V : \mathsf{E}^\ast_\kappa(T)^{\op}} \Map_f(V, U)
  \]
  is contractible for every morphism $f\colon T\to X$ in $\mathcal{C}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i).
The morphisms that are inverted by $a$ are closed under colimits and composition, so the first claim follows by induction.

Next, we show that, for every member $U$ of $\mathsf{J}(X)$, there are a member $V$ of $\mathsf{E}^\ast_\kappa(X)$ and a morphism $V\to U$ over $h_X$.
By Proposition~\ref{prop:convergence}, $U^{(\kappa)}\to(h_X)^{(\kappa)}$ is an equivalence, so $U^{\langle\kappa\rangle}\to h_X$ has a section, and we may apply Lemma~\ref{lem:trees} to the least ordinal of cardinality $\kappa$.
Hence the inclusion $\mathsf{E}^\ast_\kappa(X)\to\mathsf{J}(X)$ is coinitial, by Lemma~\ref{lem:refinement}.

(ii).
By Lemma~\ref{lem:refinement} again, $\mathsf{E}^\ast_\kappa$ is a hypercoverage, and the $\mathsf{E}^\ast_\kappa$-hypercovers of $X$ are precisely the members of $\mathsf{J}(X)$.
The last part is Lemma~\ref{lem:contractible}.
\end{proof}

Thus, the saturation of $\mathsf{E}$ is obtained in two steps: first we iterate the members of $\mathsf{E}$, and then we add every presheaf over $h_X$ for which the space of lifts becomes contractible in the colimit over refinements by the hypercovers already obtained.
For sieves, contractibility amounts to the existence of lifts, and we recover the familiar description.

\begin{corollary}
\label{cor:sieves}
Let $\mathsf{E}$ be a $\kappa$-ary hypercoverage on $\mathcal{C}$ with saturation $\mathsf{J}$, and let $R$ be a sieve on an object $X$ in $\mathcal{C}$.
Then $R$ is a member of $\mathsf{J}(X)$ if and only if there are an iterated $\mathsf{E}$-hypercover $V$ of $X$ of size $\kappa$ and a morphism $V\to R$ over $h_X$, i.e.\ if and only if $R$ contains the image of $V\to h_X$.
\end{corollary}

\begin{proof}
If $R$ is a member of $\mathsf{J}(X)$, then such a $V$ exists by Theorem~\ref{thm:saturation}.
Conversely, given such a $V$, the morphism $a R\to a h_X$ is a monomorphism, because $a$ is left exact, and it has a section, because $a V\to a h_X$ is an equivalence.
Hence it is an equivalence.
\end{proof}

\subsection{How many hypercovers are needed}

If $\kappa$ is uncountable, then we also say that an $\infty$-groupoid or an $(\infty, 1)$-category is \textbf{$\kappa$-small} if it is equivalent to one that is given by a $\kappa$-small simplicial set; compare \cite[Proposition~5.4.1.2]{HTT}.

We say that a presheaf on $\mathcal{C}$ is \textbf{$\kappa$-small} if it is a member of the smallest class of presheaves that contains the representable presheaves and is closed under colimits of $\kappa$-small diagrams, and we also say \textbf{finite} instead of $\aleph_0$-small.
We write $\mathsf{J}_\kappa(X)$ for the full subcategory of $\mathsf{J}(X)$ spanned by the $\kappa$-small $a$-hypercovers of $X$.

\begin{theorem}
\label{thm:estimate}
Let $\kappa$ be a regular cardinal, let $\mathsf{E}$ be a $\kappa$-ary hypercoverage on $\mathcal{C}$, and let $a$ be the associated left exact localisation.
Then
\[
  (a A)(X) \simeq \varinjlim_{U : \mathsf{J}_\kappa(X)^{\op}} \Map(U, A)
\]
for every presheaf $A$ on $\mathcal{C}$ and every object $X$ in $\mathcal{C}$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:one-step}, it suffices to show that the inclusion $\mathsf{J}_\kappa(X)\to\mathsf{J}(X)$ is coinitial.
By induction, every iterated $\mathsf{E}$-hypercover of $X$ of size $\kappa$ is a member of $\mathsf{J}_\kappa(X)$.
So by Theorem~\ref{thm:saturation}, every member of $\mathsf{J}(X)$ receives a morphism from a member of $\mathsf{J}_\kappa(X)$, and the claim follows by Lemma~\ref{lem:refinement}.
\end{proof}

In short, if we start with hypercovers that are colimits of finite diagrams of representable presheaves, then finite hypercovers are enough, if we start with countable diagrams, then countable hypercovers are enough, and so on.
There is no condition on $\mathcal{C}$, and it does not matter how many hypercovers there are in $\mathsf{E}$.
On the other hand, it is essential that $\mathsf{E}$ is a hypercoverage; see Example~\ref{ex:sharp}.

The theorem bounds the size of the individual hypercovers.
We can also bound their number.

\begin{corollary}
\label{cor:count}
Let $\kappa$, $\mathsf{E}$ and $a$ be as in Theorem~\ref{thm:estimate}, let $X$ be an object in $\mathcal{C}$, and let $\mu$ be an infinite cardinal such that $\mu^{<\kappa}=\mu$ and $\mathcal{C}_{/X}$ is $\mu^+$-small.
\begin{enumerate}[label=(\roman*)]
  \item $\mathsf{J}_\kappa(X)$ is $\mu^+$-small.
  In particular, up to equivalence, at most $\mu$ hypercovers are needed to compute $(a A)(X)$.
  \item If $\kappa=\mu=\aleph_0$, then there is a sequence $\cdots\to U_2\to U_1\to U_0$ of finite $a$-hypercovers of $X$ such that $(a A)(X)\simeq\varinjlim_k\Map(U_k,A)$ for every presheaf $A$ on $\mathcal{C}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i).
Note that $\kappa\le\mu$, because $\mu^\mu>\mu$.
We regard presheaves over $h_X$ as presheaves on $\mathcal{C}_{/X}$.
Since $\kappa\le\mu$, the $\mu^+$-small $\infty$-groupoids are closed under $\kappa$-small colimits, so every $\kappa$-small presheaf over $h_X$ takes values in $\mu^+$-small $\infty$-groupoids.
Since $\mu^{<\kappa}=\mu$, they are also closed under $\kappa$-small limits, so $\Map_X(U,V)$ is $\mu^+$-small for all $\kappa$-small presheaves $U$ and $V$ over $h_X$.
It remains to count equivalence classes.
We obtain all $\kappa$-small presheaves over $h_X$ by starting with the representable ones and adding the colimits of all $\kappa$-small diagrams $\kappa$ times.
At each stage, the full subcategory spanned by the presheaves that we have obtained so far is $\mu^+$-small, so there are at most $\mu^{<\kappa}=\mu$ such diagrams up to equivalence, and we get at most $\mu$ equivalence classes.
Here we use the fact that a diagram of presheaves equipped with a morphism from its colimit to $h_X$ is the same thing as a diagram of presheaves over $h_X$.
This suffices, because $\kappa$ is regular.

(ii).
By (i), the opposite of $\mathsf{J}_{\aleph_0}(X)$ is equivalent to a quasicategory $\mathcal{J}$ with countably many simplices, and it is filtered.
Write $\mathcal{J}$ as the union of a sequence $K_0\subseteq K_1\subseteq\cdots$ of finite simplicial subsets.
We may choose, by induction on $n$, an object $j_n$ in $\mathcal{J}$ and a cocone with vertex $j_n$ over a finite simplicial subset $M_n$ that contains $K_n$ and all the previous cocones.
Let $j_n\to j_{n+1}$ be the component at $j_n$ of the cocone over $M_{n+1}$.
Note that, for $m>n$, the component at $j_n$ of the cocone over $M_m$ is homotopic to the composite $j_n\to\cdots\to j_m$.

Let $j$ be an object in $\mathcal{J}$.
It is contained in $M_m$ for some $m$, so $\Map(j,j_m)$ is inhabited.
Moreover, for every finite simplicial set $L$, a map $L\to\Map(j,j_n)$ is represented by finitely many simplices in $\mathcal{J}$, and these are contained in $M_m$ for some $m>n$.
The cocone over $M_m$ then gives a homotopy between $L\to\Map(j,j_n)\to\Map(j,j_m)$ and the constant map given by its component at $j$.
Hence $\varinjlim_n\Map(j,j_n)$ is contractible.
Thus the sequence $(j_n)$ is cofinal in $\mathcal{J}$.
\end{proof}

If $\kappa=\aleph_0$, then the condition $\mu^{<\kappa}=\mu$ holds for every infinite cardinal $\mu$.
For the case of countable hypercovers, i.e.\ $\kappa=\aleph_1$, we may take $\mu=2^{\aleph_0}$, for instance.

We now apply this to ordinary Grothendieck topologies.

\begin{corollary}
\label{cor:families}
Suppose $\mathcal{C}$ has pullbacks, and let $a$ be the left exact localisation given by the Grothendieck topology generated by a class of covering families.
\begin{enumerate}[label=(\roman*)]
  \item If the generating covering families are finite and consist of monomorphisms, then $(a A)(X)$ is the colimit of $\Map(U,A)$, where $U$ runs over the finite $a$-hypercovers of $X$.
  \item If the generating covering families have at most $\lambda$ members, where $\lambda$ is an infinite cardinal, then $(a A)(X)$ is the colimit of $\Map(U,A)$, where $U$ runs over the $\lambda^+$-small $a$-hypercovers of $X$.
\end{enumerate}
\end{corollary}

\begin{proof}
In case (i), let $\mathsf{E}(X)$ be the set of covering sieves on $X$ that are generated by finite families of monomorphisms, and in case (ii), let $\mathsf{E}(X)$ be the set of covering sieves on $X$ that are generated by at most $\lambda$ morphisms.
Since $\mathcal{C}$ has pullbacks, these are closed under pullback and finite intersections.
Hence $\mathsf{E}$ is a hypercoverage by Lemma~\ref{lem:closed}.
The $\mathsf{E}$-sheaves are the sheaves for the given topology: by Theorem~\ref{thm:sheaves}, they form a left exact localisation, so the sieves that it inverts form a Grothendieck topology, which contains the generating covering families and hence every covering sieve, and the converse is clear.

It remains to be shown that $\mathsf{E}$ is $\kappa$-ary, where $\kappa=\aleph_0$ and $\kappa=\lambda^+$ respectively.
Let $S$ be the sieve generated by a family $(Y_i\to X\mid i\in I)$.
In case (i), $S$ is the colimit of the intersections of the $h_{Y_i}$ for $i\in I'$, where $I'$ runs over the inhabited subsets of the finite set $I$, ordered by reverse inclusion, and each of these is representable.
In case (ii), $S$ is the colimit of the Čech nerve of $\sum_{i\in I}h_{Y_i}\to h_X$, whose terms are coproducts of at most $\lambda$ representable presheaves, namely those represented by $Y_{i_0}\times_X\cdots\times_XY_{i_m}$ for each tuple $(i_0,\ldots,i_m)$ of elements of $I$.
So $S$ is the colimit of a single diagram of representable presheaves, indexed by the opposite of the category of these tuples, where a morphism from $(i_0,\ldots,i_m)$ to $(j_0,\ldots,j_n)$ is a map $\varphi\colon\{0,\ldots,m\}\to\{0,\ldots,n\}$ that preserves order and satisfies $i_k=j_{\varphi(k)}$ for every $k$, and this category is $\lambda^+$-small.
\end{proof}

For example, (i) applies to the quasicompact open subsets of a coherent space, with the usual covers, and (ii) says that countable hypercovers are enough for finite covering families that do not consist of monomorphisms.

\section{Generating hypercovers and the Shulman condition}
\label{sec:size}

Let $a$ be a left exact localisation of $\Psh(\mathcal{C})$, and let $\mathsf{J}(X)$ be the $(\infty, 1)$-category of $a$-hypercovers of $X$.
To apply Theorem~\ref{thm:estimate}, we need a hypercoverage.
If we are only given some hypercovers that generate the localisation, then we first have to find a hypercoverage with the same sheaves, and the question is how large its members have to be.
The difficulty is that, for a given bound on the size of presheaves, limits of finite diagrams of presheaves within the bound need not be within the bound.
Shulman \cite{Shulman} introduced a condition for ordinary sites to deal with the corresponding difficulty for exact completions, and we use a higher version of it.

We also give a characterisation of the localisations to which the estimate applies, for uncountable cardinals.
The proof is independent of Section~\ref{sec:saturation} and uses less choice.
For this reason, we use classes of $\infty$-groupoids instead of cardinals.

\subsection{Regular classes}

\begin{definition}
\label{def:regular-class}
A \textbf{regular class} is a class $\mathcal{K}$ of small $\infty$-groupoids, closed under equivalence, with the following properties.
\begin{itemize}
  \item Every finite set is a member of $\mathcal{K}$.
  \item $\mathcal{K}$ is closed under limits of finite diagrams in $\Spaces$.
  \item $\mathcal{K}$ is closed under $\mathcal{K}$-small colimits in $\Spaces$, where an $(\infty, 1)$-category is \textbf{$\mathcal{K}$-small} if its $\infty$-groupoids of objects and of morphisms are members of $\mathcal{K}$.
\end{itemize}
\end{definition}

For example, a universe that is closed under the relevant operations gives a regular class.
In classical mathematics, let $\kappa$ be an uncountable regular cardinal.
An $\infty$-groupoid is $\kappa$-small if and only if its set of connected components and all its homotopy groups have cardinality less than $\kappa$ \cite[Proposition~5.4.1.2]{HTT}.
The $\kappa$-small $\infty$-groupoids constitute a regular class $\mathcal{K}$, and in this case we also say `$\kappa$-small' instead of `$\mathcal{K}$-small'.
It is essential that $\kappa$ is uncountable.
Indeed, if $\mathcal{K}$ is a regular class, then the circle $S^1$ is a member of $\mathcal{K}$, because it is the colimit of a finite diagram of finite sets, so its loop space $\mathbb{Z}$ is a member of $\mathcal{K}$, and hence so is $\mathbb{N}$.

\begin{proposition}
\label{prop:arity}
Let $\mathcal{K}$ be a class of small $\infty$-groupoids, closed under equivalence.
The following are equivalent.
\begin{enumerate}[label=(\roman*)]
  \item $\mathcal{K}$ is a regular class.
  \item $\mathcal{K}$ has the following properties.
  \begin{itemize}
    \item The set $2$ is a member of $\mathcal{K}$.
    \item Given a morphism $f\colon I\to J$ in $\Spaces$ where $J$ is a member of $\mathcal{K}$, $I$ is a member of $\mathcal{K}$ if and only if every fibre of $f$ is a member of $\mathcal{K}$.
    \item $\mathcal{K}$ is closed under pushouts in $\Spaces$.
  \end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $\Rightarrow$ (ii).
Let $f\colon I\to J$ be a morphism in $\Spaces$ where $J$ is a member of $\mathcal{K}$.
The fibres of $f$ are pullbacks of $f$ along morphisms $1\to J$, so they are members of $\mathcal{K}$ if $I$ is.
Conversely, $I$ is the colimit of the fibres of $f$, indexed by $J$, and $J$ is $\mathcal{K}$-small as an $(\infty, 1)$-category.
The other two properties are clear.

(ii) $\Rightarrow$ (i).
The fibres of the identity $2\to2$ and of the two maps $1\to2$ include $1$ and $\varnothing$, and $\mathcal{K}$ is closed under finite coproducts, so every finite set is a member of $\mathcal{K}$.
Given $I\to J\leftarrow I'$ in $\mathcal{K}$, the fibres of the projection $I\times_JI'\to I$ are fibres of $I'\to J$, so $I\times_JI'$ is a member of $\mathcal{K}$.
Hence $\mathcal{K}$ is closed under limits of finite diagrams.
As we have seen, it follows that $\mathbb{N}$ is a member of $\mathcal{K}$.

Now, let $\mathcal{I}$ be a $\mathcal{K}$-small $(\infty, 1)$-category and let $F\colon\mathcal{I}\to\Spaces$ be a diagram of members of $\mathcal{K}$.
The colimit of $F$ is the realisation of a simplicial object $B_\bullet$, where $B_n$ is the total space of the family of all $F(i_0)$ indexed by the $\infty$-groupoid of chains $i_0\to\cdots\to i_n$ in $\mathcal{I}$.
So $B_n$ is a member of $\mathcal{K}$ for every $n$.
The realisation only depends on the face operators \cite[Lemma~6.5.3.7]{HTT}, so it is the colimit of a sequence that starts with $\varnothing$ and whose $n$th morphism is a pushout of $S^{n-1}\times B_n\to B_n$.
The spheres are members of $\mathcal{K}$, because they are iterated pushouts of finite sets.
Finally, the colimit of a sequence can be constructed from coproducts indexed by $\mathbb{N}$ and pushouts.
\end{proof}

\begin{remark}
\label{rem:arity}
The second condition in (ii) comes from the work of Shulman.
In our terms, an \emph{arity class} \cite[Definition~2.2 and Remark~2.3]{Shulman} is a class $\mathcal{K}$ of small sets, closed under isomorphism, such that $1$ is a member of $\mathcal{K}$ and the condition holds for morphisms between sets.
Thus, a regular class is a higher version of an arity class with two additional properties.
If $\mathcal{K}$ is a regular class, then the sets in $\mathcal{K}$ constitute an arity class that contains $\mathbb{N}$.
In classical mathematics, this defines a bijection from regular classes to arity classes that contain $\mathbb{N}$, and the latter correspond to uncountable regular cardinals, except for the class of all small sets.

To see this, let $\mathcal{K}$ be a regular class and let $I$ be a member of $\mathcal{K}$.
The $(-1)$-truncation of a member of $\mathcal{K}$ is a member of $\mathcal{K}$, because it is the realisation of a Čech nerve.
The fibres of $I\times_{\pi_0(I)}I\to I\times I$ are the $(-1)$-truncations of the path spaces of $I$, so $I\times_{\pi_0(I)}I$ is a member of $\mathcal{K}$.
It follows that all the terms of the Čech nerve of $I\to\pi_0(I)$ are members of $\mathcal{K}$, and therefore so is $\pi_0(I)$.
The same applies to the iterated loop spaces of $I$, so the homotopy sets of $I$ are members of $\mathcal{K}$.
On the other hand, let $\kappa$ be an uncountable regular cardinal such that every $\kappa$-small set is a member of $\mathcal{K}$.
If $I$ is any $\infty$-groupoid whose homotopy sets are $\kappa$-small, then $I$ is equivalent to the classifying space of a $\kappa$-small simplicial set \cite[Proposition~5.4.1.2]{HTT}, and hence to that of its category of simplices, which is an ordinary category with $\kappa$-small sets of objects and morphisms, so $I$ is a member of $\mathcal{K}$.
Hence $\mathcal{K}$ is determined by the sets in it.
Finally, if $\kappa$ is an uncountable regular cardinal, then the $\kappa$-small sets are the sets in the regular class of $\kappa$-small $\infty$-groupoids.

The arity classes that do not contain $\mathbb{N}$, namely $\{1\}$, $\{\varnothing,1\}$ and the class of finite sets, have no counterpart among regular classes.
\end{remark}

\subsection{Small presheaves}

Let $\mathcal{K}$ be a regular class.

\begin{definition}
\label{def:small-presheaf}
A presheaf on $\mathcal{C}$ is \textbf{$\mathcal{K}$-small} if it is a member of the smallest class of presheaves that contains the representable presheaves and is closed under $\mathcal{K}$-small colimits.
We write $\mathsf{J}_{\mathcal{K}}(X)$ for the full subcategory of $\mathsf{J}(X)$ spanned by the $\mathcal{K}$-small presheaves.
\end{definition}

If $\mathcal{K}$ is the class of $\kappa$-small $\infty$-groupoids for an uncountable regular cardinal $\kappa$, then the $\mathcal{K}$-small presheaves are the $\kappa$-small ones as defined in Section~\ref{sec:saturation}, and $\mathsf{J}_{\mathcal{K}}(X)=\mathsf{J}_\kappa(X)$.
In this case, one diagram is enough.

To prove this, we use the following facts.
Let $\kappa$ be an uncountable regular cardinal, and let $\mathcal{Q}$ be a small $(\infty, 1)$-category.
In classical mathematics, the $\kappa$-small $(\infty, 1)$-categories are precisely the $\kappa$-compact objects in the $(\infty, 1)$-category of small $(\infty, 1)$-categories \cite[Proposition~5.4.1.2]{HTT}.
Let $\mathcal{I}_{\mathcal{Q}}$ be the $(\infty, 1)$-category of $\kappa$-small $(\infty, 1)$-categories $\mathcal{Q}_i$ equipped with a functor $\mathcal{Q}_i\to\mathcal{Q}$.
Since $\kappa$-compact objects are closed under $\kappa$-small colimits, $\mathcal{I}_{\mathcal{Q}}$ has colimits of $\kappa$-small diagrams, and they are preserved by the functor sending $i$ to $\mathcal{Q}_i$.
In particular, $\mathcal{I}_{\mathcal{Q}}$ is $\kappa$-filtered.
Moreover, $\mathcal{Q}$ is the colimit of the $\mathcal{Q}_i$ over $\mathcal{I}_{\mathcal{Q}}$, because the $\kappa$-small $(\infty, 1)$-categories include the finite totally ordered sets, which are dense in the $(\infty, 1)$-category of small $(\infty, 1)$-categories.
We refer to this as the \textbf{canonical diagram} of $\kappa$-small $(\infty, 1)$-categories over $\mathcal{Q}$.

Now suppose $\mathcal{Q}$ is equipped with a functor $\mathcal{Q}\to\mathcal{C}$.
We may then form the colimit of the corresponding diagram of representable presheaves on $\mathcal{C}$.
As a functor from small $(\infty, 1)$-categories over $\mathcal{C}$ to $\Psh(\mathcal{C})$, this preserves colimits, because it is left adjoint to the functor that sends a presheaf $Z$ to its $(\infty, 1)$-category of elements.
Indeed, given $q\colon\mathcal{Q}\to\mathcal{C}$, the functors over $\mathcal{C}$ from $\mathcal{Q}$ to the $(\infty, 1)$-category of elements of $Z$ constitute the limit of the $Z(q(d))$ for $d$ in $\mathcal{Q}^{\op}$ \cite[Corollary~3.3.3.4]{HTT}, and so do the morphisms $\varinjlim_{d:\mathcal{Q}}h_{q(d)}\to Z$.

\begin{proposition}
\label{prop:compact}
Assume classical mathematics.
Let $\kappa$ be an uncountable regular cardinal, and let $\mathcal{K}$ be the class of $\kappa$-small $\infty$-groupoids.
The following are equivalent for a presheaf $A$ on $\mathcal{C}$.
\begin{enumerate}[label=(\roman*)]
  \item $A$ is $\mathcal{K}$-small.
  \item $A$ is $\kappa$-compact.
  \item $A$ is the colimit of a diagram of representable presheaves indexed by a $\kappa$-small $(\infty, 1)$-category.
\end{enumerate}
\end{proposition}

\begin{proof}
(iii) $\Rightarrow$ (i) is clear, and (i) $\Rightarrow$ (ii) holds because representable presheaves are $\kappa$-compact and $\kappa$-compact presheaves are closed under $\kappa$-small colimits.

(ii) $\Rightarrow$ (iii).
This is \cite[Proposition~5.3.4.17]{HTT}, except that there $A$ is only a retract of such a colimit.
Let $\mathcal{Q}$ be the $(\infty, 1)$-category of elements of $A$, equipped with the projection $\mathcal{Q}\to\mathcal{C}$, and for each object $i$ in $\mathcal{I}_{\mathcal{Q}}$, let $A_i$ be the colimit of the corresponding diagram of representable presheaves indexed by $\mathcal{Q}_i$.
Then $A$ is the colimit of the $A_i$ over $\mathcal{I}_{\mathcal{Q}}$, and the functor sending $i$ to $A_i$ preserves colimits of $\kappa$-small diagrams.

We regard the $A_i$ as presheaves over $A$, and the morphisms in the following construction are morphisms over $A$.
Since $A$ is $\kappa$-compact, there are an object $i_0$ in $\mathcal{I}_{\mathcal{Q}}$ and a morphism $A\to A_{i_0}$.
Suppose we have an object $i_n$ in $\mathcal{I}_{\mathcal{Q}}$ and a morphism $A\to A_{i_n}$.
The identity on $A_{i_n}$ and the composite $A_{i_n}\to A\to A_{i_n}$ become homotopic in the colimit, because $A$ is the terminal presheaf over $A$.
Since $A_{i_n}$ is $\kappa$-compact, there is a morphism $i_n\to i_{n+1}$ in $\mathcal{I}_{\mathcal{Q}}$ such that they become homotopic after composition with $A_{i_n}\to A_{i_{n+1}}$.
So $A_{i_n}\to A_{i_{n+1}}$ factors through $A$.

Repeating this, we get a sequence in $\mathcal{I}_{\mathcal{Q}}$.
Let $i_\infty$ be its colimit.
Then $A_{i_\infty}$ is the colimit of the $A_{i_n}$, which is $A$, because every morphism in the sequence factors through the terminal presheaf over $A$.
Hence $A$ is the colimit of a diagram of representable presheaves indexed by $\mathcal{Q}_{i_\infty}$, which is $\kappa$-small.
\end{proof}

In particular, if $\kappa$ is uncountable, then a hypercoverage is $\kappa$-ary if and only if its members are $\kappa$-compact.

In general, limits of finite diagrams of $\mathcal{K}$-small presheaves are not $\mathcal{K}$-small.
We need the following condition, which is a higher version of a condition of Shulman on ordinary sites.

\begin{definition}
\label{def:shulman}
Let $\mathcal{K}$ be a regular class.
The \textbf{Shulman condition} for $a$ and $\mathcal{K}$ is the following.
\begin{itemize}
  \item For every object $X$ in $\mathcal{C}$ and every finite diagram of $\mathcal{K}$-small presheaves over $h_X$, there are a $\mathcal{K}$-small presheaf $U'$ and a morphism $U'\to U$ that is inverted by $a$, where $U$ is the limit of the diagram in $\Psh(\mathcal{C})_{/h_X}$.
\end{itemize}
\end{definition}

If the Shulman condition holds for the trivial localisation $a=\id$, then it holds for every left exact localisation of $\Psh(\mathcal{C})$.
We discuss sufficient conditions below.

\begin{proposition}
\label{prop:WK}
If $a$ satisfies the Shulman condition for $\mathcal{K}$, then the assignment $X\mapsto\mathsf{J}_{\mathcal{K}}(X)$ is a hypercoverage on $\mathcal{C}$.
\end{proposition}

\begin{proof}
Trivial hypercovers are $\mathcal{K}$-small $a$-hypercovers.
Let $f\colon T\to X$ be a morphism in $\mathcal{C}$, let $U$ be a member of $\mathsf{J}_{\mathcal{K}}(X)$, and consider a finite diagram in $\mathsf{J}_{\mathcal{K}}(T)_{/f^*U}$, consisting of members $V_k$ of $\mathsf{J}_{\mathcal{K}}(T)$ and compatible morphisms $V_k\to f^*U$ over $h_T$.
Let $L$ be its limit in $\mathsf{J}(T)_{/f^*U}$.
This is an $a$-hypercover of $T$, and it is also the limit in $\Psh(\mathcal{C})_{/h_X}$ of a finite diagram consisting of the $V_k$ together with $h_T$ and $U$; for example, if there are no $V_k$, then $L=h_T\times_{h_X}U$.
So there is a morphism $L'\to L$ inverted by $a$ where $L'$ is $\mathcal{K}$-small.
Thus $L'$ is a member of $\mathsf{J}_{\mathcal{K}}(T)$, and it is the vertex of a cone over the given diagram in $\mathsf{J}_{\mathcal{K}}(T)_{/f^*U}$.
Hence $\mathsf{J}_{\mathcal{K}}(T)_{/f^*U}$ is cofiltered, and $U$ is a $\mathsf{J}_{\mathcal{K}}$-hypercover of $X$.
\end{proof}

We say that $a$ is \textbf{generated by} a class $\Sigma$ of $a$-hypercovers if every left exact localisation of $\Psh(\mathcal{C})$ that inverts the members of $\Sigma$ inverts every morphism that is inverted by $a$.
An $(\infty, 1)$-category $\mathcal{J}$ is \textbf{$\mathcal{K}$-filtered} if every $\mathcal{K}$-small diagram in $\mathcal{J}$ admits a cocone.
The next theorem uses the axiom of dependent choice and the following assumption on $\mathcal{K}$:
\begin{enumerate}[label=(C)]
  \item\label{C} $\mathcal{K}$-filtered colimits in $\Spaces$ preserve $\mathcal{K}$-small limits.
\end{enumerate}
For $\kappa$-small $\infty$-groupoids this is \cite[Proposition~5.3.3.3]{HTT}.
It is a form of choice for families indexed by members of $\mathcal{K}$.

\begin{theorem}
\label{thm:size}
Let $\mathcal{K}$ be a regular class that satisfies \ref{C} and has the property that the $\mathcal{K}$-small presheaves on $\mathcal{C}$ form an essentially small $(\infty, 1)$-category.
The following are equivalent.
\begin{enumerate}[label=(\roman*)]
  \item There is a hypercoverage $\mathsf{E}$ on $\mathcal{C}$ whose members are $\mathcal{K}$-small and whose sheaves are the $a$-local presheaves.
  \item $a\colon\Psh(\mathcal{C})\to\Psh(\mathcal{C})$ preserves $\mathcal{K}$-filtered colimits.
  \item For every object $X$ in $\mathcal{C}$, the inclusion $\mathsf{J}_{\mathcal{K}}(X)\to\mathsf{J}(X)$ is coinitial.
\end{enumerate}
If these conditions hold, then $\mathsf{J}_{\mathcal{K}}$ is such a hypercoverage, and for every presheaf $A$ on $\mathcal{C}$ and every object $X$ in $\mathcal{C}$,
\[
  (a A)(X) \simeq \varinjlim_{U : \mathsf{J}_{\mathcal{K}}(X)^{\op}} \Map(U, A)
\]
and the $a$-hypercovers of $X$ are precisely the colimits in $\Psh(\mathcal{C})_{/h_X}$ of $\mathcal{K}$-filtered diagrams of $\mathcal{K}$-small $a$-hypercovers of $X$.

If $a$ satisfies the Shulman condition for $\mathcal{K}$, then the conditions are also equivalent to the following.
\begin{enumerate}[label=(\roman*), start=4]
  \item $a$ is generated by $\mathcal{K}$-small $a$-hypercovers.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) $\Rightarrow$ (ii).
In view of \ref{C}, the functor $\Map(U,-)$ preserves $\mathcal{K}$-filtered colimits for every $\mathcal{K}$-small presheaf $U$.
So the $\mathsf{E}$-sheaves, i.e.\ the $a$-local presheaves, are closed under $\mathcal{K}$-filtered colimits in $\Psh(\mathcal{C})$.
The claim follows.

(ii) $\Rightarrow$ (iii).
Let $p\colon U\to h_X$ be an $a$-hypercover of $X$.
We will show that every morphism $U'\to U$ where $U'$ is $\mathcal{K}$-small factors as $U'\to V\to U$ where $V$ is a $\mathcal{K}$-small $a$-hypercover of $X$.
In particular, taking $U'=\varnothing$, there is a morphism $V\to U$ over $h_X$ where $V$ is a $\mathcal{K}$-small $a$-hypercover of $X$.
This is enough, by Lemma~\ref{lem:refinement}.

The presheaf $U$ is the colimit of the canonical diagram of all $\mathcal{K}$-small presheaves over $U$, say $U=\varinjlim_{j:\mathcal{J}}U_j$ with $p_j\colon U_j\to h_X$.
By hypothesis, $\mathcal{J}$ is essentially small, and it is $\mathcal{K}$-filtered, because the $\mathcal{K}$-small presheaves over $U$ are closed under $\mathcal{K}$-small colimits.
Let $j'$ be the object in $\mathcal{J}$ corresponding to $U'\to U$.
By (ii), $a U\simeq\varinjlim_{j:\mathcal{J}}a U_j$.
We regard $h_X$, the $U_j$ and the $a U_j$ as presheaves over $a h_X$, and the morphisms in the following construction are morphisms over $a h_X$.
Since $U$ is an $a$-hypercover of $X$, $a U$ is the terminal presheaf over $a h_X$, so there is an essentially unique morphism $h_X\to a U$.
Since colimits of presheaves are computed objectwise and $\mathcal{J}$ is filtered, there are an object $j_0$ in $\mathcal{J}$, a morphism $j'\to j_0$ and a morphism $x_0\colon h_X\to a U_{j_0}$ that represents it.
Suppose we have an object $j_n$ in $\mathcal{J}$ and a morphism $x_n\colon h_X\to a U_{j_n}$.
The two morphisms $U_{j_n}\to a U_{j_n}$ given by the unit and by $x_n\circ p_{j_n}$ become homotopic in $a U$, because $a U$ is terminal.
In view of \ref{C}, $\Map(U_{j_n},-)$ preserves $\mathcal{K}$-filtered colimits, also for presheaves over $a h_X$, so there are an object $j_{n+1}$ in $\mathcal{J}$ and a morphism $j_n\to j_{n+1}$ such that they become homotopic in $a U_{j_{n+1}}$.
Let $x_{n+1}$ be the image of $x_n$.
Then $a U_{j_n}\to a U_{j_{n+1}}$ is homotopic to the composite of $a p_{j_n}\colon a U_{j_n}\to a h_X$ and the morphism $a h_X\to a U_{j_{n+1}}$ that extends $x_{n+1}$, because $a U_{j_{n+1}}$ and $a h_X$ are $a$-local.

By dependent choice we get a sequence $(j_n)$.
Let $V$ be the colimit of the sequence $(U_{j_n})$.
It is $\mathcal{K}$-small, because $\mathbb{N}$ is a member of $\mathcal{K}$, and $U'\to U$ factors as $U'\to U_{j_0}\to V\to U$.
Every morphism in the sequence $(a U_{j_n})$ factors through the terminal presheaf over $a h_X$, so the canonical morphism $\varinjlim_na U_{j_n}\to a h_X$ is an equivalence.
Since the morphisms that are inverted by $a$ are closed under colimits, $V\to\varinjlim_na U_{j_n}$ is inverted by $a$, and hence so is $V\to h_X$, i.e.\ $V$ is an $a$-hypercover of $X$.

(iii) $\Rightarrow$ (i).
Weakly contractible $(\infty, 1)$-categories are inhabited, so Lemma~\ref{lem:refinement} says that $\mathsf{J}_{\mathcal{K}}$ is a hypercoverage whose sheaves are the $a$-local presheaves.

Now suppose the conditions hold.
The formula for $(a A)(X)$ is Theorem~\ref{thm:one-step}.
Let $U$ be an $a$-hypercover of $X$, and let $\mathcal{J}$ be as in the proof that (ii) implies (iii).
Then $\mathsf{J}_{\mathcal{K}}(X)_{/U}$ is the full subcategory of $\mathcal{J}$ spanned by the objects $j$ such that $U_j$ is an $a$-hypercover of $X$, and we have shown that every object in $\mathcal{J}$ has a morphism to an object in this subcategory.
Since $\mathcal{J}$ is $\mathcal{K}$-filtered, it follows that $\mathsf{J}_{\mathcal{K}}(X)_{/U}$ is $\mathcal{K}$-filtered: given a $\mathcal{K}$-small diagram in it, take a cocone in $\mathcal{J}$, and then a morphism from its vertex to an object in $\mathsf{J}_{\mathcal{K}}(X)_{/U}$.
For the same reason, for every object $j$ in $\mathcal{J}$, the objects in $\mathsf{J}_{\mathcal{K}}(X)_{/U}$ equipped with a morphism from $j$ constitute a $\mathcal{K}$-filtered $(\infty, 1)$-category.
So the colimit of the $U_j$ over $\mathcal{J}$ can be computed over $\mathsf{J}_{\mathcal{K}}(X)_{/U}$, i.e.\ $U$ is the colimit of the members of $\mathsf{J}_{\mathcal{K}}(X)_{/U}$.
Conversely, $\mathcal{K}$-filtered diagrams are weakly contractible, and the morphisms that are inverted by $a$ are closed under colimits, so every colimit in $\Psh(\mathcal{C})_{/h_X}$ of a $\mathcal{K}$-filtered diagram of $a$-hypercovers of $X$ is an $a$-hypercover of $X$.

It remains to consider (iv).
If $a$ is generated by $\mathcal{K}$-small $a$-hypercovers and satisfies the Shulman condition for $\mathcal{K}$, then $\mathsf{J}_{\mathcal{K}}$ is a small hypercoverage by Proposition~\ref{prop:WK}.
By Theorem~\ref{thm:sheaves}, its sheaves form a left exact localisation, which inverts the $\mathcal{K}$-small $a$-hypercovers and hence every morphism that is inverted by $a$.
So the $\mathsf{J}_{\mathcal{K}}$-sheaves are $a$-local, and the converse is clear.
Thus (iv) implies (i).
On the other hand, if $\mathsf{E}$ is as in (i), then every left exact localisation that inverts the members of $\mathsf{E}$ inverts every morphism that is inverted by $a$, so (i) implies (iv).
\end{proof}

The theorem also says that the passage from $\mathsf{J}$ to $\mathsf{J}_{\mathcal{K}}$ can be undone by closing under $\mathcal{K}$-filtered colimits.
It is in this sense that $\mathsf{J}_{\mathcal{K}}$ is saturated up to a bound on size.

\subsection{The Shulman condition}

By Theorem~\ref{thm:size}, the estimate for generating hypercovers is the same as for hypercoverages, provided that the Shulman condition holds.
We now give sufficient conditions for the Shulman condition for the trivial localisation, and hence for every left exact localisation.
The first case is constructive.

\begin{proposition}
\label{prop:slices}
Let $\mathcal{K}$ be a regular class.
If $\mathcal{C}_{/X}$ is $\mathcal{K}$-small for every object $X$ in $\mathcal{C}$, then the $\mathcal{K}$-small presheaves over $h_X$ are closed under limits of finite diagrams in $\Psh(\mathcal{C})_{/h_X}$.
\end{proposition}

\begin{proof}
It suffices to show that a presheaf over $h_X$ is $\mathcal{K}$-small if and only if the corresponding presheaf on $\mathcal{C}_{/X}$ takes values in $\mathcal{K}$.
Consider the class of all presheaves $A$ on $\mathcal{C}$ such that, for every morphism $A\to h_X$, the corresponding presheaf on $\mathcal{C}_{/X}$ takes values in $\mathcal{K}$.
It contains the representable presheaves, since the mapping spaces of $\mathcal{C}_{/X}$ are members of $\mathcal{K}$, and it is closed under $\mathcal{K}$-small colimits, because colimits are preserved by pullback.
Hence it contains every $\mathcal{K}$-small presheaf.
Conversely, a presheaf on $\mathcal{C}_{/X}$ with values in $\mathcal{K}$ is the colimit of a diagram of representable presheaves indexed by its $(\infty, 1)$-category of elements, which is $\mathcal{K}$-small.
\end{proof}

For the remainder of this section we use classical mathematics.
Let $\kappa$ be an uncountable regular cardinal, and let $\mathcal{K}$ be the class of $\kappa$-small $\infty$-groupoids.
By Proposition~\ref{prop:compact}, the $\mathcal{K}$-small presheaves are the $\kappa$-compact ones.

\begin{lemma}
\label{lem:pullbacks}
Let $\mathcal{X}$ be an $\infty$-topos, and let $F\colon\Psh(\mathcal{C})\to\mathcal{X}$ be a functor that preserves colimits.
If $F$ preserves the pullback $h_Y\times_{h_X}h_{Y'}$ for all morphisms $Y\to X$ and $Y'\to X$ in $\mathcal{C}$, then $F$ preserves all pullbacks.
\end{lemma}

\begin{proof}
Consider a pullback $A\times_BA'$ in $\Psh(\mathcal{C})$.
Since $\Psh(\mathcal{C})_{/B}\simeq\Psh(\mathcal{C}_{/B})$, where $\mathcal{C}_{/B}$ is the $(\infty, 1)$-category of elements of $B$, and the hypothesis is inherited by the composite $\Psh(\mathcal{C}_{/B})\to\Psh(\mathcal{C})\to\mathcal{X}$, we may assume that $B=1$.
Colimits in $\Psh(\mathcal{C})$ and in $\mathcal{X}$ are preserved by pullback, so we may also assume that $A=h_Y$ and $A'=h_{Y'}$.
We have to show that $F(h_Y\times h_{Y'})\to F h_Y\times_{F1}F h_{Y'}$ is an equivalence.
For the same reason, the hypothesis implies that $F$ preserves pullbacks over representable presheaves.
In particular, for every morphism $Z\to Y$ in $\mathcal{C}$, it preserves the pullback
\[
  h_Z \times h_{Y'} \simeq h_Z \times_{h_Y} (h_Y \times h_{Y'})
\]
i.e.\ the projections $F(h_Y\times h_{Y'})\to F h_Y$ form a cartesian natural transformation of functors of $Y$.
The colimit of these projections over all $Y$ in $\mathcal{C}$ is $F h_{Y'}\to F1$.
The claim follows by descent in $\mathcal{X}$.
\end{proof}

\begin{definition}
A \textbf{$\kappa$-prelimit} of a diagram in an $(\infty, 1)$-category is a $\kappa$-small family of cones over the diagram such that every cone factors through a member of the family.
\end{definition}

\begin{proposition}
\label{prop:prelimits}
The following are equivalent.
\begin{enumerate}[label=(\roman*)]
  \item The $\kappa$-compact presheaves on $\mathcal{C}$ are closed under pullbacks.
  \item The presheaf $h_Y\times_{h_X}h_{Y'}$ is $\kappa$-compact for all morphisms $Y\to X$ and $Y'\to X$ in $\mathcal{C}$.
  \item For every object $X$ in $\mathcal{C}$, every finite diagram in $\mathcal{C}_{/X}$ has a $\kappa$-prelimit.
\end{enumerate}
If they hold, then every left exact localisation of $\Psh(\mathcal{C})$ satisfies the Shulman condition for $\mathcal{K}$.
\end{proposition}

\begin{proof}
(i) $\Rightarrow$ (iii).
The limit in $\Psh(\mathcal{C})_{/h_X}$ of a finite diagram of representable presheaves is $\kappa$-compact.
So it receives a morphism from the coproduct of a $\kappa$-small family of representable presheaves that is objectwise surjective on connected components, i.e.\ a $\kappa$-prelimit.

(iii) $\Rightarrow$ (ii).
Let $L=h_Y\times_{h_X}h_{Y'}$.
We construct a hypercover $U_\bullet\to L$ in $\Psh(\mathcal{C})$, in the traditional sense, such that each $U_n$ is a coproduct of a $\kappa$-small family of representable presheaves.
We proceed by induction, as in the proof of Proposition~\ref{prop:traditional}.
The matching object in each degree is the limit over $h_X$ of a finite diagram that consists of terms that have already been constructed and of copies of $h_Y$ and $h_{Y'}$, so each of its vertices is a coproduct of a $\kappa$-small family of representable presheaves.
By the Yoneda lemma, a morphism between coproducts of representable presheaves sends each summand to a single summand, so the limit is the coproduct, over all compatible choices of a summand for each vertex, of the limits of the corresponding finite diagrams of representable presheaves.
There are fewer than $\kappa$ such choices, because there are only finitely many vertices.
By (iii), each of these limits receives a morphism from the coproduct of a $\kappa$-small family of representable presheaves that is objectwise surjective on connected components, and since $\kappa$ is regular, so does the matching object.
It remains to add the degenerate summands.
Hypercovers in $\Psh(\mathcal{C})$ are effective, so $L$ is the colimit of $U_\bullet$, and since $\kappa$ is uncountable, it is $\kappa$-compact.

(ii) $\Rightarrow$ (i).
Let $\mathcal{I}$ be the canonical diagram of $\kappa$-small $(\infty, 1)$-categories $\mathcal{C}_i$ over $\mathcal{C}$, and let $F_i\colon\Psh(\mathcal{C}_i)\to\Psh(\mathcal{C})$ be the left Kan extension functor.
Note that colimits over $\mathcal{I}$ can be computed over the objects under any given object in $\mathcal{I}$.

Let $Y\to X\leftarrow Y'$ be a diagram in $\mathcal{C}_i$.
For each morphism $i\to j$ in $\mathcal{I}$, let $L_j$ be the pullback of the corresponding diagram of representable presheaves on $\mathcal{C}_j$, and let $L$ be the pullback of the corresponding diagram of representable presheaves on $\mathcal{C}$.
The $(\infty, 1)$-category of elements of $L_j$ is the $(\infty, 1)$-category of cones over the given diagram in $\mathcal{C}_j$, and similarly for $L$.
The formation of these preserves filtered colimits of $(\infty, 1)$-categories, because the shapes involved are finite.
Moreover, $F_jL_j$ is the colimit of the representable presheaves on $\mathcal{C}$ indexed by the elements of $L_j$.
It follows that $L$ is the colimit of the $F_jL_j$ over all $i\to j$ in $\mathcal{I}$, and that $F_{i_\infty}L_{i_\infty}$ is the colimit of the $F_{i_n}L_{i_n}$ for every sequence $i\to i_0\to i_1\to\cdots$ in $\mathcal{I}$ with colimit $i_\infty$.

We claim that, for every object $i$ in $\mathcal{I}$, there is a morphism $i\to i'$ in $\mathcal{I}$ such that, for every diagram $Y\to X\leftarrow Y'$ in $\mathcal{C}_i$, the morphism $F_iL_i\to F_{i'}L_{i'}$ factors, over $L$, through the terminal presheaf $L$.
For a single diagram, this can be proved in the same way as Proposition~\ref{prop:compact}, because $L$ is $\kappa$-compact by (ii), and $F_iL_i$ is $\kappa$-compact because $L_i$ has only a $\kappa$-small $(\infty, 1)$-category of elements.
But the property of $i\to i'$ is inherited by the composite with any morphism $i'\to i''$, there are fewer than $\kappa$ such diagrams in $\mathcal{C}_i$ up to equivalence, and $\mathcal{I}$ is $\kappa$-filtered, so we can find a morphism $i\to i'$ that works for all of them.

Therefore, given any object $i_0$ in $\mathcal{I}$, there is a sequence $i_0\to i_1\to\cdots$ in $\mathcal{I}$ such that every $i_n\to i_{n+1}$ has the property in the claim.
Let $i_\infty$ be its colimit.
Every diagram $Y\to X\leftarrow Y'$ in $\mathcal{C}_{i_\infty}$ comes from $\mathcal{C}_{i_n}$ for some $n$, and from then on, every morphism in the sequence $(F_{i_n}L_{i_n})$ factors through the terminal presheaf over $L$, so the canonical morphism $F_{i_\infty}L_{i_\infty}\to L$ is an equivalence.
Hence $F_{i_\infty}$ preserves all pullbacks, by Lemma~\ref{lem:pullbacks}.

Now let $A\to B\leftarrow A'$ be a diagram of $\kappa$-compact presheaves on $\mathcal{C}$.
By Proposition~\ref{prop:compact}, $A$, $B$ and $A'$ are colimits of diagrams of representable presheaves indexed by $\kappa$-small $(\infty, 1)$-categories, and the coproduct of these $(\infty, 1)$-categories is an object $i$ in $\mathcal{I}$.
So there are $\kappa$-compact presheaves $A_i$, $B_i$ and $A'_i$ on $\mathcal{C}_i$ whose images under $F_i$ are $A$, $B$ and $A'$.
For each morphism $i\to j$ in $\mathcal{I}$, let $A_j$, $B_j$ and $A'_j$ be their left Kan extensions to $\mathcal{C}_j$.
For every object $T$ in $\mathcal{C}_i$, the value of $B$ at the image of $T$ is the colimit of the values of the $B_j$.
Indeed, this holds if $B_i$ is representable, because the formation of mapping spaces preserves filtered colimits of $(\infty, 1)$-categories, and both sides preserve colimits in $B_i$.
Since $A_i$ is the colimit of a $\kappa$-small diagram of representable presheaves, it follows that $\Map(A,B)$ is the colimit of the $\Map(A_j,B_j)$, and similarly for $A'$.
Thus there is a morphism $i\to j$ in $\mathcal{I}$ such that $A\to B\leftarrow A'$ is the image under $F_j$ of a diagram $A_j\to B_j\leftarrow A'_j$, and by the previous paragraph, we may assume that $F_j$ preserves pullbacks.
Since $\mathcal{C}_j$ is $\kappa$-small, the $\kappa$-compact presheaves on $\mathcal{C}_j$ are those with $\kappa$-small values, so they are closed under pullbacks.
Since $F_j$ preserves $\kappa$-compact presheaves, we conclude that $A\times_BA'$ is $\kappa$-compact.

For the last part, recall that limits of finite diagrams in $\Psh(\mathcal{C})_{/h_X}$ can be constructed from pullbacks and the terminal object $h_X$.
\end{proof}

The conditions hold for every uncountable regular cardinal $\kappa$ if $\mathcal{C}$ has pullbacks.

\begin{corollary}
\label{cor:estimate}
Let $\lambda$ be an infinite cardinal.
Suppose that $\mathcal{C}$ has pullbacks, or that $\mathcal{C}_{/X}$ is $\lambda^+$-small for every object $X$ in $\mathcal{C}$.
Let $a$ be a left exact localisation of $\Psh(\mathcal{C})$ that is generated by $\lambda^+$-compact $a$-hypercovers, or by sieves generated by at most $\lambda$ morphisms.
Then $(a A)(X)$ is the colimit of $\Map(U,A)$, where $U$ runs over the $\lambda^+$-compact $a$-hypercovers of $X$.
\end{corollary}

\begin{proof}
By Propositions~\ref{prop:slices} and~\ref{prop:prelimits}, the Shulman condition holds with $\kappa=\lambda^+$.
Thus we may apply Theorem~\ref{thm:size}.
In the case of a sieve generated by a family $(Y_s\to X\mid s\in S)$ where $S$ has at most $\lambda$ elements, note that the sieve is the colimit of the Čech nerve, whose terms are coproducts of at most $\lambda$ iterated pullbacks of the $h_{Y_s}$ over $h_X$, so it is $\lambda^+$-compact.
\end{proof}

For sieves in an $(\infty, 1)$-category with pullbacks, this is Corollary~\ref{cor:families}, but the result also applies to generating hypercovers that are not sieves.

\begin{corollary}
\label{cor:accessible}
Let $a$ be an accessible left exact localisation of $\Psh(\mathcal{C})$.
There is a small hypercoverage $\mathsf{J}$ on $\mathcal{C}$ such that the $\mathsf{J}$-sheaves are the $a$-local presheaves and $A^+$ is the associated sheaf of $A$ for every presheaf $A$ on $\mathcal{C}$.
\end{corollary}

\begin{proof}
Choose an uncountable regular cardinal $\kappa$ such that $a\colon\Psh(\mathcal{C})\to\Psh(\mathcal{C})$ preserves $\kappa$-filtered colimits.
By Theorem~\ref{thm:size}, we may take $\mathsf{J}(X)$ to be the $(\infty, 1)$-category of $\kappa$-compact $a$-hypercovers of $X$.
\end{proof}

\begin{example}
\label{ex:sharp}
The bounds in Proposition~\ref{prop:convergence}, Theorem~\ref{thm:estimate} and Corollary~\ref{cor:estimate} cannot be improved in general, and it is not possible to omit the hypotheses on $\mathcal{C}$ in the latter.
Let $\lambda$ be an infinite cardinal.
\begin{enumerate}[label=(\alph*)]
  \item Let $\mathcal{C}$ be the partially ordered set consisting of a least element $0$, a greatest element $X$, and $\lambda$ pairwise incomparable elements $U_i$ in between.
  It has pullbacks.
  Consider the topology for which $X$ is covered by the $U_i$ and $0$ is covered by the empty family.
  The sieve $S$ generated by the $U_i$ is a cover of $X$.
  Let $a$ be the associated localisation, and let $V$ be an $a$-hypercover of $X$ equipped with a morphism $V\to S$ over $h_X$.
  Then $V(X)$ is empty, because $S(X)$ is.
  On the other hand, $V(U_i)$ is contractible for every $i$, because $U_i$ is only covered by itself.
  So $V$ cannot be a retract of the colimit of a diagram of fewer than $\lambda$ representable presheaves, and in particular, $V$ is not $\kappa$-compact for any regular cardinal $\kappa\le\lambda$.
  Hence, for such $\kappa$, the $\kappa$-small $a$-hypercovers do not suffice to compute $(a S)(X)$, which is contractible, because none of them has a morphism to $S$.
  Moreover, $a$ does not preserve $\kappa$-filtered colimits for any regular cardinal $\kappa\le\lambda$.
  Indeed, $(a A)(X)$ is the product of the $A(U_i)$ for every presheaf $A$, and $S$ is the colimit of the $\kappa$-filtered diagram of the sieves generated by fewer than $\kappa$ of the $U_i$, whose associated sheaves have no elements over $X$.

  This shows that the bounds cannot be improved for successor cardinals.
  If $\kappa$ is an uncountable regular limit cardinal, then the disjoint union of the partially ordered sets above for all infinite cardinals $\lambda<\kappa$ has a $\kappa$-ary hypercoverage given by the covering sieves, and neither bound can be replaced with a smaller regular cardinal.

  \item Let $\mathcal{C}$ be the partially ordered set consisting of a greatest element $X$, two elements $U$ and $Y$ below $X$, and $\lambda$ minimal elements $T_i$ below both $U$ and $Y$.
  Consider the topology generated by the single covering family $\{U\to X\}$.
  Its pullback to $Y$ is the sieve generated by the $T_i$, and as before, no $a$-hypercover of $Y$ with a morphism to this sieve is $\kappa$-compact for any regular cardinal $\kappa\le\lambda$.
  Thus a single covering family with one member can require large hypercovers.
  This does not contradict Theorem~\ref{thm:estimate}, because the sieve generated by $U$ and the trivial hypercovers do not constitute a hypercoverage.
  Here, if every cone over the diagram $U\to X\leftarrow Y$ factors through a member of a given family of cones, then the family has at least $\lambda$ members.

  \item For the number of steps in Proposition~\ref{prop:convergence}, we first construct a partially ordered set $\mathcal{Q}_\alpha$ with a greatest element $C_\alpha$ for every ordinal $\alpha$, and a pointed presheaf $F_{\alpha,r}$ on $\mathcal{Q}_\alpha$ for every natural number $r$.
  Fix a non-trivial abelian group $M$.
  \begin{itemize}
    \item $\mathcal{Q}_0=\{B<U,V<C_0\}$, where $C_0$ is covered by $U$ and $V$, $F_{0,r}(B)$ is $K(M,r+1)$, and the other values of $F_{0,r}$ are contractible.

    \item $\mathcal{Q}_{\alpha+1}$ is obtained from $\mathcal{Q}_\alpha$ by adding three elements such that $C_\alpha<U,V<C_{\alpha+1}$, where $C_{\alpha+1}$ is covered by $U$ and $V$, $F_{\alpha+1,r}$ restricts to $F_{\alpha,r+1}$, and the new values are contractible.

    \item If $\alpha$ is a limit ordinal, then $\mathcal{Q}_\alpha$ is obtained from the disjoint union of the $\mathcal{Q}_\beta$ for $\beta<\alpha$ by adding a greatest element $C_\alpha$, which is covered by the $C_\beta$, $F_{\alpha,r}$ restricts to $F_{\beta,r}$ for each $\beta<\alpha$, and $F_{\alpha,r}(C_\alpha)$ is contractible.
  \end{itemize}
  Every element $E$ of $\mathcal{Q}_\alpha$ has a smallest covering sieve $S_E$, and $A^+(E)\simeq\Map(S_E,A)$ for every presheaf $A$.
  Namely, if $E$ is $C_0$ or $C_{\gamma+1}$ for some ordinal $\gamma$, then $S_E$ is generated by the two elements $U$ and $V$ that cover $E$; if $E$ is $C_\gamma$ for some limit ordinal $\gamma$, then $S_E$ is the disjoint union of the $S_{C_\beta}$ for $\beta<\gamma$; and otherwise, $S_E$ is the maximal sieve.
  So if $\beta$ is an ordinal, then $(F_{\alpha+1,r})^{(\beta+1)}(C_{\alpha+1})$ is the loop space of $(F_{\alpha,r+1})^{(\beta)}(C_\alpha)$, and if $\alpha$ is a limit ordinal, then $(F_{\alpha,r})^{(\beta+1)}(C_\alpha)$ is the product of the $(F_{\gamma,r})^{(\beta+1)}(C_\gamma)$ for $\gamma<\alpha$.
  The same formulae hold for the associated sheaves.
  We claim that $(F_{\alpha,r})^{(\alpha)}(C_\alpha)\to(a F_{\alpha,r})(C_\alpha)$ is not surjective on $\pi_r$.
  This is clear for $\alpha=0$, where it is a map from a contractible $\infty$-groupoid to $K(M,r)$, and it is inherited by successors.
  If $\alpha$ is a limit ordinal, choose an element that is not in the image for each $\gamma<\alpha$; if the resulting element of the product were in the image, it would come from $(F_{\alpha,r})^{(\gamma)}(C_\alpha)$ for some successor ordinal $\gamma<\alpha$, but then its component at $\gamma$ would be in the image as well.

  Now let $\kappa$ be a regular cardinal, let $\mathcal{C}$ be the disjoint union of the $\mathcal{Q}_\alpha$ for $\alpha<\kappa$, and let $F$ be the presheaf on $\mathcal{C}$ that restricts to $F_{\alpha,0}$ for each $\alpha$.
  Each $\mathcal{Q}_\alpha$ has fewer than $\kappa$ elements, so the covering sieves constitute a $\kappa$-ary hypercoverage.
  But $F^{(\beta)}$ is not a sheaf for any $\beta<\kappa$, because $F^{(\beta)}(C_\beta)\to(a F)(C_\beta)$ is not surjective on connected components.
\end{enumerate}
\end{example}

\begin{remark}
\label{rem:shulman}
For ordinary categories and an arity class $\kappa$, Shulman \cite[Section~3]{Shulman} defines a \emph{$\kappa$-ary site} to be a site in which every covering sieve contains a covering sieve generated by a $\kappa$-small family and every finite diagram has a local $\kappa$-prelimit, i.e.\ a $\kappa$-small family of cones such that every cone factors through it locally.
The first condition concerns the size of the covers, and the second is an independent condition on finite limits; it is automatic if the category is $\kappa$-small or if it has finite limits \cite[Examples~3.19 and~3.20]{Shulman}.
Theorem~\ref{thm:size} has the same structure.
For a $\kappa$-ary hypercoverage in the sense of Definition~\ref{def:ary}, there is no separate condition on finite limits, because the axioms for hypercoverages supply what is needed: limits of finite diagrams of hypercovers can be refined by members of the hypercoverage, and these are $\kappa$-small.
This is weaker than the Shulman condition, which concerns finite diagrams of arbitrary small presheaves.
For example, the trivial hypercovers constitute an $\aleph_0$-ary hypercoverage on every $\mathcal{C}$, but if $\mathcal{C}$ is as in Example~\ref{ex:sharp}(b), then $h_U\times_{h_X}h_Y$ is the coproduct of the $h_{T_i}$, which is not $\kappa$-compact for any uncountable regular cardinal $\kappa\le\lambda$, so the Shulman condition for $\kappa$-small $\infty$-groupoids fails for $a=\id$.
As Shulman explains, conditions of this kind have a long history: weak limits appear in the work of Carboni and Vitale \cite{CV} on exact completions, and the term `prelimit' is used by Freyd and Scedrov \cite{FS}.
\end{remark}

\section{An example: Goodwillie calculus}
\label{sec:goodwillie}

Let $\Fin$ be the $(\infty, 1)$-category of finite $\infty$-groupoids, i.e.\ those that can be obtained from $\varnothing$ and $1$ by finitely many pushouts, and let $\mathcal{C}=(\Fin)^{\op}$.
Then $\Psh(\mathcal{C})$ is the $(\infty, 1)$-category of functors $\Fin\to\Spaces$.
Let $n$ be a natural number.
Goodwillie \cite{Goodwillie} defines $n$-excisive functors and, for every functor $A$, the universal $n$-excisive approximation $A\to P_nA$, in the following way; we follow \cite[Section~6.1.1]{HA}.

For an object $K$ in $\Fin$ and a finite set $S$, let $K\star S$ be the join, i.e.\ the colimit of the diagram consisting of one copy of $K\to1$ for each element of $S$.
Define
\[
  (T_n A)(K) = \varprojlim_{\varnothing \ne S \subseteq \{0,\ldots,n\}} A(K \star S)
\]
where $S$ runs over the inhabited decidable subsets.
There is a natural morphism $\theta_A\colon A\to T_nA$.
Then $P_nA$ is the colimit of the sequence $A\to T_nA\to T_n(T_nA)\to\cdots$, whose morphisms are $\theta_A$, $\theta_{T_nA}$, and so on, and it is the reflection of $A$ in the $n$-excisive functors.
Since limits of finite diagrams commute with sequential colimits, $P_n$ is a left exact localisation of $\Psh(\mathcal{C})$ \cite[Theorem~6.1.1.10]{HA}.
Moreover, $A$ is $n$-excisive if and only if $\theta_A\colon A\to T_nA$ is an equivalence.

In terms of $\mathcal{C}$, the morphisms $K\to K\star S$ in $\Fin$ constitute a finite diagram in $\mathcal{C}_{/K}$.
Let $U_{n,1}(K)$ be the colimit of the corresponding diagram of representable presheaves over $h_K$.
Then $\Map(U_{n,1}(K),A)\simeq(T_nA)(K)$, so the $n$-excisive functors are the presheaves $A$ on $\mathcal{C}$ such that $A(K)\to\Map(U_{n,1}(K),A)$ is an equivalence for every object $K$ in $\mathcal{C}$.
Similarly, for each natural number $k$, there is a presheaf $U_{n,k}(K)$ over $h_K$ such that $\Map(U_{n,k}(K),A)\simeq(T_n^kA)(K)$, and the morphisms $\theta_{T_n^kA}$ correspond to a sequence
\[
  \cdots \to U_{n,2}(K) \to U_{n,1}(K) \to U_{n,0}(K) = h_K
\]
in $\Psh(\mathcal{C})_{/h_K}$.

\begin{proposition}
\label{prop:goodwillie}
The sequence $(U_{n,k}(K)\mid k\in\mathbb{N})$ is coinitial in the $(\infty, 1)$-category of $P_n$-hypercovers of $K$.
Thus, the $U_{n,k}(K)$ constitute a small hypercoverage on $\mathcal{C}$, whose sheaves are the $n$-excisive functors, and Goodwillie's formula
\[
  (P_n A)(K) \simeq \varinjlim_{k} (T_n^k A)(K)
\]
is the formula for one-step sheafification.
\end{proposition}

\begin{proof}
If $A$ is $n$-excisive, then $A(K)\to(T_n^kA)(K)$ is an equivalence, so $U_{n,k}(K)$ is a $P_n$-hypercover of $K$.
Let $U$ be any $P_n$-hypercover of $K$.
We have to show that the colimit over $k$ of the spaces of morphisms $U_{n,k}(K)\to U$ over $h_K$ is contractible.
Since sequential colimits preserve pullbacks, this is the fibre of $(P_nU)(K)\to(P_nh_K)(K)$ over the image of $\id_K$ under $h_K\to P_nh_K$, and $P_nU\to P_nh_K$ is an equivalence.
This proves the first part.
In particular, for every $P_n$-hypercover $U$ of $K$, there is a morphism $U_{n,k}(K)\to U$ over $h_K$ for some $k$.

Let $\mathsf{E}(K)$ be the full subcategory spanned by the $U_{n,k}(K)$.
It contains $h_K$, because $U_{n,0}(K)=h_K$.
So by Lemma~\ref{lem:refinement}, $\mathsf{E}$ is a hypercoverage, and its sheaves are the $n$-excisive functors.
The rest is Theorem~\ref{thm:one-step}.
\end{proof}

Note that $U_{n,k+1}(K)$ is the colimit of the $U_{n,k}(K\star S)$, so these are iterated hypercovers in the sense of Definition~\ref{def:iterated}.
By induction on $k$, $U_{n,k}(K)$ is the colimit of a finite diagram of representable presheaves, namely the $h_{K\star S_1\star\cdots\star S_k}$, where each $S_i$ runs over the inhabited decidable subsets of $\{0,\ldots,n\}$; the diagram is indexed by the product of $k$ copies of the opposite of the partially ordered set of these subsets.
So we have an $\aleph_0$-ary hypercoverage, in accordance with Theorem~\ref{thm:estimate}, and Proposition~\ref{prop:convergence} recovers the fact that $P_n$ preserves filtered colimits.

The idea that $T_n$ is a plus construction is not new: Campion \cite{Campion} explains it as the special case where every object has a finest cover, here $U_{n,1}(K)$.
Moreover, Pavlov, Hoyois and Campion observe in \cite{nForum:Weiss} that the $n$-excisive functors are the sheaves for a hypertopology in the sense of \cite{nForum:hypertopologies} that does not come from a Grothendieck topology.

If $L$ is a finite $\infty$-groupoid, then $h_L$ is the functor $\Map(L,-)$, which is not $n$-excisive in general.
For example, $h_1$ is the inclusion $\Fin\to\Spaces$.
Let $K$ be the finite $\infty$-groupoid given by the complement of a point in the Poincaré sphere, which is acyclic but not contractible.
For every inhabited finite set $S$, $K\star S$ is acyclic and simply connected, hence contractible, so $(T_nh_1)(K)$ is contractible, whereas $h_1(K)=K$ is not.
So this is an example that is not subcanonical.

The next result says that these localisations cannot be distinguished by means of sieves.
This is essentially known.
Lurie \cite{Lurie:comment} points out that every $n$-excisive functor is a sheaf for the topology for which all inhabited sieves are covering, and Hoyois \cite{nForum:Weiss} points out that there is no larger topology with this property, so that the $\infty$-toposes in the Goodwillie tower are cotopological localisations of the $\infty$-topos of sheaves for this topology.
See also \cite[Theorem~4.3.1]{ABFJ3}.
We give a direct proof.
Recall that a sieve on $K$ in $\mathcal{C}$ consists of morphisms $K\to L$ in $\Fin$.

\begin{proposition}
\label{prop:same-sieves}
Let $R$ be a sieve on an object $K$ in $\mathcal{C}$.
Then $R\to h_K$ is inverted by $P_n$ if and only if $K\to1$ is a member of $R$.
In particular, the condition does not depend on $n$.
\end{proposition}

\begin{proof}
Suppose $R\to h_K$ is inverted by $P_n$.
Every $0$-excisive functor is $n$-excisive, so $R\to h_K$ is also inverted by $P_0$.
But $P_0A$ is the constant functor with value $A(1)$, so $R(1)\simeq h_K(1)\simeq1$, and hence $K\to1$ is a member of $R$.

Conversely, suppose $K\to1$ is a member of $R$.
We may choose a natural number $k\ge1$ such that every morphism from $K$ to a $(k-2)$-connected $\infty$-groupoid factors through $1$.
For instance, if $K$ can be obtained from $\varnothing$ by attaching cells of dimension at most $d$, where $d\ge-1$, then any $k\ge d+2$ will do.
Let $S_1,\ldots,S_k$ be inhabited finite sets.
Then $L\star S_1\star\cdots\star S_k$ is $(k-2)$-connected for every $L$, so every morphism from $K$ to it factors through $K\to1$ and is a member of $R$.
Hence $(T_n^kR)(L)\to(T_n^kh_K)(L)$ is an equivalence for every $L$, and so $P_nR\to P_nh_K$ is an equivalence.
\end{proof}

It is instructive to see what changes with $n$.
The Čech nerve of the morphism from $1$ to $K$ in $\mathcal{C}$ given by $K\to1$ is the simplicial object with $K\star\{0,\ldots,m\}$ in degree $m$, and by \cite[Lemma~1.2.4.17]{HA}, $U_{n,1}(K)$ is the colimit of its restriction to degrees $\le n$.
By Proposition~\ref{prop:same-sieves}, the sieves that are $P_n$-hypercovers form a Grothendieck topology $\mathsf{E}$ that does not depend on $n$, and the smallest covering sieve on $K$ is the image of $h_1\to h_K$, so the $\mathsf{E}$-sheaves are the presheaves that send the whole augmented Čech nerve to a limit cone, for every object $K$ in $\mathcal{C}$.
The $\infty$-topos $\mathbf{Sh}(\mathcal{C},\mathsf{E})$ classifies $\infty$-connected objects \cite{Nardin}.
Thus we have a sequence of left exact localisations
\[
  \mathrm{Exc}_0 \subset \mathrm{Exc}_1 \subset \mathrm{Exc}_2 \subset \cdots \subset \mathbf{Sh}(\mathcal{C},\mathsf{E})
\]
where $\mathrm{Exc}_n$ is the $(\infty, 1)$-category of $n$-excisive functors, with the same covering sieves throughout, and the only difference is which truncation of the Čech nerve is deemed to be a colimit cocone.

All the inclusions are proper.
Indeed, given an integer $m\ge1$, let $D_m(K)$ be the $\infty$-groupoid underlying the spectrum $\Sigma^{m-1}(\Sigma^\infty_+K)^{\otimes m}$.
The functor $\Sigma^\infty_+$ sends pushouts to pushouts of spectra, which are also pullbacks, so it is $1$-excisive, and the tensor product of spectra preserves pushouts in each variable.
Since the functor that sends a spectrum to its underlying $\infty$-groupoid preserves limits, it follows that $D_m$ is $m$-excisive \cite[Corollary~6.1.3.5]{HA}.
On the other hand, $D_m(\varnothing)$ is contractible, and $(T_{m-1}D_m)(\varnothing)$ is the limit of the $D_m(S)$ where $S$ runs over the inhabited subsets of $\{0,\ldots,m-1\}$.
Now, $(\Sigma^\infty_+S)^{\otimes m}$ is the direct sum of copies of the sphere spectrum $\mathbb{S}$ indexed by the $m$-tuples of elements of $S$.
So as a functor of $S$, it is a direct sum indexed by the $m$-tuples of elements of $\{0,\ldots,m-1\}$, where the summand corresponding to a given tuple is $\mathbb{S}$ if $S$ contains every element in the tuple, and $0$ otherwise.
If the tuple is not surjective, then the summand defines a cube that is constant in some direction, hence cartesian, and its value at $\varnothing$ is $0$, so its limit over all inhabited $S$ is $0$.
If the tuple is surjective, then the limit is $\Sigma^{1-m}\mathbb{S}$.
Therefore $(T_{m-1}D_m)(\varnothing)$ is the $\infty$-groupoid underlying the direct sum of $m!$ copies of $\mathbb{S}$, which is not contractible, and $D_m$ is not $(m-1)$-excisive.

At the lower end, $\mathrm{Exc}_0$ consists of the hypersheaves in the usual sense.
Indeed, $\mathrm{Exc}_0$ is equivalent to $\Spaces$, which is hypercomplete.
Since left exact localisations preserve $\infty$-connected morphisms \cite[Proposition~6.5.1.16]{HTT}, every $\infty$-connected morphism in $\mathbf{Sh}(\mathcal{C},\mathsf{E})$ is inverted by $P_0$, so every object in $\mathrm{Exc}_0$ is hypercomplete as an object in $\mathbf{Sh}(\mathcal{C},\mathsf{E})$.
Therefore the $P_0$-hypercovers are precisely the colimits of the traditional $\mathsf{E}$-hypercovers, by Proposition~\ref{prop:traditional}, and the claim follows.

\section{Questions}
\label{sec:questions}

Apart from Question~\ref{q:untruncated}, we mention the following.

\begin{question}
The proofs of Theorems~\ref{thm:estimate} and~\ref{thm:size} use choice, though the latter only in two places.
By Lemma~\ref{lem:refinement}, it would be enough to show that every $a$-hypercover of $X$ receives a morphism over $h_X$ from one that is within the given bound on size.
Which weak forms of choice suffice for this?
\end{question}

\begin{question}
Let $a$ be the localisation given by a Grothendieck topology on an ordinary category that makes it a $\kappa$-ary site in the sense of Shulman, where $\kappa$ is an uncountable regular cardinal.
Does $a$ satisfy the Shulman condition for the class of $\kappa$-small $\infty$-groupoids?
\end{question}

The difficulty is that local $\kappa$-prelimits only give hypercovers of finite limits in the traditional sense, and these need not be inverted by $a$.

\begin{question}
For a fixed $(\infty, 1)$-category $\mathcal{C}$, is there a regular cardinal $\kappa$ such that every accessible left exact localisation $a$ of $\Psh(\mathcal{C})$ is generated by $\kappa$-compact $a$-hypercovers?
\end{question}

This amounts to asking whether the accessible left exact localisations of $\Psh(\mathcal{C})$ form a set.
Indeed, by Corollary~\ref{cor:accessible}, every accessible left exact localisation $a$ is generated by $\kappa$-compact $a$-hypercovers for all sufficiently large regular cardinals $\kappa$, and for a given $\kappa$, there is only a set of $\kappa$-compact presheaves over representable presheaves, up to equivalence, so only a set of localisations can be generated in this way.

\section{Provenance and formalisation}
\label{sec:provenance}

\subsection*{Provenance}

This note was written by Claude Opus~5.6, a large language model made by Anthropic, in conversation with the human contributor, who directed the work.

The contributor asked whether there is a more tractable formula for higher sheafification than the transfinite iteration of the plus construction, and then for a higher analogue of the notion of Grothendieck topology in terms of $\mathcal{C}$ itself, for an explicit description of the saturation, and for an estimate of the size of the hypercovers that are needed.
The contributor also pointed out that the one-step formula is well known and that the estimates are related to the work of Shulman, proposed that hypercovers be presheaves instead of diagrams and that trivial hypercovers be required, and chose the name `hypercoverage'.
Most of the remaining mathematics was proposed by Claude, including the main axiom for hypercoverages, the statements of the main results, and the proofs.

GPT-6.3 Astra, a model made by OpenAI, reviewed the note three times.
Some of the arguments come from these reviews, notably Proposition~\ref{prop:truncated-topology} and the partially ordered set in Example~\ref{ex:classical}(b), and the proof in Section~\ref{sec:goodwillie} that the inclusions $\mathrm{Exc}_{n-1}\subset\mathrm{Exc}_n$ are proper is a variant of one in the third review.
Smaller models, namely Claude Haiku~5.5 and GPT-6 Luna, were used to read and summarise some of the references.

The models may have encountered the relevant literature in training, so this note should not be taken as evidence that any of the arguments were found independently.
After the note had been written, Claude searched arXiv, MathOverflow, the nForum and the web for earlier occurrences of the results, and the precedents that were found are cited in the text.
In particular, both the idea of specifying the effective hypercovers by means of axioms and the example of Goodwillie calculus had been anticipated in discussions on the nForum \cite{nForum:hypertopologies,nForum:Weiss}.
The search did not find the axiom that the $(\infty,1)$-categories $\mathsf{E}(T)_{/f^*U}$ be cofiltered, Theorems~\ref{thm:criterion}, \ref{thm:saturation}, \ref{thm:estimate} and~\ref{thm:size}, or Example~\ref{ex:sharp}, but it was not exhaustive, and we do not claim that they are new.

\subsection*{Formalisation}

The main results on convergence, saturation and size have been formalised in Lean~4, for presheaves of $\infty$-groupoids on an arbitrary small quasicategory $\mathcal{C}$.
The formalisation is not publicly available at the time of writing, so the following description is only for information.
Nothing in this note depends on it.

The formalisation is based on the library \cite{HTTLean}, which is an ongoing formalisation of \cite{HTT}, and some of its proofs are adapted from that library.
It contains the following results, where $\kappa$ is an arbitrary regular cardinal, possibly $\aleph_0$.
\begin{itemize}
  \item Proposition~\ref{prop:convergence}, under the weaker hypothesis that the members of $\mathsf{E}$ are $\kappa$-compact as presheaves.

  \item Theorem~\ref{thm:sheaves}, which is deduced from the convergence of the iterated plus construction, and not by the proof that is given here.

  \item The first claim in Theorem~\ref{thm:converse}, i.e.\ that the $a$-hypercovers form a hypercoverage, and if $a$ is the localisation given by a small hypercoverage, the claim about sheaves as well.

  \item The implication from (iv) to (i) in Theorem~\ref{thm:criterion} for small hypercoverages, and the resulting one-step formula.

  \item Lemma~\ref{lem:trees} for ordinals up to and including the least ordinal of cardinality $\kappa$, which is what is used here.

  \item Theorems~\ref{thm:saturation} and~\ref{thm:estimate}, in full.
\end{itemize}
In particular, it does not cover Theorem~\ref{thm:one-step} for a general left exact localisation, the rest of Section~\ref{sec:one-step}, the corollaries in Section~\ref{sec:saturation}, Sections~\ref{sec:topologies}, \ref{sec:size} and~\ref{sec:goodwillie}, or any of the examples.

There are two differences in formulation.
First, the formal definition of hypercoverage requires every equivalence $U\to h_X$ to be a member, and not only the identity.
This makes no real difference, because adding the equivalences to a hypercoverage does not change its hypercovers.
Second, the diagram that sends a hypercover $U$ to $\Map(U,A)$ is defined as a right Kan extension, as in Section~\ref{sec:plus}, and its values are identified with $\Map(U,A)$ one at a time.

The formal proofs depend on no axioms other than the three standard ones, namely propositional extensionality, the axiom of choice, and the soundness of quotients.
Since choice is used throughout, the formalisation says nothing about the constructive aspects of this note.
There is also a separate formalisation of analogues of Proposition~\ref{prop:convergence} and Theorems~\ref{thm:saturation} and~\ref{thm:estimate} for presheaves of sets, which is based on Mathlib and is likewise not publicly available at the time of writing.

The Lean code was written by Claude Opus~5.6, GPT-6.3 Astra, GPT-6 Luna, and two models made by Google, namely Gemini~4 Neon and Gemini~4 Helium.
The formal statements were compared with the ones in this note by Claude, and they have not been reviewed by a human.
The work on the formalisation also led to some changes in this note: the definition of the plus construction by means of Kan extensions, Lemma~\ref{lem:refinement}, and condition~(iv) in Theorem~\ref{thm:criterion}.

\bibliographystyle{amsplain}
\bibliography{refs}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem{ABFJ}
Mathieu Anel, Georg Biedermann, Eric Finster, and Andr{\'e} Joyal,
  \emph{Left-exact localizations of {$\infty$}-topoi {I}: {Higher} sheaves},
  Adv. Math. \textbf{400} (2022), Paper No. 108268, Numbering as in
  \href{https://arxiv.org/abs/2101.02791v4}{arXiv:2101.02791v4}.

\bibitem{ABFJ3}
\bysame, \emph{Left-exact localizations of {$\infty$}-topoi {III}: {The}
  acyclic product}, 2023, Preprint,
  \href{https://arxiv.org/abs/2308.15573v3}{arXiv:2308.15573v3}.

\bibitem{ALS}
Mathieu Anel and Chaitanya Leena~Subramaniam, \emph{Small object arguments,
  plus-construction, and left-exact localizations}, 2020, Preprint,
  \href{https://arxiv.org/abs/2004.00731v2}{arXiv:2004.00731v2}.

\bibitem{SGA4}
M.~Artin, A.~Grothendieck, and J.-L. Verdier (eds.), \emph{Th{\'e}orie des
  topos et cohomologie {\'e}tale des sch{\'e}mas. {Tome} 2}, Lecture Notes in
  Mathematics, vol. 270, Springer-Verlag, Berlin--New York, 1972, S{\'e}minaire
  de G{\'e}om{\'e}trie Alg{\'e}brique du Bois-Marie 1963--1964 (SGA 4).

\bibitem{Campion}
Tim Campion, \emph{Answer to `{Seeing} stacks in the calculus of functors'},
  MathOverflow, 2018, \url{https://mathoverflow.net/a/299929}.

\bibitem{CV}
A.~Carboni and E.~M. Vitale, \emph{Regular and exact completions}, J. Pure
  Appl. Algebra \textbf{125} (1998), no.~1--3, 79--116.

\bibitem{CRS}
Thierry Coquand, Fabian Ruch, and Christian Sattler, \emph{Constructive sheaf
  models of type theory}, Math. Structures Comput. Sci. \textbf{31} (2021),
  979--1002.

\bibitem{Dheer}
Vihaan Dheer, \emph{Every {$\infty$}-topos is a sheaf {$\infty$}-topos}, 2026,
  Preprint, \href{https://arxiv.org/abs/2612.22604v1}{arXiv:2612.22604v1}.

\bibitem{DHI}
Daniel Dugger, Sharon Hollander, and Daniel~C. Isaksen, \emph{Hypercovers and
  simplicial presheaves}, Math. Proc. Cambridge Philos. Soc. \textbf{136}
  (2004), no.~1, 9--51.

\bibitem{FS}
Peter~J. Freyd and Andre Scedrov, \emph{Categories, allegories}, North-Holland
  Mathematical Library, vol.~39, North-Holland, Amsterdam, 1990.

\bibitem{Goodwillie}
Thomas~G. Goodwillie, \emph{Calculus {III}: {Taylor} series}, Geom. Topol.
  \textbf{7} (2003), no.~2, 645--711.

\bibitem{HTTLean}
{Higher Category Formalization}, \emph{Higher topos theory in {Lean}}, 2026,
  Lean library,
  \url{https://github.com/higher-category-formalization/higher-topos-theory},
  commit \texttt{7a115eb7da16207f5dc200fd82b68d777101bebf}.

\bibitem{Hoermann}
Fritz H{\"o}rmann, \emph{Exactness of {Bousfield} localizations of simplicial
  presheaves and local lifting}, 2021, Preprint,
  \href{https://arxiv.org/abs/2104.09975v1}{arXiv:2104.09975v1}.

\bibitem{Low}
Zhen~Lin Low, \emph{Cocycles in categories of fibrant objects}, 2015, Preprint,
  \href{https://arxiv.org/abs/1502.03925v3}{arXiv:1502.03925v3}.

\bibitem{Low:thesis}
\bysame, \emph{Categories of spaces built from local models}, Ph.D. thesis,
  University of Cambridge, 2016.

\bibitem{HTT}
Jacob Lurie, \emph{Higher topos theory}, Annals of Mathematics Studies, vol.
  170, Princeton University Press, Princeton, NJ, 2009.

\bibitem{HA}
\bysame, \emph{Higher algebra}, 2014, Version of 14 September 2014, available
  from the author's website.

\bibitem{Lurie:comment}
\bysame, \emph{Comment on `{A} ``universally non hypercomplete''
  {$\infty$}-topos via {Goodwillie} calculus?'}, MathOverflow, 2015,
  \url{https://mathoverflow.net/q/215771}.

\bibitem{Macpherson}
Andrew~W. Macpherson, \emph{An alternative to hypercovers}, 2020, Preprint,
  \href{https://arxiv.org/abs/2008.11912v2}{arXiv:2008.11912v2}.

\bibitem{Nardin}
Denis Nardin, \emph{Answer to `{A} ``universally non hypercomplete''
  {$\infty$}-topos via {Goodwillie} calculus?'}, MathOverflow, 2018,
  \url{https://mathoverflow.net/a/300682}.

\bibitem{nForum:Weiss}
{nForum}, \emph{{Weiss} topology and {Goodwillie} calculus}, Discussion with
  contributions by T. Campion, D. Corfield, M. Hoyois, D. Pavlov, U. Schreiber
  and others, 2016--2018, \url{https://nforum.ncatlab.org/discussion/6946/}.

\bibitem{nLab:plus}
{nLab authors}, \emph{Plus construction on presheaves}, 2026,
  \url{https://ncatlab.org/nlab/show/plus+construction+on+presheaves}, accessed
  in December 2026.

\bibitem{nForum:hypertopologies}
Dmitri Pavlov, \emph{{Grothendieck} hypertopologies model all
  {$\infty$}-toposes}, Discussion on the nForum, 2015,
  \url{https://nforum.ncatlab.org/discussion/6855/}.

\bibitem{QT}
Kevin Quirin and Nicolas Tabareau, \emph{{Lawvere}--{Tierney} sheafification in
  homotopy type theory}, J. Formaliz. Reason. \textbf{9} (2016), no.~2,
  131--161.

\bibitem{RSS}
Egbert Rijke, Michael Shulman, and Bas Spitters, \emph{Modalities in homotopy
  type theory}, Log. Methods Comput. Sci. \textbf{16} (2020), no.~1, Paper No.
  2.

\bibitem{Shulman}
Michael Shulman, \emph{Exact completions and small sheaves}, Theory Appl.
  Categ. \textbf{27} (2012), no.~7, 97--173.

\bibitem{Stenzel:geometric}
Raffael Stenzel, \emph{Higher geometric sheaf theories}, 2022, Preprint,
  \href{https://arxiv.org/abs/2205.08646v2}{arXiv:2205.08646v2}.

\bibitem{Stenzel:sites}
\bysame, \emph{Notions of {$(\infty,1)$}-sites and related formal structures},
  2023, Preprint,
  \href{https://arxiv.org/abs/2306.06619v1}{arXiv:2306.06619v1}.

\end{thebibliography}

\end{document}